\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\renewcommand{\needspace}[1]{\Needspace*{#1}}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\usepackage{tikz}

\DeclareMathOperator{\modulus}{mod}
\crefformat{enumi}{#2#1#3}
\Crefformat{enumi}{#2#1#3}
\crefmultiformat{enumi}{#2#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\Crefmultiformat{enumi}{#2#1#3}{ and~#2#1#3}{, #2#1#3}{ and~#2#1#3}
\crefrangeformat{enumi}{#3#1#4 to~#5#2#6}

\begin{document}

\title[The size of primitive copies of the Mandelbrot set]{The size of primitive copies of the Mandelbrot set and local connectivity}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{\href{mailto:manvirjaswal@icloud.com}{manvirjaswal@icloud.com}}
\urladdr{\url{https://manvirjaswal.github.io}}
\date{December 23, 2026}
\hypersetup{pdftitle={The size of primitive copies of the Mandelbrot set and local connectivity},pdfauthor={Manvir Jaswal},pdfkeywords={Mandelbrot set, hyperbolic components, local connectivity, renormalization, a priori bounds}}

\begin{abstract}
We prove that the diameter of every primitive small copy of the Mandelbrot set is at most an absolute constant times the diameter of its main hyperbolic component. Hence a nest of small copies with infinitely many primitive levels shrinks to a point, however many satellite levels lie between them. The Mandelbrot set is locally connected at these points, and they form a set of zero area. The proof rests on a linear estimate: a quadratic-like map primitively renormalizable with period $p$, whose canonical renormalization has width $w$ (reciprocal modulus of the range minus the filled Julia set), has width at least $c_0pw-p$, with an absolute constant $c_0>0$. This also gives a priori bounds with one constant at the primitive levels of every infinitely renormalizable quadratic polynomial. If there are infinitely many such levels, the Julia set is locally connected.
\end{abstract}

\maketitle
\addtocontents{toc}{\protect\linespread{0.92}\protect\selectfont}
\contents

\section{Introduction}\label{sec:intro}

Every hyperbolic component $H$ of the Mandelbrot set $M$ other than the main cardioid is the main component of a small copy $N$ of $M$. How large is $N$ compared with $H$? We answer this for \emph{primitive} copies, those for which $H$ is not attached at its root to another hyperbolic component; the others are \emph{satellite}.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:size}
There are absolute constants $C\ge1$ and $\lambda<1$ with the following properties. Let $N$ be a primitive small copy of $M$, $H$ its main hyperbolic component, $a$ the center of $H$, and $r$ the conformal radius of $H$ at $a$. Then
\[
D(a,r/4)\subset H\subset N\subset D(a,Cr),
\]
so $\operatorname{diam}N\le4C\operatorname{diam}H$. The sum of $(\operatorname{diam}N)^2$ over all primitive small copies $N$ is at most $256C^2$. If $N_0\supsetneq N_1\supsetneq\cdots$ are primitive small copies, then $\operatorname{diam}N_{j+l}\le8C\lambda^l\operatorname{diam}N_j$ for all $j,l\ge0$.
\end{theorem}

Here $D(a,t)$ is the disk of radius $t$ about $a$. The content is the last inclusion. The first is Koebe's quarter theorem and holds for satellite copies too. For the other assertions, distinct copies have distinct main components, which are disjoint, so the disks $D(a,r/4)$ of all primitive copies are pairwise disjoint. They lie in $M\subset\overline{D(0,2)}$, so comparing areas gives $\sum r^2\le64$; and if $N_0\supsetneq N_1\supsetneq\cdots$ are primitive copies with conformal radii $r_i$, then $\sum_{i\ge j}r_i^2\le16(\operatorname{diam}N_j)^2$. The proof gives $\lambda=(1-1/(64C^2))^{1/2}$. Because the sum of $(\operatorname{diam}N)^2$ is finite and each period has finitely many copies, primitive copies shrink as their periods grow.

The proof, outlined at the end of this section, finds $C$ by compactness. The supplement \emph{Explicit constants}, posted with this paper, makes this proof and that of \cref{thm:main} quantitative; the values it gives, $C$ a tower of $32$ exponentials, are far from sharp. The proof uses as stated results of the preprints of Kahn \cite{Kah06}, Kahn and Lyubich \cite{KL26} and Kiwi \cite{Kiw97}, and adapts steps of Kahn, Kapiamba and Lyubich \cite[Proposition~5.33, (5.37)--(5.41)]{KKL26}. The constant $C$ must exceed $3.7$: the copy of period three on the real line has its center at $a=-1.75488$ and its left end, where the return is hybrid equivalent to $z^2-2$, at $-1.79033$, to five decimals, while $1/r=105.07$ by~\eqref{eq:scale} below, so this end lies at distance $3.72\,r$ from $a$ (\cref{fig:copy3}). For the primitive copies of periods $3$ to $7$ the computed lower bounds for $\operatorname{diam}N/r$ range from $4.60$ to $5.21$, to two decimals (\cref{fig:diam}).

The scale $r$ is explicit. Let $f_c(z)=z^2+c$, let $p$ be the period of $0$ under $f_a$, which is the period of $N$, and put $z_j=f_a^j(0)$. The multiplier $\rho$ of the attracting cycle maps $H$ conformally onto the unit disk, with $\rho(a)=0$ \cite[Theorem~6.5]{Mil00}, so $1/r=|\rho'(a)|$. Differentiating along the critical orbit (after \cref{lem:multiplier}) gives
\begin{equation}\label{eq:scale}
\frac1r=2|\Lambda|^2\,\Bigl|1+\sum_{0<j<p}\frac1{2z_1\cdot2z_2\cdots2z_j}\Bigr|,\qquad\Lambda=\prod_{0<j<p}2z_j.
\end{equation}
Up to the factor $2$, the reciprocal of the right side is the parameter scale in Hunt and Ott's rescaling of the periodic window of $f_a$, argued there to be asymptotically exact for long periods in most windows \cite{HO97} (see also \cite[\S3]{HGGYK99}). By \cref{thm:size} this reciprocal gives the diameter of every primitive copy, up to one constant factor.

A parameter $c\in M$ is infinitely renormalizable if it lies in infinitely many small copies. These copies are nested; they are the levels of $c$, and a level is primitive or satellite as the copy is.

\begin{corollary}\label{cor:mlc}
Let $c\in M$ be infinitely renormalizable, with infinitely many primitive levels. Then the small copies of $M$ containing $c$ shrink to $c$, and $M$ is locally connected at $c$. The set of these parameters $c$ has zero area.
\end{corollary}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.65cm,y=0.65cm,font=\footnotesize]
\node[inner sep=0] at (0,0) {\includegraphics[width=5.46cm]{figures/copy3n.png}};
\draw[very thin] (-4.2,-4.2) rectangle (4.2,4.2);
\draw (0,0) circle (0.25) (0,0) circle (3.7246);
\fill (0,0) circle (0.8pt);
\filldraw[fill=white] (-3.7246,0) circle (1.5pt);
\node at (0.32,-0.42) {$a$};
\node at (-0.75,0.55) {$H$};
\end{tikzpicture}
\caption{The parameter plane near the primitive copy $N$ of period three on the real line: the square of half-width $4.2\,r$ about $a=-1.75488$, where $1/r=105.07$. The main hyperbolic component $H$ is light gray, the rest of $N$ black, and the rest of $M$ gray: the filaments that cross the large circle at top and bottom belong to the rest of $M$. The small circle bounds $D(a,r/4)\subset H$; the large one, of radius $3.72\,r$, passes through the left end of $N$ (white dot), at $-1.79033$, the point that the bound $C>3.7$ uses.}
\label{fig:copy3}
\end{figure}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
\draw (-0.75,0) -- (-0.75,3.900);
\draw (-0.75,0) -- (7.150,0);
\draw (-0.75,0.000) -- ++(-0.08,0) node[left] {$4.5$};
\draw (-0.75,1.300) -- ++(-0.08,0) node[left] {$5.0$};
\draw (-0.75,2.600) -- ++(-0.08,0) node[left] {$5.5$};
\draw (-0.75,3.900) -- ++(-0.08,0) node[left] {$6.0$};
\node[below] at (0.000,-0.05) {$3$};
\node[below] at (1.600,-0.05) {$4$};
\node[below] at (3.200,-0.05) {$5$};
\node[below] at (4.800,-0.05) {$6$};
\node[below] at (6.400,-0.05) {$7$};
\node at (3.200,-0.65) {period $p$};
\node[rotate=90] at (-1.75,1.950) {$\operatorname{diam}N/r$};
\draw[line width=0.6pt] (0.000,0.440) -- (0.000,1.107);
\draw[line width=0.6pt] (1.280,0.890) -- (1.280,1.666);
\draw[line width=0.6pt] (1.920,1.042) -- (1.920,1.751);
\draw[line width=0.6pt] (2.651,0.941) -- (2.651,1.632);
\draw[line width=0.6pt] (2.834,1.066) -- (2.834,1.783);
\draw[line width=0.6pt] (3.017,1.073) -- (3.017,1.760);
\draw[line width=0.6pt] (3.200,1.130) -- (3.200,1.834);
\draw[line width=0.6pt] (3.383,1.130) -- (3.383,1.858);
\draw[line width=0.6pt] (3.566,1.216) -- (3.566,1.931);
\draw[line width=0.6pt] (3.749,1.275) -- (3.749,2.068);
\draw[line width=0.6pt] (4.213,0.249) -- (4.213,1.125);
\draw[line width=0.6pt] (4.320,0.665) -- (4.320,1.365);
\draw[line width=0.6pt] (4.427,0.858) -- (4.427,1.538);
\draw[line width=0.6pt] (4.533,1.059) -- (4.533,1.775);
\draw[line width=0.6pt] (4.640,1.114) -- (4.640,1.827);
\draw[line width=0.6pt] (4.747,1.127) -- (4.747,1.858);
\draw[line width=0.6pt] (4.853,1.140) -- (4.853,1.856);
\draw[line width=0.6pt] (4.960,1.144) -- (4.960,1.869);
\draw[line width=0.6pt] (5.067,1.198) -- (5.067,1.869);
\draw[line width=0.6pt] (5.173,1.253) -- (5.173,1.910);
\draw[line width=0.6pt] (5.280,1.426) -- (5.280,2.146);
\draw[line width=0.6pt] (5.387,1.644) -- (5.387,2.396);
\draw[line width=0.6pt] (5.779,0.675) -- (5.779,1.430);
\draw[line width=0.6pt] (5.818,0.853) -- (5.818,1.574);
\draw[line width=0.6pt] (5.857,1.024) -- (5.857,1.733);
\draw[line width=0.6pt] (5.896,1.092) -- (5.896,1.808);
\draw[line width=0.6pt] (5.935,1.097) -- (5.935,1.808);
\draw[line width=0.6pt] (5.973,1.104) -- (5.973,1.815);
\draw[line width=0.6pt] (6.012,1.105) -- (6.012,1.838);
\draw[line width=0.6pt] (6.051,1.128) -- (6.051,1.853);
\draw[line width=0.6pt] (6.090,1.132) -- (6.090,1.856);
\draw[line width=0.6pt] (6.128,1.133) -- (6.128,1.835);
\draw[line width=0.6pt] (6.167,1.139) -- (6.167,1.853);
\draw[line width=0.6pt] (6.206,1.152) -- (6.206,1.853);
\draw[line width=0.6pt] (6.245,1.153) -- (6.245,1.865);
\draw[line width=0.6pt] (6.284,1.193) -- (6.284,1.874);
\draw[line width=0.6pt] (6.322,1.196) -- (6.322,1.869);
\draw[line width=0.6pt] (6.361,1.206) -- (6.361,1.858);
\draw[line width=0.6pt] (6.400,1.208) -- (6.400,1.943);
\draw[line width=0.6pt] (6.439,1.211) -- (6.439,1.946);
\draw[line width=0.6pt] (6.478,1.215) -- (6.478,1.867);
\draw[line width=0.6pt] (6.516,1.218) -- (6.516,1.834);
\draw[line width=0.6pt] (6.555,1.233) -- (6.555,1.951);
\draw[line width=0.6pt] (6.594,1.239) -- (6.594,1.848);
\draw[line width=0.6pt] (6.633,1.241) -- (6.633,1.869);
\draw[line width=0.6pt] (6.672,1.242) -- (6.672,1.842);
\draw[line width=0.6pt] (6.710,1.246) -- (6.710,1.834);
\draw[line width=0.6pt] (6.749,1.265) -- (6.749,1.891);
\draw[line width=0.6pt] (6.788,1.314) -- (6.788,1.987);
\draw[line width=0.6pt] (6.827,1.388) -- (6.827,2.095);
\draw[line width=0.6pt] (6.865,1.442) -- (6.865,2.153);
\draw[line width=0.6pt] (6.904,1.590) -- (6.904,2.299);
\draw[line width=0.6pt] (6.943,1.607) -- (6.943,2.322);
\draw[line width=0.6pt] (6.982,1.652) -- (6.982,2.399);
\draw[line width=0.6pt] (7.021,1.849) -- (7.021,2.630);
\end{tikzpicture}
\caption{$\operatorname{diam}N/r$ for the $55$ primitive copies $N$ of periods $3$ to $7$ with center in the closed upper half plane, with $r$ as in \cref{thm:size}; conjugate copies have equal diameters. The lower end of each bar, by which the bars of one period are ordered, is the diameter of points of $N$ computed by Newton's method, a lower bound up to rounding; the upper end is an estimate from a grid, not an upper bound.}
\label{fig:diam}
\end{figure}

The copies shrink to $c$ by the decay in \cref{thm:size}. Local connectivity at $c$ follows once the fiber of $c$, in the sense of Schleicher~\cite{Sch04}, is known to lie in each of these copies. This has to be shown before the fiber is known to be a point, and we do so in \cref{app:fibers} (\cref{lem:nest}). The area is zero because each such $c$ lies in infinitely many primitive copies, and the areas of all primitive copies have a finite sum. Lyubich obtained local connectivity and zero area from such a comparison of sizes when the types of the levels lie in a family all of whose finite compositions give copies of uniformly bounded shape \cite[Proposition~6.4]{Lyu00}; what we add is the comparison for every primitive copy. Our paper on the local connectivity of $M$ uses \cref{cor:mlc,thm:size} at these parameters to prove that $M$ is locally connected and that $\partial M$ has zero area \cite[Theorems~1.1 and~1.2]{JasLC}.

By a theorem of Yoccoz, $M$ is locally connected at every parameter that is not infinitely renormalizable \cite[Theorem~III]{Hub93}, so the conjecture of Douady and Hubbard~\cite{DH84} that $M$ is locally connected concerns the others. In the primitive case local connectivity has come from a priori bounds, uniform lower bounds for the moduli of the renormalizations, together with a rigidity argument~\cite{Lyu97}. It has been proved in this way for sufficiently big types under the secondary limbs condition \cite[Theorem~IV$'$ and Corollary~1.1]{Lyu97}, for bounded primitive combinatorics~\cite{Kah06}, under the decoration and molecule conditions \cite{KL08,KLmol}, for all bounded combinatorics~\cite{DL26}, and for the parabolically bounded families of prime primitive types \cite[\S1.1 and Theorem~C]{KKL26}, which accumulate at the cusp of the main cardioid. For the elephant eyes, another class of primitive types that accumulate there, a priori bounds are proved and local connectivity is outlined in \cite{KL26}.

Without a priori bounds, Jiang proved local connectivity at a dense set of parameters in $\partial M$ that lie in infinitely many primitive copies \cite[Main Theorem]{Jia95}, and Levin under a growth condition on the rotation numbers of renormalizations that may be primitive or satellite \cite[Theorem~1]{Lev11}. \Cref{cor:mlc} contains Jiang's result, and Levin's where infinitely many levels are primitive. It puts no condition on the combinatorics of the levels, nor on how many satellite levels lie between consecutive primitive ones.

\Cref{cor:mlc} does not cover the infinitely renormalizable parameters whose levels are satellite from some level on. There it is enough, by the invariance of fibers under tuning (\cref{prop:fibertuning}), to show that the fibers are trivial at the parameters all of whose levels are satellite. At such a parameter the copies shrink to it, so its fiber is trivial by \cref{lem:nest}, both when the \emph{relative periods}, the ratios of the periods of successive levels, are bounded \cite[Theorem~B]{DL26}, after first examples in~\cite{DL23}, and when they are unbounded \cite{JasSat}. Earlier, Levin proved local connectivity there under growth conditions on the rotation numbers \cite[Theorems~1 and~2(1)]{Lev11}, and Cheraghi and Shishikura proved that the copies shrink exponentially, and that $M$ is locally connected at their limit, for satellite nests from $M$ whose rotation numbers $p_i/q_i$ satisfy a growth condition on their continued fractions, for instance $p_i=\pm1$ with $q_1$ large and $q_{i+1}\ge q_i^2$ \cite[Theorem~D]{CS15}.

The zero area of $\partial M$ is Conjecture~3 of~\cite{Shi95}; at the parameters that are not infinitely renormalizable it is Shishikura's theorem \cite[\S3, Theorem~4]{Shi95}, proved in \cite[Theorem~F and Appendix~B]{AM05}. \Cref{cor:mlc} gives zero area for the infinitely renormalizable parameters with infinitely many primitive levels. At the others our paper \cite{JasLC} obtains it from Lyubich's hyperbolicity theorem \cite[Theorem~8.4]{Lyu99} with the a~priori bounds \cite[Theorem~A]{DL26} at bounded type, which already give zero area there, as Lim points out \cite{Lim26}, and from \cite{JasSat} otherwise.

For some copies more is known about the geometry. Lyubich proved that the prime copies in one Misiurewicz wake have bounded shape, as do all prime real copies except the doubling one: the straightening map extends quasiconformally, with one constant, to a definite neighborhood of the copy \cite[Theorem~C]{Lyu00}. Near a fixed Misiurewicz parameter there are sequences of copies that converge to $M$ when rescaled, with constants that depend on the parameter \cite[Theorem~5]{DH85}, \cite[Theorem~4.1]{McM00}. Dudko conjectures that, with constants independent of the component, the closure of every hyperbolic component is a quasiconformal disk or a quasiconformal filled cardioid, and its diameter is comparable to that of its copy \cite[Conjecture~1.2]{Dud25}; as Dudko notes, this implies that $M$ is locally connected, by the comparison of areas used above. \Cref{thm:size} is the comparison of diameters in the primitive case.

\Cref{thm:size} leaves open the rest of that conjecture, the shape of the components and the size of satellite copies. A primitive copy is quasiconformally equivalent to $M$ \cite[Theorem~5.5]{Lyu99}, with a constant that may depend on the copy. For satellite copies, Kapiamba determines up to a constant the size of the limbs that contain them, for rotation numbers in certain classes \cite[Theorem~1.4]{Kap25}.

The proof of \cref{thm:size} rests on a linear estimate for primitive renormalization, \cref{thm:main}, which also gives a priori bounds at every primitive level. Recall that $f_c$ is simply renormalizable with period $p>1$ \cite[\S7.3]{McM94} if a restriction of $f_c^p$ about $0$ is quadratic-like with connected filled Julia set $K$, and the sets $f_c^i(K)$, $0\le i<p$, the small filled Julia sets, are pairwise disjoint except perhaps for touching at their $\beta$-fixed points. The renormalization is primitive if they are pairwise disjoint, as they are at every parameter $c$ of a primitive copy of period $p$ (\cref{lem:copylevels}).

\needspace{6\baselineskip}
\begin{theorem}\label{thm:bounds}
There is an absolute $m_*>0$ with the following property. Let $N$ be a primitive small copy of $M$, of period $p$, and let $c\in N$. Then $f_c^p$ has a quadratic-like restriction $U'\to U$ about $0$, with connected filled Julia set, such that $\modulus(U\setminus\overline{U'})\ge m_*$ and the sets $f_c^i(U')$, $1\le i<p$, are pairwise disjoint and disjoint from $U$.
\end{theorem}

The filled Julia set of the restriction is the central small filled Julia set of period $p$ \cite[Theorem~7.1]{McM94}. In particular every infinitely renormalizable $f_c$ has a~priori bounds at its primitive levels, with one constant, whatever its other levels are.

Kahn and Lyubich proved bounds at the primitive levels under the molecule condition \cite[Main Theorem]{KLmol}, which keeps the relative copies between consecutive primitive levels, satellite steps included, a definite distance from the molecule. Here they may approach it, for instance through long satellite cascades whose rotation numbers have unbounded denominators. For infinitely renormalizable real parameters, a~priori bounds with one constant were proved by Lyubich and Yampolsky \cite[Complex Bounds Theorem]{LY97}, by Graczyk and \'Swi\k{a}tek \cite{GS96} and by Levin and van Strien \cite[Theorem~A]{LvS98}; at real primitive levels \cref{thm:bounds} contains them. At a satellite level no absolute bound can hold, since the moduli tend to $0$ as the relative periods tend to $\infty$ \cite[Main Theorem]{BLOT23}. Nor do bounds alone give \cref{cor:mlc}, since the rigidity theorems that lead from them to local connectivity put a condition on the types \cite[\S1, Rigidity Theorem]{Lyu97}, \cite[Theorem~B]{KKL26}.

To bound the size of a copy of period $p$ we have to control the return $f_c^p$ also at nearby parameters $c$ outside the copy, where its filled Julia set may be disconnected. When such a return is close to a quadratic-like germ with connected filled Julia set, we pass to a small perturbation of $f_c$ whose return is conjugate to this germ. For this reason the linear estimate below is proved also for maps that are only nearly holomorphic (\cref{thm:general}).

The bounds come from Kahn's method~\cite{Kah06}, in which we measure degeneration by the width $W(F)=1/\modulus(U\setminus K)$ of a map $F\colon U'\to U$ with connected filled Julia set $K$ (Kahn uses $\pi$ times this quantity). To renormalize on the largest domains the dynamics allows, Kahn uses $\psi$-quadratic-like maps $F=(i,f)\colon U'\to U$ between disks, in which a branched double cover $f$ is paired with an immersion $i$ in place of the inclusion \cite[Definition~7.1]{Kah06}. Such an $F$ is \emph{primitively renormalizable with period $p\ge2$} if it has a quadratic-like restriction (\cref{ssec:reduction}), renormalizable with period $p$, whose small filled Julia sets $K_0,\dots,K_{p-1}$ are pairwise disjoint, $K_0$ being the central one. These sets are independent of the restriction by straightening and uniqueness \cite[Theorem~7.1]{McM94}. The small copy of period $p$ that contains the straightening of $F$ may lie in a larger small copy, so $p$ is the total period, not a period relative to the level above. The canonical renormalization $RF$ of $F$ \cite[\S7.4.3]{Kah06} is a $\psi$-quadratic-like map, whose width $W(RF)$ is the local width of $K_0$ in the complement of the cycle: the length of the hyperbolic geodesic around $K_0$ in $U\setminus(K_0\cup\dots\cup K_{p-1})$, divided by $\pi$ \eqref{eq:wRF}.

\needspace{6\baselineskip}
\begin{theorem}[linear amplification]\label{thm:main}
There is an absolute constant $c_0>0$ such that every $\psi$-quadratic-like map $F\colon U'\to U$ that is primitively renormalizable with period $p\ge2$ satisfies
\[
W(F)\ge c_0p\,W(RF)-p.
\]
\end{theorem}

Kahn proves linear amplification, $W(F)\ge\varepsilon p\,W(RF)$, when $W(RF)$ exceeds a threshold that depends on $p$ \cite[Theorem~8.2]{Kah06}, which gives a priori bounds when the ratios of successive primitive periods are bounded. In \cref{thm:main} the threshold is absolute. For $W(RF)\ge2/c_0$ we have $W(F)\ge(c_0/2)p\,W(RF)$, so the width is amplified by any given factor once $p$ is large. Amplification by any factor above a threshold independent of the period is known, again once the period is large in terms of the factor, under the decoration and molecule conditions \cite[Theorem~5.15]{KL08}, \cite[Theorem~1.2]{KLmol}, for elephant eyes \cite[Theorem~7.1]{KL26}, and for parabolically bounded families of prime primitive types \cite[Theorem~D]{KKL26}.

\Cref{thm:bounds} follows by applying \cref{thm:main} once for each primitive level. For $c$ in a primitive copy $N$ of period $p$ we take for $F$ the restriction $f_c\colon\{G_c<1/2\}\to\{G_c<1\}$, where $G_c$ is the Green function, whose width is $2\pi$ for every $c\in M$; it is primitively renormalizable with period $p$, since the small filled Julia sets of period $p$ are pairwise disjoint at every parameter of $N$, whatever copies lie above it (\cref{lem:copylevels}). From one primitive level to the next the estimate would not suffice, since its factor $(c_0/2)p$ is below $1$ when the ratio of successive primitive periods, which there takes the place of $p$, is below $2/c_0$, and the satellite levels between two primitive ones have no absolute bounds. Here instead $c_0p\,W(RF)\le2\pi+p$, so the local width of $K_0$ is at most $(1+2\pi/p)/c_0\le(1+\pi)/c_0$, as the loss is linear in $p$. This width can be bounded where the moduli cannot, because only the $p$ disjoint sets $K_i$ are removed: the geodesic around $K_0$ never surrounds the larger, touching small filled Julia sets of the satellite levels above. Pulling back along the cycle a disk bounded by a curve parallel to this geodesic gives the restriction of \cref{thm:bounds} (\cref{lem:pull,prop:levelbounds}). The same pull-back gives such bounds, with a constant depending on $L$, for every quadratic-like map of width at most $L$ with connected filled Julia set that is primitively renormalizable (\cref{prop:levelbounds}).

For $z^d+c$ with $d\ge3$, our paper on the Multibrot sets~\cite{JasDeg} extends the proofs of \cref{thm:size,thm:bounds,thm:main} to the primitive small copies of the Multibrot set $M_d$ and to unicritical $\psi$-polynomial-like maps of degree~$d$, with constants that depend only on~$d$.

The bounds have two consequences in the dynamical plane.

\needspace{4\baselineskip}
\begin{corollary}\label{cor:julia}
Let $c\in M$ be infinitely renormalizable, with infinitely many primitive levels. Then the Julia set of $f_c$ is locally connected.
\end{corollary}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:critical}
Let $c$ be as in \cref{cor:julia}, and let $p_1<p_2<\cdots$ be the periods of its levels, each dividing the next. The closure of the critical orbit $\{f_c^j(0):j\ge0\}$ is a Cantor set of zero area, on which $f_c$ is topologically conjugate to $x\mapsto x+1$ on the inverse limit of the groups $\mathbb Z/p_j$. It equals $\bigcap_j T_{p_j}$, where $T_{p_j}$ is the union of the small filled Julia sets of the level of period $p_j$.
\end{corollary}

That a~priori bounds for infinitely many unbranched renormalizations make the Julia set locally connected is a theorem of Jiang \cite[Theorem~3]{Jia00}, going back to Hu and Jiang's proof for the Feigenbaum polynomial~\cite{HJ93}. Jiang states his complex bounds along a nested sequence of renormalizations built from Yoccoz puzzles, which \cref{thm:bounds} does not provide as it stands; so \cref{ssec:julia} proves \cref{cor:julia} from Lyubich's criterion \cite[Proposition~45.19]{LyuBook}. \Cref{cor:critical} is McMullen's theorem on polynomials with infinitely many unbranched simple renormalizations of modulus bounded below \cite[Theorems~9.4 and~10.7]{McM94}, whose hypothesis \cref{thm:bounds} supplies at the primitive levels (\cref{ssec:julia}); such polynomials are robust in McMullen's sense \cite[\S9.2]{McM94}. Its last assertion is the case of infinitely many primitive levels of Lim's conjecture that the closure of the critical orbit equals the intersection of the orbits of the small filled Julia sets for every infinitely renormalizable unicritical polynomial \cite[Conjecture~I]{LimWC}. What is used beyond McMullen's theorems is that the bounds of \cref{thm:bounds} hold at all primitive levels with one constant, and that the target $U$ there meets no other small filled Julia set of period $p$, which makes these renormalizations unbranched.

\begin{remark}\label{rem:DR}
Dezotti and Roesch asked whether a quadratic polynomial in an infinite nest of copies, each primitive in the one before, can have a connected Julia set that is not locally connected \cite[Question~3.3]{DR14}. By \cref{cor:julia} it cannot.
\end{remark}

For real $c\in M$ the Julia set is locally connected \cite[Local Connectivity Theorem]{LY97}, \cite[Main Theorem]{LvS98}, which \cref{cor:julia} contains when infinitely many levels are primitive. If the levels are satellite from some level on, the Julia set need not be locally connected: Douady and Hubbard's nests of copies of $M$, obtained by successive satellite tunings with rotation numbers $1/q_k$, shrink to a point at which the Julia set is not locally connected when $q_k$ grows fast enough \cite[\S3, Theorem~6]{MilLC}. By Levin's theorem the roots of the copies converge to such a point, at which $M$ is locally connected, as soon as $q_k\to\infty$ and $\limsup_k q_{k+1}^{-1/q_k}<1$ \cite[Theorem~2]{Lev11}.

\emph{The width estimate.} We outline the proof of \cref{thm:main}, by contradiction for maps with $w=W(RF)$ large and $W(F)$ small against $pw$ (\cref{sec:walks}). Put $\mathcal K=K_0\cup\dots\cup K_{p-1}$. In Kahn's canonical weighted arc diagram of $U\setminus\mathcal K$ the vertical arcs, to $\partial U$, carry weight at most $W(F)$, and each $K_j$ has local width at least $w/2$, carried up to a total error $O(p)$ by arcs ending at it. So the horizontal arcs, between small filled Julia sets, carry weight at least $pw/4-o(pw)$ (\cref{lem:weights}). We reach a contradiction from this weight alone.

We pull back once, as Kahn does, by $g=f^{8p}$ on the disk $U_{8p}$ of his pullback (\cref{ssec:psiql}), where $3p$ iterates serve to reach an invariant set of arcs and $5p$ more to cross many edges \cite[proof of Theorem~5.1 and \S6.4]{Kah06}. Kahn's errors grow with the topology of $U\setminus\mathcal K$, hence with $p$ \cite[\S6]{Kah06}, and the degree of $g$ is $2^{8p}$. The primary components, the copies of the $K_j$ in $U_{8p}$, are mapped with degree $2^8$. We show that every component of $g^{-1}(\mathcal K)$ is mapped with degree at most $d=2^8$, since in $8p$ steps its orbit passes through $K_0$ at most eight times (\cref{lem:degree}). We count from one component at a time, where only $d$ enters, so the total error stays linear in $p$ and the threshold does not depend on the period.

We lift the leaves of the horizontal canonical rectangles to $U_{8p}$ by its immersion $\iota$ into $U$, and follow each as a walk through the components of $g^{-1}(\mathcal K)$, made of the non-trivial ones among the segments, the pieces of the lift between consecutive components (\cref{ssec:gaps}, \cref{fig:walks}). Let $m$ be a large constant. A walk is rejected if, before it has met $m$ components other than the start, it uses a segment whose image is not a horizontal arc of canonical weight above a certain cutoff. The rejected walks carry little mass, the transverse measure of their leaves (\cref{lem:cutoffs}), and until they have met $m$ components the others have only boundedly many classes of segments to choose from at each one. The rejection and this count follow the proof of \cite[Proposition~5.33, (5.37)--(5.41)]{KKL26}; the cutoffs are on canonical weights, and we count the walks from each of the $p$ primary components in turn.

The heart of the proof is that the walks not rejected that reach $m$ distinct components other than the start carry total mass at most $4d\,pw/m+O(p)$, for holomorphic maps (\cref{prop:many}). Kahn and Lyubich bound the number of routes of disjoint paths through such sets \cite[Lemma~2.8]{KLqa}, and the Wanderers Theorem of Kahn, Kapiamba and Lyubich bounds their width \cite[Theorem~D.1]{KKL26}, but with constants that depend on the degree, here $2^{8p}$. We follow the proof of the Wanderers Theorem in the Galois closure of $g$ \cite[Proposition~3.1]{KLqa}, one starting component at a time. There each component over $\mathcal K$ is mapped with degree bounded in terms of $d$, so the routes from one starting component are boundedly many and the additive constant is $O(p)$. Deck transformations bound the overlap of the segments by which the paths first reach their $k$-th new component, for each $k\le m$, and a metric of area $2pw$ on the base gives the bound.

For large $m$ the walks that reach many components thus carry a small part of the horizontal weight. After we discard also long walks and families of small mass, at most a constant times $p$ walks remain, each of mass at least a constant times $w$, and together they keep nearly all of the lower bound $pw/4$ (\cref{prop:retained}). As in \cite[Proposition~5.2 and Lemma~5.4]{Kah06}, pruning the set of horizontal arcs, in at most $3p$ rounds (\cref{lem:pruning}), leaves only arcs aligned with the Hubbard tree (\cref{lem:aligned}). The iterate $g$ leaves room for all these rounds, so the arcs used at the start and at time $5p$ by the walks that were kept survive them. At time $5p$ each walk runs along the lift of the tree by $f^{5p}$. All walks along one initial arc cross the same disjoint flags of this lift, each the set of edges at one vertex of one block (\cref{def:treecg}), at least $2^5=32$ of them (\cref{lem:flags}, \cite[Corollary~4.10]{Kah06}), and the classes they use in each flag have width at most $2w$. So the walks along one arc have mass at most $w/16$ together. There are at most $3p$ horizontal arcs, and $3pw/16$ is less than the mass that was kept.

\emph{From returns to the size of a copy.} We now outline the proof that $N\subset D(a,Cr)$ for a primitive copy $N$ of period $p$, with center $a$ and tuning map $\tau\colon M\to N$, the inverse of straightening. Let $R_c(Z)=B(c)+Z^2+O(Z^4)$ be the return $f_c^p$ near $0$, in the affine coordinate that makes its second coefficient $1$. Its critical value $B$ is a polynomial in $c$ that vanishes at $a$, with $\rho'(a)=2B'(a)$. By~\eqref{eq:critical} it is bounded on $N$ by an absolute constant. Let $\Omega$ be the component of $\{|B|<L\}$ that contains $N$, where the absolute constant $L$ exceeds $|B|$ on $N$ and on the charts used below. By the maximum principle $\Omega$ is simply connected. Since $B/L$ maps $\Omega$ into $\mathbb D$ and vanishes at $a$, Schwarz's lemma bounds the conformal radius of $\Omega$ at $a$ by $L/|B'(a)|=2Lr$. So if $N$ has bounded hyperbolic diameter in $\Omega$, Koebe's theorem puts $N$ in $D(a,Cr)$. It remains to bound this diameter.

Fix $y\ne0$ in $M$, so that the maps of class $y$ have nonzero critical value, which the charts use, and let $\pi_\Omega\colon\Omega\to\mathbb D$ be a Riemann map with $\pi_\Omega(\tau(y))=0$. Lyubich's hybrid classes \cite{Lyu99} give, in finitely many charts of the Banach space of quadratic-like germs on a fixed disk for each chart, whose data do not depend on $p$, an analytic equation $\Psi_i(R_c)=0$ for the parameters at which the quadratic-like restriction of $R_c$ singled out by the chart is hybrid equivalent to $f_y$. Every primitive copy of period $p$ contains such a parameter. To select $N$ we add a homotopy condition. Let $X_p$ be the set of parameters $c$ at which $0, f_c(0), \dots, f_c^{p-1}(0)$ are distinct and $f_c^p(0)$ avoids $f_c^i(0)$ for $0<i<p$. We use the chart only at parameters $c$ with a path from $0$ to $f_c^p(0)$, inside the target of the restriction, that can be continued, along a path from $c$ to $a$ in $X_p$, to the constant path, without ever meeting the points $f_c^i(0)$, $0<i<p$. Two centers of period $p$ cannot be joined in this way, by the uniqueness in Thurston's characterization of rational maps (\cref{lem:sheet}), so the only possible zero in the chart is $\tau(y)$, and that zero is simple (\cref{sec:charts}). So the quotient $\pi_\Omega(c)/\Psi_i(R_c)$ is holomorphic on the part of the chart in $\Omega$. We show that it is bounded there, by a constant that depends only on $y$. At $c=\tau(y')$, for $y'$ near $y$, $\Psi_i(R_c)$ is small in some chart, so $\tau(y')$ is then close to $\tau(y)$ in the hyperbolic metric of $\Omega$. Finitely many $y$ give a bound for the hyperbolic diameter in $\Omega$ of the image under $\tau$ of $M$ minus a small disk about $0$, and the image of that disk is enclosed by that of its boundary circle.

The maximum principle by itself does not bound the quotient, since it says nothing at the edge of a chart. But where the quotient is large, $\Psi_i(R_c)$ is small, and the restriction of $R_c$ is close to a quadratic-like germ hybrid equivalent to $f_y$. The filled Julia set of this restriction need not be connected, so \cref{thm:main} does not apply to $f_c$. We therefore compose $f_c$ with a diffeomorphism close to the identity, supported near the set $K_0$ containing $0$ that corresponds to the filled Julia set of the germ (\cref{prop:replace}), so that the return becomes an affine conjugate of the germ near its filled Julia set. The iterates of the new map up to time $8p$ are nearly holomorphic. We prove \cref{thm:main} for such maps too, as \cref{thm:general}; it gives the new cycle a definite annulus, which survives the change back to $f_c$. So wherever an equation is small, the return has a quadratic-like restriction of definite modulus close to a map of class $y$, and $c$ lies well inside some chart (\cref{prop:interior,lem:limitchart}). For the edges of the charts we multiply the quotients by weights, built from $e^{|c|^2}$ and finitely many Taylor coefficients of $R_c$, that favor the charts in whose middle $R_c$ lies. A large value at the edge of one chart is then exceeded in another, and a maximum inside a chart is impossible, because the factor $e^{|c|^2}$ makes the logarithm of the weighted quotient strictly subharmonic. So the quotients are bounded (\cref{prop:maximum}).

\Cref{app:marking} proves \cref{thm:marking} and the facts used in \cref{sec:setting,sec:walks,sec:align}, and builds the faces of the ray graphs that \cref{lem:copylift} uses; \cref{app:fibers} is independent of \crefrange{sec:setting}{sec:size}.

\section{The setting}\label{sec:setting}

\subsection{Pairs and their iterates}\label{ssec:psiql}

\Cref{sec:return,sec:parabolic} apply the estimate to planar pairs that are only nearly holomorphic, so we set up pairs in a generality that covers them and $\psi$-quadratic-like maps; a reader of \cref{thm:main} alone takes the dilatation $1$ and the usual structures.

A \emph{pair} $F=(i,f)\colon U'\to U$ consists of a domain $U\subset\mathbb C$ conformally equivalent to the disk, a Riemann surface $U'$ homeomorphic to the disk, a proper holomorphic map $f\colon U'\to U$ of degree two, and an orientation preserving smooth immersion $i\colon U'\to U$. A $\psi$-quadratic-like map \cite[Definition~7.1]{Kah06} is a pair in which $i$ is holomorphic, together with a full non-degenerate continuum $K\subset U$, its filled Julia set, such that $i^{-1}(K)=f^{-1}(K)$ and this set $K'$ is connected. Then $i$ maps $K'$ bijectively onto $K$, as Kahn remarks there, and is injective on a neighborhood of $K'$ (\cref{ssec:iterimm}). The width of $F$ is
\[
W(F)=1/\modulus(U\setminus K).
\]
A quadratic-like map with connected filled Julia set gives a $\psi$-quadratic-like map with $i$ the inclusion. So does $f_c\colon\{G_c<1/2\}\to\{G_c<1\}$ for $c\in M$, where $G_c$ is the Green function, and then $W(F)=2\pi$. A \emph{planar pair} is the restriction $f\colon f^{-1}(U)\to U$ of a proper map $f\colon\mathbb C\to\mathbb C$ of degree two that is smooth, a local diffeomorphism off one critical point and holomorphic near it, where $U$ contains the critical value and $f^{-1}(U)\Subset U$; here $i$ is the inclusion and $U'=f^{-1}(U)$, a disk, carries the structure pulled back by $f$, which is the usual one near the critical point.

A pair is iterated by Kahn's pullback \cite[\S7.3]{Kah06}. The fiber product $U_2$, the set of $(x,y)\in U'\times U'$ with $i(x)=f(y)$, is a surface on which $f_1(x,y)=x$ is proper of degree two and $i_1(x,y)=y$ is a local homeomorphism; the critical points of $f_1$ are the points $(x,y)$ with $y$ critical for $f$, and the fiber of $f_1$ over $x$ corresponds to $f^{-1}(i(x))$ \cite[Lemma~7.7 and the proof of Lemma~7.9]{Kah06}. Repeating, we obtain pullbacks $(i_n,f_n)\colon U_{n+1}\to U_n$ for $n\ge0$, requiring only that the iterated $i_n$ be local homeomorphisms, with $(i_0,f_0)=(i,f)$, $U_0=U$, $U_1=U'$ and $i_n\circ f_{n+1}=f_n\circ i_{n+1}$, as long as each $U_n$ is a disk. We give $U_{n+1}$ the structure $\sigma_{n+1}$ pulled back from $U_n$ by $f_n$, starting from the usual structure $\sigma_0$ on $U$ and the given one $\sigma_1$ on $U'$. The structure $\sigma_{n+1}$ is smooth off the finitely many critical points of $f_0\circ\dots\circ f_n$, and it extends over each critical point of $f_n$, since a double cover of a punctured disk is a punctured disk; so $f_n$ is holomorphic and $i_n$ is a local homeomorphism. For $0\le t\le n$ we write $f^t=f_{n-t}\circ\dots\circ f_{n-1}\colon U_n\to U_{n-t}$, a composite of $t$ distinct maps and in general not an iterate of one map, and $\iota_n\colon U_n\to U$ for the composite of the $i_k$; the map $f^t$ is holomorphic, and $\sigma_n$ is the structure pulled back by $f^n$. If $F$ is $\psi$-quadratic-like, Kahn shows that every $(i_n,f_n)$ is $\psi$-quadratic-like with the quadratic-like germ of $F$ \cite[Lemma~7.11 and \S7.3.2]{Kah06}, and all the $\iota_n$ are holomorphic. For a planar pair, $U_n$ is identified with $f^{-n}(U)$ by the last coordinate, $\iota_n$ with the inclusion, $f^t$ with the restriction of the $t$-th iterate of $f$ to $f^{-n}(U)$, and $\sigma_n$ with the structure pulled back by $f^n$.

The \emph{dilatation} of $F$ up to time $N$ is the least $\kappa\ge1$ such that $\iota_n\colon(U_n,\sigma_n)\to U$ is $\kappa$-quasiregular for $0\le n\le N$, and $\infty$ if there is none. It is $1$ for $\psi$-quadratic-like maps. For a planar pair it is the largest dilatation of $f^n$ on $f^{-n}(U)$, $n\le N$, in the usual structure of the plane.

\subsection{Primitive cycles and local widths}\label{ssec:widths}

A \emph{primitive cycle of period $p\ge2$} of a pair $F$ consists of pairwise disjoint full non-degenerate continua $K_0,\dots,K_{p-1}$ in $U$ with union $\mathcal K$, such that $i$ maps $i^{-1}(\mathcal K)$ bijectively onto $\mathcal K$ and, with $K'_j=i^{-1}(K_j)$ and indices modulo $p$, $K'_0=f^{-1}(K_1)$ contains the critical point of $f$ and $f$ maps $K'_j$ homeomorphically onto $K_{j+1}$ for $j\ne0$. Since $i$ is a local homeomorphism, it is injective on a neighborhood of the compact set $i^{-1}(\mathcal K)$. The definitions of cycles and markings use only that $i$ is a local homeomorphism, so they apply to the pullbacks $(i_n,f_n)$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:iterates}
Let $F$ have a primitive cycle $\mathcal K$ of period $p$. Then every $U_n$ is a disk, $\iota_n$ maps $\mathcal K_{(n)}=\iota_n^{-1}(\mathcal K)$ bijectively onto $\mathcal K$, and $(i_n,f_n)$ has the primitive cycle $\mathcal K_{(n)}$ of period $p$, whose components are the sets $\iota_n^{-1}(K_j)$. The critical values of $f^n\colon U_n\to U$ lie in $\mathcal K$.
\end{lemma}

\begin{proof}
The argument is Kahn's for \cite[Lemma~7.11]{Kah06}; we give it in \cref{ssec:iterimm}.
\end{proof}

If $F$ is $\psi$-quadratic-like and primitively renormalizable with period $p$, its small filled Julia sets $K_0,\dots,K_{p-1}$, labeled so that $K_0$ contains the image under $i$ of the critical point of $f$ and $K_{j+1}$ is the image of $K_j$ under the germ of $F$, form a primitive cycle. For each $j$ let $\pi w_j$ be the hyperbolic length of the geodesic in $U\setminus\mathcal K$ around $K_j$, the one that separates $K_j$ from the other $K_i$ and from $\partial U$; we call $w_j$ the local width of $K_j$. Put $w=w_0$.

The canonical renormalization $RF$ of a primitively renormalizable $\psi$-quadratic-like map is the dynamical localization of $(\iota_p,f^p)\colon U_p\to U$ at $K_0$ with the removal of $\mathcal K$ \cite[\S\S7.4.1--7.4.3]{Kah06}: its range $V$ is $K_0$ glued to the annular cover of $U\setminus\mathcal K$ that belongs to the loops around $K_0$, its domain is built in the same way from $U_p\setminus(f^p)^{-1}(\mathcal K)$ and $\iota_p^{-1}(K_0)$, and its two maps are the lifts of $\iota_p$ and $f^p$. As Kahn observes \cite[\S7.4.2]{Kah06}, the core curve of $V\setminus K(RF)$ then covers the geodesic around $K_0$ once, so
\begin{equation}\label{eq:wRF}
W(RF)=w.
\end{equation}
For dilatation $1$ the following lemma uses McMullen's comparison argument \cite[Theorem~9.3]{McM94}, see \cite[(4.6)]{KKL26}.

\begin{lemma}\label{lem:localwidths}
Let $F$ have a primitive cycle of period $p$ and dilatation $\kappa$ up to time $p$. Then $w/(2\kappa)\le w_j\le\kappa w$ for every $j$.
\end{lemma}

\begin{proof}
Let $1\le t\le p$. By \cref{lem:iterates} the map $f^t\colon U_t\setminus(f^t)^{-1}(\mathcal K)\to U\setminus\mathcal K$ is a holomorphic covering for $\sigma_t$, and it maps the component $K^{(t)}_i=\iota_t^{-1}(K_i)$ onto $K_{i+t}$ with degree $e$, where $e$ is $2$ if $K_0$ occurs among $K_i,\dots,K_{i+t-1}$ and $1$ otherwise. Local widths of ends multiply by the degree under finite coverings, so the end $K^{(t)}_i$ has local width $e\,w_{i+t}$ in $U_t\setminus(f^t)^{-1}(\mathcal K)$, and at most $e\,w_{i+t}$ in the larger surface $U_t\setminus\mathcal K_{(t)}$, by the Schwarz--Pick lemma. Let $\sigma'$ be the structure on $U_t$ pulled back by the immersion $\iota_t$. The identity $(U_t,\sigma_t)\to(U_t,\sigma')$ is $\kappa$-quasiconformal and lifts to the annular covers of the end $K^{(t)}_i$, whose moduli are the reciprocals of the local widths, so the local width for $\sigma'$ is at most $\kappa e\,w_{i+t}$. Now $\iota_t\colon(U_t\setminus\mathcal K_{(t)},\sigma')\to U\setminus\mathcal K$ is holomorphic and carries a small loop around $K^{(t)}_i$ to a small loop around $K_i$, being injective near $\mathcal K_{(t)}$; by the Schwarz--Pick lemma again, $w_i\le\kappa e\,w_{i+t}$. For $j\ne0$, taking $i=j$ and $t=p-j$ gives $e=1$ and $w_j\le\kappa w$; taking $i=0$ and $t=j$ gives $e=2$ and $w\le2\kappa w_j$.
\end{proof}

\subsection{Arcs and canonical weighted arc diagrams}\label{ssec:wad}

Let $S$ be a Riemann surface of finite type with $\chi(S)<0$ and non-empty ideal boundary. We use Kahn's language \cite[\S\S2.1--2.3]{Kah06}. A proper path in $S$ joins two ends, and an arc is a proper homotopy class of non-trivial embedded proper paths. Arcs are disjoint if they have disjoint representatives, and $\langle\alpha,\beta\rangle$ is the minimal number of intersections of representatives. An arc diagram is a set of pairwise disjoint arcs; it has at most $3|\chi(S)|$ elements \cite[\S2.2]{Kah06}. A weighted arc diagram, or WAD, assigns non-negative weights to the arcs of an arc diagram; finite coverings pull WADs back.

Let $\pi\colon\mathbb D\to S$ be the universal covering; $\pi$ extends to the complement in $\partial\mathbb D$ of the limit set of its deck group, onto the ideal boundary of $S$; we call the components of this complement \emph{ideal intervals}. For two ideal intervals $I\ne J$, the disk with horizontal sides $I$ and $J$ is a quadrilateral $Q(I,J)$, conformally equivalent to $[0,a]\times[0,1]$ with $I$ and $J$ going to the horizontal sides. If $a>2$, removing the two buffers $[0,1]\times[0,1]$ and $[a-1,a]\times[0,1]$ leaves the rectangle $Q_{\rm can}(I,J)$ with its vertical foliation. These rectangles are pairwise disjoint \cite[Lemma~2.3]{Kah06}, and the image of $Q_{\rm can}(I,J)$ in $S$ is an embedded foliated rectangle, the canonical rectangle of the arc $\alpha$ that $I$ and $J$ determine. Its leaves represent $\alpha$, and its width $a-2$ is the canonical weight $W_{\rm can}(S,\alpha)$. An arc that comes from a pair with $a\le2$, or from no pair because it has an end at a cusp of $S$, has canonical weight $0$. The canonical WAD of $S$ is $\alpha\mapsto W_{\rm can}(S,\alpha)$, and it has the following properties.
\begin{enumerate}
\item\label{it:max} For every arc $\alpha$, the extremal width of the family of all proper paths representing $\alpha$ is at most $W_{\rm can}(S,\alpha)+2$ \cite[Lemma~2.4]{Kah06}.
\item\label{it:cov} If $S'\to S$ is a finite covering, the canonical WAD of $S'$ is the pullback of that of $S$ \cite[Lemma~2.5]{Kah06}.
\item\label{it:imm} If $\phi\colon S'\to S$ is holomorphic, both ends of an arc $\alpha$ of $S'$ are proper ends of $\phi$, that is, $\phi(x_k)$ leaves every compact set of $S$ whenever $x_k$ tends to such an end \cite[\S2.6]{Kah06}, and $\phi$ is homotopic, relative to collars of these ends, to a homeomorphism onto $S$, then $W_{\rm can}(S',\alpha)\le W_{\rm can}(S,\phi(\alpha))$ \cite[Lemma~2.6]{Kah06}. If $\phi$ is only $\kappa$-quasiregular, then $W_{\rm can}(S',\alpha)+2\le\kappa\big(W_{\rm can}(S,\phi(\alpha))+2\big)$. Indeed, $\phi$ is holomorphic for the structure $\sigma'$ it pulls back, and the identity from $S'$ to $(S',\sigma')$ is $\kappa$-quasiconformal; it lifts to the universal covers and changes the width $a$ of the quadrilateral $Q(I,J)$ by a factor at most $\kappa$, and $W_{\rm can}+2=\max(a,2)$.
\item\label{it:thick} Suppose that $S$ has no cusps. For an end $E$ of $S$ let $W(E)$ be its local width, the length of the peripheral geodesic divided by $\pi$, and $X|E$ the sum of the canonical weights of the arcs with an end at $E$, an arc with both ends at $E$ counted twice. Then $X|E\le W(E)$ for every $E$, and $\sum_E\big(W(E)-X|E\big)=O(|\chi(S)|+\#\{\text{ends}\})$ \cite[Theorem~3.9]{KL26}, in the form of \cite[(A.2) and Theorem~A.3]{KKL26}.
\end{enumerate}

In the situation of \cref{ssec:widths} let $X$ be the canonical WAD of $U\setminus\mathcal K$. An arc is horizontal if both its ends are among the $K_j$, and vertical if it joins some $K_j$ to $\partial U$; $X^h$ and $X^v$ are the restrictions of $X$ to horizontal and to vertical arcs, and $\|X^h\|$, $\|X^v\|$ their total weights. The canonical rectangles carry the transverse measure $dx$ in the coordinates $(x,y)\in Q_{\rm can}$, and we call the measure of a measurable set of leaves its \emph{mass}. We orient the leaves of each horizontal rectangle in one direction.

\begin{lemma}\label{lem:lengtharea}
Let $Y$ be a Riemann surface and $\phi\colon Y\to U$ a $\kappa$-quasiregular map. Let $\mathcal L$ be a measurable set of leaves of canonical rectangles of $U\setminus\mathcal K$, counted with finite multiplicities, and for each $\ell\in\mathcal L$ let $\tilde\ell$ be a union of paths in $Y$ that avoid the critical points of $\phi$ and are mapped by $\phi$ homeomorphically onto portions of $\ell$, disjoint within $\ell$, the sets $\tilde\ell$ being pairwise disjoint. If $\rho$ is a Borel metric on $Y$ and each $\tilde\ell$ has $\rho$-length at least $L$, where $L\ge0$, then $L^2$ times the mass of $\mathcal L$ is at most $\kappa$ times the outer $\rho$-area of the union of the sets $\tilde\ell$.
\end{lemma}

\begin{proof}
This is the length--area argument, carried out in charts where $\phi$ is injective (\cref{ssec:measurable}).
\end{proof}

The sets of leaves to which we apply \cref{lem:lengtharea} in \cref{sec:walks,sec:align} are Borel (\cref{lem:borel}).

With $\phi$ the identity, \cref{lem:lengtharea} shows that the mass of a measurable set of leaves is at most its extremal width, the flat metric $|dz|$ of the coordinates $(x,y)$ on these leaves shows the reverse, and \cref{lem:lengtharea} also shows that leaves of canonical rectangles of distinct arcs contribute additively to the width of any family they overflow.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:weights}
Let $F$ have a primitive cycle of period $p$ and dilatation $\kappa$ up to time $p$, and let $\mathbb A\subset U\setminus\mathcal K$ be an annulus that separates $\mathcal K$ from $\partial U$. Then $\|X^v\|\le1/\modulus(\mathbb A)$, $\sum_j\big(w_j-X|K_j\big)=O(p)$, and
\[
\frac{pw}{4\kappa}-O(p)-\frac1{2\modulus(\mathbb A)}\ \le\ \|X^h\|\ \le\ \frac{p\kappa w}2 .
\]
\end{lemma}

\begin{proof}
Each vertical leaf runs from $\partial U$ to some $K_j$, so it crosses $\mathbb A$. A metric of area close to $1/\modulus(\mathbb A)$ giving length at least $1$ to every path crossing $\mathbb A$ therefore gives length at least $1$ to every vertical leaf, and \cref{lem:lengtharea} with $\phi$ the identity gives $\|X^v\|\le1/\modulus(\mathbb A)$. The surface $U\setminus\mathcal K$ has $|\chi|=p-1$ and $p+1$ ends, so \cref{ssec:wad}\cref{it:thick} gives $\sum_j(w_j-X|K_j)=O(p)$. Since $\sum_jX|K_j=2\|X^h\|+\|X^v\|$ and $\sum_jw_j\ge pw/(2\kappa)$ by \cref{lem:localwidths}, the lower bound follows. The upper bound is $2\|X^h\|\le\sum_jX|K_j\le\sum_jw_j\le p\kappa w$.
\end{proof}

For a $\psi$-quadratic-like map we take $\mathbb A=U\setminus K$, the complement of the filled Julia set, and $1/\modulus(\mathbb A)=W(F)$.

\begin{remark*}
\Cref{thm:main} bounds $W(F)$ from below by a multiple of $p\,W(RF)$, up to an error~$p$. No inequality in the other direction holds: even at a fixed period, $W(F)/W(RF)$ can be arbitrarily large. Let $c$ be the center of a primitive copy, remove from the disk $\{G_c<T\}$ the points of the external ray of angle~$0$ at potential at least~$\varepsilon$, let $U$ be the slit disk and $U'$ its preimage under $f_c$, and let $F=f_c\colon U'\to U$. As $\varepsilon\to0$ the slit approaches the $\beta$-fixed point, which lies on $K$, so $W(F)\to\infty$ by \cref{lem:circle}, while $W(RF)$ stays bounded, since the $\beta$-fixed point lies in none of the small filled Julia sets. We do not know whether the factor $p$ in \cref{thm:main} can be replaced by a function of $p$ that grows faster.
\end{remark*}

\subsection{The superstable model and the marking}\label{ssec:model}

Let $F$ be a $\psi$-quadratic-like map that is primitively renormalizable with period $p$. The straightening of $F$ lies in a small copy of $M$ of period $p$, and we let $P(z)=z^2+c_\circ$ be its center, the superstable model \cite[\S4.1]{Kah06}; Kahn writes $F$ for our $P$ and $f$ for our $F$. Let $O$ be the superattracting cycle of $P$ and $D=D_0\cup\dots\cup D_{p-1}$ the closure of its immediate basin, $D_j$ containing $P^j(0)$. The $D_j$ are disjoint closed Jordan domains \cite[\S4.1]{Kah06}. Kahn states the comparison of $F$ with $P$ for quadratic polynomials and quadratic-like maps \cite[Lemma~4.1 and the remark after it]{Kah06}. We prove it for primitively renormalizable $\psi$-quadratic-like maps (\cref{thm:marking}, proved in \crefrange{ssec:iterimm}{ssec:graphcopy}); planar pairs are marked through the map of the plane, as explained after the theorem.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:marking}
Let $F=(i,f)\colon U'\to U$ be a $\psi$-quadratic-like map that is primitively renormalizable with period $p$, with small filled Julia sets $\mathcal K=K_0\cup\dots\cup K_{p-1}$, and let $P$ and $D$ be as above. Then there are orientation preserving homeomorphisms
\[
h\colon\mathbb C\setminus D\to U\setminus\mathcal K,\qquad\tilde h\colon\mathbb C\setminus P^{-1}(D)\to U'\setminus f^{-1}(\mathcal K)
\]
with $f\circ\tilde h=h\circ P$ and $i\circ\tilde h\simeq h$ on $\mathbb C\setminus P^{-1}(D)$, as maps into $U\setminus\mathcal K$. For every $n\ge1$ the immersion $\iota_n\colon U_n\setminus\iota_n^{-1}(\mathcal K)\to U\setminus\mathcal K$ is homotopic, as a map into $U\setminus\mathcal K$ and relative to a neighborhood of $\iota_n^{-1}(\mathcal K)$, to the restriction of a homeomorphism $\Phi_n\colon U_n\to U$ with $\Phi_n(\iota_n^{-1}(\mathcal K))=\mathcal K$.
\end{theorem}

For a quadratic-like map, with $i$ the inclusion, $h$ is what Kahn calls a Thurston equivalence between $P$ and $F$, and $\tilde h$ is its lift \cite[\S4.1, after Lemma~4.1]{Kah06}; the first assertion extends this comparison to immersions. Here $\iota_n^{-1}(\mathcal K)=\mathcal K_{(n)}$ is the cycle of $(i_n,f_n)$ (\cref{lem:iterates}). The other components of $(f^n)^{-1}(\mathcal K)$ are not removed from $U_n$; with them removed the surface has more ends than $U\setminus\mathcal K$. Homeomorphisms between surfaces of this kind are always understood to map the outer end, at $\infty$ or at the boundary of the disk, to the outer end.

Let $F$ be a pair with a primitive cycle $\mathcal K$ of period $p$, and let $P$ be the center of a small copy of $M$ of period $p$ whose closed immediate basins $D_0,\dots,D_{p-1}$ are pairwise disjoint. We say that $F$ is \emph{marked by $P$ up to time $N$} if the following hold. For $0\le n<N$ there are orientation preserving homeomorphisms $h\colon\mathbb C\setminus D\to U_n\setminus\mathcal K_{(n)}$ and $\tilde h\colon\mathbb C\setminus P^{-1}(D)\to U_{n+1}\setminus f_n^{-1}(\mathcal K_{(n)})$ with $f_n\circ\tilde h=h\circ P$ and $i_n\circ\tilde h\simeq h$ as maps into $U_n\setminus\mathcal K_{(n)}$. For $1\le n\le N$ there is a homeomorphism $\Phi_n\colon U_n\to U$ with $\Phi_n(\mathcal K_{(n)})=\mathcal K$ such that $\iota_n\colon U_n\setminus\mathcal K_{(n)}\to U\setminus\mathcal K$ is homotopic to $\Phi_n$, as a map into $U\setminus\mathcal K$ and relative to a neighborhood of $\mathcal K_{(n)}$. A primitively renormalizable $\psi$-quadratic-like map is marked by its superstable model up to every time, since each $(i_n,f_n)$ has the germ of $F$ and \cref{thm:marking} applies to it with the same model.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:planarmarking}
Let $F$ be a planar pair with a primitive cycle $\mathcal K$ of period $p$, the restriction of a map $f$ of the plane, and let $P$ be as above. If the first conclusion of \cref{thm:marking} holds for $f\colon\mathbb C\to\mathbb C$, with $\mathbb C$ in place of $U$ and $U'$, then $F$ is marked by $P$ up to every time.
\end{lemma}

We prove \cref{lem:planarmarking} in \cref{ssec:reduction}. For the maps $f_c\circ\varphi$ of \cref{sec:parabolic} its hypothesis is \cref{lem:replacementmarking}, and for $f_c$ itself, with $c$ in the copy centered at the parameter of $P$, it is \cref{prop:polymarking}.

We use the marking through one consequence for the iterates.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:hnt}
Let $F$ be marked by $P$ up to time $N$, let $h,\tilde h$ be the homeomorphisms of the marking for $n=0$ and $\Phi_n$, $1\le n\le N$, those of its second condition, with $\Phi_0=\mathrm{id}$, and for $0\le t\le n\le N$ put $U_n^t=U_n\setminus(f^t)^{-1}(\mathcal K_{(n-t)})$. For $0\le t\le n\le N$ there are homeomorphisms $h_{n,t}\colon\mathbb C\setminus P^{-t}(D)\to U_n^t$, with $h_{n,0}=\Phi_n^{-1}\circ h$, such that
\[
f^t\circ h_{n,t}=h_{n-t,0}\circ P^t
\]
and $h_{n,t}$ is homotopic in $U_n^0$ to $h_{n,0}$. Thus $h_{n,t}$ and $h_{n-t,0}$ identify the covering $f^t\colon U_n^t\to U_{n-t}^0$ with the covering $P^t\colon\mathbb C\setminus P^{-t}(D)\to\mathbb C\setminus D$.
\end{lemma}

\begin{proof}
We construct them with $f_{n-1}\circ h_{n,t}=h_{n-1,t-1}\circ P$ for $t\ge1$, such that $h_{n,t+1}$ is homotopic in $U_n^t$ to the restriction of $h_{n,t}$. First let $t=1\le n$. By induction on $n$ from the definition of the pullback, since fiber products paste, $U_n$ is the fiber product of $\iota_{n-1}\colon U_{n-1}\to U$ and $f\colon U_1\to U$, with projections $f_{n-1}$ and $i_1\circ\dots\circ i_{n-1}$, and $\iota_n=i\circ i_1\circ\dots\circ i_{n-1}$. As $\iota_{n-1}\circ h_{n-1,0}\simeq h$ in $U\setminus\mathcal K$, we may lift the homotopy from $h\circ P$ to $\iota_{n-1}\circ h_{n-1,0}\circ P$ through the covering $f\colon U_1\setminus f^{-1}(\mathcal K)\to U\setminus\mathcal K$, starting at $\tilde h$. If $h'$ is its end, $h_{n,1}=(h_{n-1,0}\circ P,h')$ maps $\mathbb C\setminus P^{-1}(D)$ into $U_n^1$, and it is a homeomorphism, since path lifting carries the two points of each fiber of $P$ to the two points of the corresponding fiber of $f_{n-1}$. Moreover $\iota_n\circ h_{n,1}=i\circ h'\simeq i\circ\tilde h\simeq h\simeq\iota_n\circ h_{n,0}$ in $U\setminus\mathcal K$, and composing with the homotopy from $\iota_n$ to $\Phi_n$ and with $\Phi_n^{-1}$ gives a homotopy $G_n$ from $h_{n,0}$ to $h_{n,1}$ in $U_n^0$. For $1\le t<n$, lift $G_{n-t}\circ P^t$ through the covering $f^t\colon U_n^t\to U_{n-t}^0$, starting at $h_{n,t}$, and let $h_{n,t+1}$ be its end. It is a homeomorphism onto $U_n^{t+1}$ for the same reason, the lifted homotopy is the required one, and projecting it by $f_{n-1}$ and using the uniqueness of lifts gives $f_{n-1}\circ h_{n,t+1}=h_{n-1,t}\circ P$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:filling}
Let $0\le t\le n\le N$, and fill the components of $(f^t)^{-1}(\mathcal K_{(n-t)})$ other than those of $\mathcal K_{(n)}$, and the corresponding components of $P^{-t}(D)$. Then $h_{n,t}$, changed in collars of the filled sets, becomes a homeomorphism $\mathbb C\setminus D\to U_n^0$ that carries every arc to the same arc as $h_{n,0}=\Phi_n^{-1}\circ h$.
\end{lemma}

Through these identifications we transfer arcs and WADs between $U_n^t$ and $\mathbb C\setminus P^{-t}(D)$, together with disjointness and intersection numbers (\cref{ssec:wad}), lifts under $f^t$ and $P^t$, alignment with $\mathcal T^t$ (\cref{ssec:trees}) and realization (\cref{sec:align}); horizontal and vertical arcs correspond. We prove \cref{lem:filling} in \cref{ssec:iterimm}. The map $h_{n,t}$ has to be changed because it may twist without limit near the boundaries of the filled sets, and arcs are compared there through fundamental groups because the homotopy from $h_{n,t}$ to $h_{n,0}$ need not be proper.

\subsection{Hubbard trees and trees of complete graphs}\label{ssec:trees}

The Hubbard tree $\mathcal T$ of $P$ is the path hull of $D$ in the filled Julia set of $P$ \cite[\S4.2]{Kah06}, Kahn's form of the tree of Douady and Hubbard \cite[Expos\'e~IV, \S3]{DH84}, that is, the union of $D$ and the regulated arcs between the centers $P^j(0)$ of the disks $D_j$, which cross bounded Fatou components only along internal rays (\cref{ssec:modelfacts}). It is a disked tree \cite[Definition~4.3]{Kah06} with disks $D_0,\dots,D_{p-1}$, and $P(\mathcal T)=\mathcal T$ (\cref{ssec:modelfacts}). A path in $\mathbb C\setminus D$ is aligned with $\mathcal T$ if it lies in the closure of one component of $\mathcal T\setminus D$, and an arc is aligned if it has an aligned representative. The aligned arcs are the edges of a graph $\mathcal H$ on the disks of $D$ (\cref{fig:trees}, and \cref{fig:hubbard4} for a center of period $4$). For $l\ge0$ let $\mathcal T^l=P^{-l}(\mathcal T)$, a disked tree whose disks are the components of $D^l=P^{-l}(D)$, and $\mathcal H_l$ the graph of arcs aligned with $\mathcal T^l$ \cite[\S4.7]{Kah06}.

\begin{definition}\label{def:treecg}
A \emph{tree of complete graphs} is a connected graph $\Gamma$ which is the union of complete subgraphs, its \emph{blocks}, each with at least two vertices and no two with a common edge, such that whenever distinct blocks $Q,Q'$ contain a vertex $v$, the sets $Q\setminus v$ and $Q'\setminus v$ lie in different components of $\Gamma\setminus v$. For a vertex $v$ of a block $Q$, the \emph{flag} $\Pi(v,Q)$ is the set of edges of $Q$ at $v$. The \emph{incidence graph} $T(\Gamma)$ has as vertices the vertices and the blocks of $\Gamma$, a vertex $v$ being joined to a block $Q$ when $v\in Q$.
\end{definition}

This is the notion of \cite[\S4.3]{Kah06}, where the blocks through $v$ correspond one-to-one to the components of $\Gamma\setminus v$. Each $\mathcal H_l$ is a tree of complete graphs whose blocks correspond to the components of $\mathcal T^l\setminus D^l$ \cite[\S\S4.3, 4.7]{Kah06}, and $P^l$ maps every block of $\mathcal H_l$ bijectively onto a block of $\mathcal H$, hence every flag of $\mathcal H_l$ bijectively onto a flag of $\mathcal H$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
\coordinate (v) at (0,0);
\coordinate (u) at (0.9,1.1);
\coordinate (v1) at (1.9,0);
\coordinate (w) at (2.9,1.1);
\coordinate (v2) at (3.8,0);
\coordinate (vp) at (5.1,0);
\coordinate (d) at (0.05,2.0);
\draw (0.95,0.4) -- (v) (0.95,0.4) -- (u) (0.95,0.4) -- (v1) (2.85,0.4) -- (v1) (2.85,0.4) -- (w) (2.85,0.4) -- (v2) (v2) -- (vp) (u) -- (d);
\foreach \p in {v,u,v1,w,v2,vp,d} {\filldraw[fill=gray!25] (\p) circle (0.22);}
\node[below=4pt,text height=1.6ex,text depth=0.25ex] at (v) {$v$};
\node[below=4pt,text height=1.6ex,text depth=0.25ex] at (v1) {$v_1$};
\node[below=4pt,text height=1.6ex,text depth=0.25ex] at (v2) {$v_2$};
\node[below=4pt,text height=1.6ex,text depth=0.25ex] at (vp) {$v'$};
\begin{scope}[xshift=6.8cm]
\coordinate (v) at (0,0);
\coordinate (u) at (0.9,1.1);
\coordinate (v1) at (1.9,0);
\coordinate (w) at (2.9,1.1);
\coordinate (v2) at (3.8,0);
\coordinate (vp) at (5.1,0);
\coordinate (d) at (0.05,2.0);
\draw (u) -- (v1) (w) -- (v2) (u) -- (d);
\draw[very thick] (v) -- (u) (v) -- (v1) (v1) -- (w) (v1) -- (v2) (v2) -- (vp);
\foreach \p in {v,u,v1,w,v2,vp,d} {\fill (\p) circle (2pt);}
\node[below=3pt,text height=1.6ex,text depth=0.25ex] at (v) {$v$};
\node[below=3pt,text height=1.6ex,text depth=0.25ex] at (v1) {$v_1$};
\node[below=3pt,text height=1.6ex,text depth=0.25ex] at (v2) {$v_2$};
\node[below=3pt,text height=1.6ex,text depth=0.25ex] at (vp) {$v'$};
\node at (0.95,0.38) {$Q_0$};
\node at (2.85,0.38) {$Q_1$};
\node[above=2pt] at (4.45,0) {$Q_2$};
\end{scope}
\end{tikzpicture}
\caption{Left: schematic of a disked tree, with its disks in gray; the closures of the four components of the tree minus its disks meet three, three, two and two disks. Right: its graph of aligned arcs, a tree of complete graphs $\Gamma$ with four blocks, one for each component. The path from $v$ to $v'$ in $T(\Gamma)$ is $v,Q_0,v_1,Q_1,v_2,Q_2,v'$, so $q=3$ in \cref{lem:flags}; the flags $\Pi(v,Q_0)$, $\Pi(v_1,Q_1)$ and $\Pi(v_2,Q_2)$, drawn thick, are pairwise disjoint, and every edge path from $v$ to $v'$ has an edge in each.}
\label{fig:trees}
\end{figure}

\needspace{4\baselineskip}
\begin{lemma}[{adapted from \cite[Lemma~4.4]{Kah06}}]\label{lem:flags}
Let $\Gamma$ be a tree of complete graphs and $v\ne v'$ vertices of $\Gamma$. Then $T(\Gamma)$ is a tree. Let $v=v_0,Q_0,v_1,Q_1,\dots,Q_{q-1},v_q=v'$ be the path from $v$ to $v'$ in $T(\Gamma)$. Then
\begin{enumerate}
\item $(v_0,v_1,\dots,v_q)$ is the unique shortest edge path from $v$ to $v'$ in $\Gamma$, so $q$ is the distance from $v$ to $v'$;
\item the flags $\Pi_i=\Pi(v_i,Q_i)$, $0\le i<q$, are pairwise disjoint, and every edge path in $\Gamma$ from $v$ to $v'$ has an edge in each $\Pi_i$.
\end{enumerate}
\end{lemma}

We state it for the path through $T(\Gamma)$, since a vertex-injective path need not be unique, nor have disjoint flags, when it passes through a block with three or more vertices, and prove it in \cref{ssec:modelproofs}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
\node[inner sep=0,anchor=south west] at (-3.651,-2.294) {\includegraphics[width=6.215cm]{figures/hubbard4.png}};
\draw[thick] plot[smooth] coordinates {(-1.001,1.601) (-0.996,1.603) (-0.991,1.604) (-0.988,1.608) (-0.984,1.611) (-0.979,1.612) (-0.975,1.615) (-0.971,1.619) (-0.969,1.624) (-0.966,1.628) (-0.963,1.632) (-0.958,1.634) (-0.953,1.634) (-0.949,1.638) (-0.944,1.639) (-0.939,1.640) (-0.936,1.644) (-0.935,1.649) (-0.931,1.652) (-0.928,1.657) (-0.925,1.661) (-0.924,1.666) (-0.922,1.671) (-0.920,1.676) (-0.919,1.681) (-0.917,1.686) (-0.914,1.690) (-0.910,1.693) (-0.907,1.697) (-0.904,1.702) (-0.899,1.703) (-0.894,1.703) (-0.890,1.706) (-0.885,1.705) (-0.880,1.708) (-0.877,1.712) (-0.874,1.716) (-0.870,1.720) (-0.865,1.720) (-0.860,1.721) (-0.855,1.724) (-0.850,1.724) (-0.847,1.727) (-0.845,1.732) (-0.842,1.736) (-0.841,1.741) (-0.841,1.746) (-0.840,1.751) (-0.836,1.755) (-0.833,1.759) (-0.829,1.762) (-0.826,1.766) (-0.826,1.771) (-0.823,1.775) (-0.821,1.780) (-0.819,1.785) (-0.818,1.790) (-0.818,1.795) (-0.817,1.800) (-0.816,1.806) (-0.815,1.811) (-0.814,1.816) (-0.812,1.821) (-0.811,1.826) (-0.810,1.832) (-0.809,1.837) (-0.808,1.842) (-0.807,1.847) (-0.805,1.852) (-0.803,1.856) (-0.800,1.861) (-0.800,1.866) (-0.796,1.869) (-0.792,1.872) (-0.788,1.875) (-0.785,1.880) (-0.785,1.885) (-0.784,1.890) (-0.780,1.894) (-0.778,1.898) (-0.774,1.900) (-0.769,1.901) (-0.765,1.903) (-0.759,1.902) (-0.755,1.905) (-0.751,1.909) (-0.747,1.912) (-0.743,1.913) (-0.738,1.914) (-0.733,1.915) (-0.728,1.916) (-0.725,1.921) (-0.721,1.923) (-0.718,1.927) (-0.715,1.932) (-0.713,1.937) (-0.711,1.941) (-0.708,1.946) (-0.705,1.950) (-0.700,1.953) (-0.698,1.957) (-0.693,1.958) (-0.688,1.959) (-0.683,1.960) (-0.678,1.961) (-0.674,1.964) (-0.671,1.968) (-0.667,1.972) (-0.662,1.972) (-0.657,1.974) (-0.652,1.975) (-0.648,1.977) (-0.646,1.982) (-0.644,1.987) (-0.643,1.991) (-0.644,1.997) (-0.643,2.002) (-0.640,2.006) (-0.637,2.010) (-0.637,2.015) (-0.637,2.020) (-0.637,2.025) (-0.639,2.030) (-0.640,2.035) (-0.640,2.040) (-0.639,2.045) (-0.638,2.050) (-0.634,2.054) (-0.631,2.057) (-0.628,2.061) (-0.627,2.066) (-0.624,2.071) (-0.620,2.073) (-0.616,2.077) (-0.613,2.080) (-0.613,2.086) (-0.612,2.091) (-0.613,2.096) (-0.614,2.101) (-0.611,2.105) (-0.610,2.110) (-0.606,2.114) (-0.607,2.119) (-0.607,2.124) (-0.605,2.129) (-0.604,2.134) (-0.604,2.139) (-0.605,2.144) (-0.605,2.150) (-0.605,2.155) (-0.605,2.160) (-0.605,2.166) (-0.605,2.171) (-0.605,2.176) (-0.605,2.182) (-0.605,2.187) (-0.605,2.192) (-0.605,2.198) (-0.605,2.203) (-0.604,2.208) (-0.604,2.214) (-0.604,2.219) (-0.604,2.224) (-0.604,2.230) (-0.604,2.235) (-0.603,2.240) (-0.603,2.246) (-0.603,2.251) (-0.603,2.256) (-0.603,2.261) (-0.603,2.267) (-0.603,2.272) (-0.603,2.277) (-0.602,2.282) (-0.600,2.287) (-0.600,2.292) (-0.598,2.297) (-0.595,2.301) (-0.593,2.305) (-0.593,2.310) (-0.594,2.315) (-0.593,2.320) (-0.590,2.324) (-0.586,2.328) (-0.582,2.330) (-0.580,2.335) (-0.578,2.340) (-0.574,2.343) (-0.570,2.346) (-0.569,2.351) (-0.568,2.356) (-0.569,2.361) (-0.570,2.367) (-0.569,2.372) (-0.568,2.376) (-0.565,2.380) (-0.563,2.385) (-0.563,2.390) (-0.561,2.394) (-0.558,2.399) (-0.553,2.399) (-0.548,2.401) (-0.544,2.402) (-0.540,2.406) (-0.535,2.408) (-0.530,2.408) (-0.525,2.409) (-0.522,2.412) (-0.518,2.415) (-0.515,2.420) (-0.512,2.424) (-0.510,2.429) (-0.505,2.432) (-0.502,2.436) (-0.497,2.436) (-0.492,2.437) (-0.488,2.440) (-0.484,2.443) (-0.479,2.443) (-0.474,2.444) (-0.471,2.449) (-0.469,2.453) (-0.468,2.458) (-0.464,2.462) (-0.461,2.465) (-0.459,2.470) (-0.457,2.474) (-0.456,2.480) (-0.455,2.485) (-0.454,2.490) (-0.453,2.495) (-0.452,2.500) (-0.451,2.506) (-0.449,2.511) (-0.447,2.515) (-0.444,2.519) (-0.441,2.522) (-0.440,2.527) (-0.437,2.532) (-0.435,2.536) (-0.430,2.538) (-0.425,2.539) (-0.422,2.543) (-0.417,2.545) (-0.412,2.546) (-0.409,2.549) (-0.406,2.553) (-0.403,2.557) (-0.402,2.563) (-0.400,2.567) (-0.397,2.571) (-0.392,2.574) (-0.388,2.576) (-0.384,2.579) (-0.381,2.583) (-0.377,2.585) (-0.373,2.589) (-0.371,2.593) (-0.371,2.598) (-0.373,2.603) (-0.372,2.608) (-0.373,2.613) (-0.376,2.617) (-0.379,2.621) (-0.380,2.626) (-0.378,2.631) (-0.379,2.636) (-0.377,2.641) (-0.378,2.646) (-0.381,2.650) (-0.382,2.655) (-0.384,2.659) (-0.388,2.663) (-0.391,2.667) (-0.394,2.671) (-0.397,2.676) (-0.398,2.681) (-0.400,2.685) (-0.399,2.690) (-0.397,2.695) (-0.396,2.699) (-0.394,2.704) (-0.396,2.709) (-0.396,2.714) (-0.394,2.719) (-0.393,2.724) (-0.391,2.728) (-0.392,2.733) (-0.394,2.737) (-0.397,2.741) (-0.401,2.745) (-0.401,2.750) (-0.402,2.755) (-0.403,2.760) (-0.406,2.764) (-0.408,2.768) (-0.411,2.772) (-0.415,2.776) (-0.418,2.781) (-0.421,2.785) (-0.423,2.787)};
\draw[thick] plot[smooth] coordinates {(-1.001,1.601) (-1.008,1.605) (-1.015,1.610) (-1.024,1.611) (-1.030,1.617) (-1.037,1.621) (-1.046,1.622) (-1.055,1.622) (-1.063,1.623) (-1.071,1.626) (-1.076,1.633) (-1.084,1.637) (-1.090,1.643) (-1.097,1.646) (-1.105,1.645) (-1.113,1.648) (-1.122,1.649) (-1.131,1.648) (-1.139,1.646) (-1.148,1.645) (-1.157,1.643) (-1.166,1.643) (-1.174,1.644) (-1.182,1.647) (-1.191,1.647) (-1.197,1.653) (-1.202,1.659) (-1.208,1.665) (-1.213,1.671) (-1.222,1.675) (-1.230,1.676) (-1.238,1.680) (-1.243,1.687) (-1.249,1.692) (-1.255,1.699) (-1.261,1.704) (-1.269,1.703) (-1.278,1.704) (-1.286,1.702) (-1.294,1.698) (-1.302,1.699) (-1.311,1.701) (-1.318,1.705) (-1.326,1.706) (-1.334,1.703) (-1.343,1.706) (-1.351,1.704) (-1.360,1.702) (-1.369,1.700) (-1.377,1.698) (-1.386,1.695) (-1.395,1.694) (-1.404,1.692) (-1.413,1.690) (-1.422,1.688) (-1.430,1.686) (-1.439,1.684) (-1.448,1.682) (-1.456,1.682) (-1.465,1.685) (-1.473,1.682) (-1.481,1.685) (-1.488,1.688) (-1.496,1.693) (-1.504,1.693) (-1.513,1.690) (-1.521,1.691) (-1.530,1.691) (-1.537,1.695) (-1.540,1.703) (-1.547,1.708) (-1.549,1.717) (-1.557,1.722) (-1.565,1.725) (-1.572,1.730) (-1.575,1.738) (-1.581,1.745) (-1.584,1.753) (-1.592,1.755) (-1.599,1.760) (-1.607,1.763) (-1.616,1.764) (-1.625,1.765) (-1.634,1.765) (-1.643,1.768) (-1.650,1.772) (-1.658,1.774) (-1.664,1.780) (-1.668,1.788) (-1.672,1.795) (-1.677,1.801) (-1.684,1.806) (-1.692,1.810) (-1.699,1.815) (-1.702,1.823) (-1.709,1.829) (-1.712,1.837) (-1.720,1.839) (-1.729,1.839) (-1.737,1.839) (-1.745,1.835) (-1.753,1.834) (-1.762,1.836) (-1.770,1.839) (-1.778,1.835) (-1.786,1.834) (-1.794,1.829) (-1.802,1.825) (-1.809,1.821) (-1.818,1.820) (-1.826,1.817) (-1.834,1.821) (-1.841,1.825) (-1.849,1.829) (-1.858,1.828) (-1.867,1.829) (-1.873,1.835) (-1.880,1.840) (-1.888,1.843) (-1.896,1.840) (-1.905,1.839) (-1.912,1.834) (-1.920,1.832) (-1.929,1.833) (-1.937,1.836) (-1.945,1.836) (-1.953,1.832) (-1.962,1.834) (-1.970,1.832) (-1.979,1.830) (-1.987,1.827) (-1.996,1.824) (-2.004,1.822) (-2.013,1.819) (-2.022,1.817) (-2.030,1.814) (-2.039,1.812) (-2.048,1.810) (-2.057,1.807) (-2.065,1.805) (-2.074,1.803) (-2.083,1.801) (-2.092,1.799) (-2.101,1.797) (-2.109,1.795) (-2.118,1.792) (-2.127,1.790) (-2.136,1.788) (-2.145,1.786) (-2.153,1.784) (-2.162,1.782) (-2.171,1.780) (-2.180,1.778) (-2.188,1.776) (-2.197,1.773) (-2.206,1.771) (-2.215,1.771) (-2.223,1.771) (-2.231,1.770) (-2.240,1.768) (-2.247,1.772) (-2.256,1.774) (-2.264,1.775) (-2.272,1.770) (-2.281,1.769) (-2.289,1.768) (-2.296,1.772) (-2.303,1.777) (-2.309,1.783) (-2.318,1.784) (-2.326,1.786) (-2.333,1.792) (-2.340,1.797) (-2.348,1.796) (-2.357,1.796) (-2.365,1.793) (-2.374,1.789) (-2.382,1.787) (-2.390,1.786) (-2.398,1.789) (-2.406,1.793) (-2.415,1.792) (-2.423,1.790) (-2.431,1.792) (-2.439,1.796) (-2.442,1.804) (-2.446,1.811) (-2.449,1.819) (-2.456,1.824) (-2.463,1.830) (-2.465,1.838) (-2.468,1.846) (-2.472,1.853) (-2.480,1.857) (-2.487,1.862) (-2.495,1.865) (-2.504,1.867) (-2.512,1.871) (-2.518,1.877) (-2.526,1.880) (-2.528,1.889) (-2.531,1.897) (-2.536,1.903) (-2.543,1.909) (-2.546,1.916) (-2.550,1.924) (-2.555,1.931) (-2.563,1.933) (-2.571,1.935) (-2.580,1.935) (-2.587,1.940) (-2.593,1.946) (-2.601,1.946) (-2.609,1.949) (-2.618,1.950) (-2.627,1.950) (-2.636,1.950) (-2.645,1.950) (-2.654,1.950) (-2.663,1.951) (-2.672,1.950) (-2.681,1.951) (-2.689,1.954) (-2.697,1.955) (-2.704,1.961) (-2.711,1.965) (-2.720,1.964) (-2.728,1.967) (-2.735,1.970) (-2.739,1.978) (-2.741,1.986) (-2.748,1.991) (-2.755,1.997) (-2.758,2.005) (-2.761,2.013) (-2.769,2.016) (-2.776,2.021) (-2.785,2.023) (-2.794,2.024) (-2.802,2.027) (-2.809,2.031) (-2.817,2.034) (-2.821,2.042) (-2.825,2.050) (-2.832,2.054) (-2.840,2.058) (-2.845,2.064) (-2.851,2.070) (-2.858,2.075) (-2.866,2.074) (-2.874,2.071) (-2.882,2.067) (-2.890,2.068) (-2.898,2.065) (-2.905,2.061) (-2.911,2.055) (-2.919,2.050) (-2.927,2.048) (-2.935,2.050) (-2.943,2.048) (-2.952,2.049) (-2.960,2.048) (-2.966,2.042) (-2.973,2.038) (-2.980,2.034) (-2.987,2.029) (-2.993,2.023) (-2.999,2.016) (-3.005,2.010) (-3.012,2.003) (-3.019,1.998) (-3.027,1.997) (-3.034,1.992) (-3.042,1.990) (-3.050,1.994) (-3.059,1.993) (-3.066,1.997) (-3.074,1.997) (-3.083,1.993) (-3.091,1.991) (-3.099,1.991) (-3.107,1.995) (-3.116,1.995) (-3.124,1.998) (-3.131,1.995) (-3.137,1.989) (-3.144,1.985) (-3.149,1.977) (-3.155,1.970) (-3.163,1.970) (-3.171,1.967) (-3.179,1.966) (-3.185,1.959) (-3.192,1.955) (-3.199,1.950) (-3.205,1.944) (-3.211,1.937) (-3.217,1.931) (-3.224,1.924) (-3.230,1.918) (-3.233,1.915)};
\draw[thick] plot[smooth] coordinates {(-1.001,1.601) (-1.002,1.594) (-1.001,1.586) (-1.002,1.580) (-0.999,1.573) (-0.997,1.566) (-0.998,1.559) (-0.999,1.552) (-1.000,1.546) (-0.996,1.539) (-0.994,1.533) (-0.990,1.527) (-0.985,1.521) (-0.981,1.515) (-0.979,1.508) (-0.976,1.501) (-0.979,1.495) (-0.981,1.488) (-0.982,1.481) (-0.979,1.474) (-0.981,1.468) (-0.983,1.461) (-0.984,1.454) (-0.981,1.448) (-0.976,1.443) (-0.971,1.438) (-0.969,1.431) (-0.968,1.424) (-0.964,1.419) (-0.960,1.412) (-0.955,1.407) (-0.950,1.402) (-0.944,1.397) (-0.939,1.391) (-0.934,1.386) (-0.929,1.381) (-0.923,1.376) (-0.919,1.370) (-0.916,1.364) (-0.913,1.357) (-0.913,1.350) (-0.910,1.344) (-0.904,1.339) (-0.901,1.333) (-0.902,1.326) (-0.905,1.319) (-0.908,1.313) (-0.906,1.306) (-0.908,1.299) (-0.911,1.293) (-0.913,1.286) (-0.912,1.279) (-0.909,1.272) (-0.906,1.266) (-0.902,1.259) (-0.901,1.252) (-0.899,1.245) (-0.903,1.239) (-0.906,1.233) (-0.907,1.226) (-0.905,1.218) (-0.908,1.212) (-0.910,1.205) (-0.911,1.199) (-0.907,1.193) (-0.902,1.188) (-0.897,1.183) (-0.894,1.176) (-0.890,1.171) (-0.885,1.167) (-0.878,1.164) (-0.871,1.160) (-0.866,1.155) (-0.863,1.149) (-0.862,1.142) (-0.859,1.136) (-0.856,1.130) (-0.855,1.123) (-0.855,1.116) (-0.850,1.111) (-0.844,1.107) (-0.838,1.103) (-0.834,1.097) (-0.832,1.090) (-0.826,1.087) (-0.822,1.081) (-0.816,1.076) (-0.810,1.072) (-0.804,1.067) (-0.798,1.063) (-0.792,1.059) (-0.786,1.054) (-0.780,1.050) (-0.774,1.045) (-0.768,1.041) (-0.763,1.036) (-0.757,1.031) (-0.751,1.027) (-0.745,1.022) (-0.739,1.018) (-0.733,1.013) (-0.727,1.008) (-0.721,1.004) (-0.716,0.999) (-0.710,0.995) (-0.703,0.991) (-0.698,0.986) (-0.693,0.981) (-0.688,0.976) (-0.683,0.971) (-0.681,0.964) (-0.677,0.958) (-0.671,0.955) (-0.666,0.950) (-0.662,0.944) (-0.661,0.937) (-0.661,0.930) (-0.657,0.924) (-0.657,0.917) (-0.656,0.910) (-0.651,0.905) (-0.645,0.900) (-0.639,0.897) (-0.632,0.893) (-0.627,0.888) (-0.625,0.882) (-0.622,0.875) (-0.616,0.871) (-0.613,0.865) (-0.610,0.858) (-0.613,0.852) (-0.617,0.846) (-0.618,0.839) (-0.617,0.831) (-0.620,0.825) (-0.624,0.819) (-0.625,0.812) (-0.624,0.805) (-0.622,0.798) (-0.619,0.791) (-0.617,0.784) (-0.617,0.777) (-0.616,0.770) (-0.619,0.764) (-0.623,0.758) (-0.623,0.751) (-0.625,0.744) (-0.628,0.738) (-0.632,0.732) (-0.629,0.725) (-0.626,0.719) (-0.622,0.713) (-0.622,0.706) (-0.621,0.699) (-0.618,0.692) (-0.615,0.686) (-0.610,0.680) (-0.606,0.674) (-0.602,0.668) (-0.597,0.662) (-0.593,0.656) (-0.588,0.650) (-0.584,0.644) (-0.581,0.638) (-0.578,0.632) (-0.578,0.625) (-0.578,0.617) (-0.573,0.612) (-0.570,0.605) (-0.567,0.599) (-0.571,0.593) (-0.574,0.586) (-0.576,0.580) (-0.575,0.572) (-0.578,0.566) (-0.582,0.559) (-0.585,0.553) (-0.584,0.546) (-0.583,0.539) (-0.580,0.532) (-0.577,0.526) (-0.575,0.518) (-0.575,0.511) (-0.573,0.504) (-0.577,0.498) (-0.580,0.492) (-0.582,0.485) (-0.580,0.478) (-0.581,0.471) (-0.584,0.465) (-0.586,0.458) (-0.586,0.451) (-0.581,0.446) (-0.576,0.441) (-0.570,0.437) (-0.566,0.431) (-0.563,0.425) (-0.557,0.421) (-0.550,0.418) (-0.543,0.416) (-0.536,0.413) (-0.530,0.409) (-0.528,0.402) (-0.526,0.395) (-0.520,0.390) (-0.518,0.383) (-0.516,0.377) (-0.510,0.373) (-0.502,0.372) (-0.497,0.368) (-0.491,0.363) (-0.485,0.360) (-0.478,0.358) (-0.471,0.357) (-0.463,0.355) (-0.456,0.353) (-0.449,0.351) (-0.442,0.349) (-0.436,0.345) (-0.429,0.342) (-0.425,0.336) (-0.419,0.333) (-0.412,0.330) (-0.407,0.325) (-0.406,0.318) (-0.405,0.311) (-0.401,0.305) (-0.400,0.298) (-0.400,0.291) (-0.396,0.285) (-0.392,0.279) (-0.386,0.275) (-0.380,0.270) (-0.376,0.264) (-0.371,0.258) (-0.371,0.251) (-0.372,0.244) (-0.369,0.237) (-0.365,0.231) (-0.366,0.223) (-0.366,0.216) (-0.361,0.211) (-0.355,0.207) (-0.348,0.205) (-0.343,0.200) (-0.338,0.195) (-0.331,0.192) (-0.324,0.191) (-0.316,0.191) (-0.309,0.189) (-0.303,0.186) (-0.299,0.180) (-0.296,0.173) (-0.291,0.168) (-0.285,0.164) (-0.283,0.157) (-0.280,0.150) (-0.276,0.144) (-0.270,0.141) (-0.263,0.138) (-0.256,0.138) (-0.250,0.133) (-0.245,0.128) (-0.242,0.121) (-0.235,0.118) (-0.229,0.115) (-0.224,0.110) (-0.217,0.107) (-0.211,0.103) (-0.204,0.100) (-0.197,0.097) (-0.190,0.094) (-0.183,0.091) (-0.177,0.088) (-0.170,0.085) (-0.163,0.082) (-0.156,0.079) (-0.150,0.076) (-0.143,0.072) (-0.136,0.069) (-0.130,0.066) (-0.123,0.063) (-0.116,0.059) (-0.109,0.056) (-0.103,0.053) (-0.096,0.049) (-0.090,0.046) (-0.083,0.043) (-0.076,0.039) (-0.070,0.036) (-0.063,0.032) (-0.056,0.029) (-0.050,0.026) (-0.043,0.022) (-0.036,0.019) (-0.030,0.015) (-0.023,0.012) (-0.017,0.009) (-0.010,0.005) (-0.003,0.002) (0.000,0.000)};
\draw[thick] plot[smooth] coordinates {(0.000,0.000) (0.007,-0.003) (0.013,-0.007) (0.020,-0.010) (0.026,-0.014) (0.033,-0.017) (0.040,-0.020) (0.046,-0.024) (0.053,-0.027) (0.060,-0.031) (0.066,-0.034) (0.073,-0.037) (0.080,-0.041) (0.086,-0.044) (0.093,-0.048) (0.099,-0.051) (0.106,-0.054) (0.113,-0.058) (0.119,-0.061) (0.126,-0.064) (0.133,-0.068) (0.140,-0.071) (0.146,-0.074) (0.153,-0.077) (0.160,-0.080) (0.166,-0.084) (0.173,-0.087) (0.180,-0.090) (0.187,-0.093) (0.194,-0.096) (0.201,-0.098) (0.208,-0.101) (0.214,-0.104) (0.220,-0.109) (0.226,-0.113) (0.232,-0.117) (0.239,-0.119) (0.244,-0.125) (0.248,-0.130) (0.252,-0.136) (0.259,-0.138) (0.267,-0.139) (0.273,-0.143) (0.279,-0.146) (0.281,-0.154) (0.283,-0.160) (0.287,-0.166) (0.294,-0.170) (0.297,-0.177) (0.300,-0.183) (0.306,-0.187) (0.313,-0.190) (0.320,-0.191) (0.327,-0.191) (0.334,-0.194) (0.341,-0.197) (0.345,-0.203) (0.352,-0.206) (0.358,-0.209) (0.364,-0.213) (0.365,-0.220) (0.366,-0.227) (0.367,-0.234) (0.371,-0.240) (0.372,-0.247) (0.372,-0.255) (0.373,-0.261) (0.377,-0.267) (0.383,-0.272) (0.389,-0.277) (0.394,-0.282) (0.398,-0.288) (0.400,-0.294) (0.400,-0.301) (0.403,-0.308) (0.406,-0.314) (0.407,-0.322) (0.409,-0.328) (0.415,-0.332) (0.422,-0.334) (0.427,-0.339) (0.432,-0.344) (0.438,-0.348) (0.445,-0.350) (0.453,-0.352) (0.460,-0.354) (0.467,-0.356) (0.474,-0.357) (0.482,-0.359) (0.488,-0.362) (0.495,-0.364) (0.500,-0.370) (0.506,-0.373) (0.513,-0.375) (0.517,-0.380) (0.519,-0.387) (0.523,-0.393) (0.528,-0.398) (0.530,-0.405) (0.534,-0.410) (0.539,-0.415) (0.546,-0.417) (0.554,-0.419) (0.559,-0.423) (0.565,-0.427) (0.568,-0.434) (0.573,-0.439) (0.579,-0.443) (0.583,-0.449) (0.587,-0.454) (0.584,-0.461) (0.583,-0.468) (0.580,-0.474) (0.581,-0.482) (0.581,-0.489) (0.578,-0.495) (0.575,-0.501) (0.573,-0.508) (0.574,-0.515) (0.575,-0.522) (0.578,-0.529) (0.581,-0.536) (0.583,-0.543) (0.583,-0.550) (0.584,-0.557) (0.580,-0.563) (0.576,-0.569) (0.576,-0.576) (0.576,-0.583) (0.571,-0.589) (0.569,-0.595) (0.568,-0.602) (0.571,-0.609) (0.576,-0.614) (0.577,-0.621) (0.578,-0.628) (0.580,-0.634) (0.582,-0.641) (0.586,-0.647) (0.591,-0.653) (0.595,-0.659) (0.599,-0.665) (0.604,-0.671) (0.608,-0.677) (0.613,-0.683) (0.617,-0.689) (0.619,-0.696) (0.623,-0.702) (0.623,-0.709) (0.623,-0.716) (0.628,-0.722) (0.630,-0.728) (0.630,-0.735) (0.627,-0.741) (0.624,-0.747) (0.624,-0.755) (0.622,-0.761) (0.618,-0.768) (0.616,-0.774) (0.616,-0.781) (0.618,-0.788) (0.621,-0.795) (0.624,-0.802) (0.624,-0.809) (0.625,-0.816) (0.621,-0.822) (0.618,-0.828) (0.617,-0.835) (0.617,-0.842) (0.614,-0.848) (0.612,-0.855) (0.611,-0.862) (0.614,-0.868) (0.619,-0.873) (0.624,-0.878) (0.626,-0.885) (0.630,-0.890) (0.635,-0.895) (0.642,-0.898) (0.648,-0.902) (0.653,-0.907) (0.656,-0.914) (0.656,-0.921) (0.659,-0.927) (0.662,-0.934) (0.662,-0.941) (0.663,-0.948) (0.668,-0.953) (0.674,-0.956) (0.679,-0.961) (0.683,-0.967) (0.685,-0.974) (0.691,-0.978) (0.695,-0.983) (0.700,-0.989) (0.706,-0.993) (0.713,-0.997) (0.719,-1.002) (0.724,-1.006) (0.730,-1.011) (0.736,-1.015) (0.742,-1.020) (0.748,-1.024) (0.754,-1.029) (0.760,-1.034) (0.766,-1.038) (0.771,-1.043) (0.777,-1.047) (0.783,-1.052) (0.789,-1.056) (0.795,-1.061) (0.801,-1.065) (0.807,-1.070) (0.813,-1.074) (0.819,-1.078) (0.824,-1.083) (0.829,-1.088) (0.834,-1.093) (0.837,-1.100) (0.840,-1.106) (0.847,-1.108) (0.852,-1.113) (0.856,-1.119) (0.856,-1.126) (0.857,-1.133) (0.861,-1.139) (0.862,-1.146) (0.863,-1.153) (0.869,-1.158) (0.874,-1.162) (0.881,-1.165) (0.888,-1.168) (0.893,-1.173) (0.896,-1.179) (0.899,-1.186) (0.905,-1.190) (0.909,-1.196) (0.911,-1.202) (0.909,-1.209) (0.906,-1.215) (0.906,-1.222) (0.907,-1.229) (0.903,-1.235) (0.901,-1.242) (0.900,-1.249) (0.901,-1.256) (0.904,-1.262) (0.907,-1.269) (0.911,-1.276) (0.911,-1.283) (0.913,-1.290) (0.910,-1.296) (0.906,-1.302) (0.907,-1.309) (0.907,-1.317) (0.904,-1.323) (0.900,-1.329) (0.904,-1.336) (0.907,-1.342) (0.912,-1.347) (0.913,-1.354) (0.914,-1.361) (0.918,-1.366) (0.921,-1.373) (0.926,-1.378) (0.931,-1.383) (0.937,-1.389) (0.942,-1.394) (0.947,-1.399) (0.952,-1.405) (0.958,-1.410) (0.963,-1.415) (0.966,-1.422) (0.969,-1.427) (0.971,-1.434) (0.973,-1.441) (0.979,-1.445) (0.982,-1.451) (0.984,-1.457) (0.982,-1.464) (0.979,-1.471) (0.980,-1.478) (0.982,-1.485) (0.979,-1.491) (0.977,-1.498) (0.978,-1.505) (0.979,-1.512) (0.983,-1.518) (0.987,-1.524) (0.992,-1.530) (0.996,-1.536) (0.998,-1.543) (1.000,-1.549) (0.998,-1.556) (0.996,-1.563) (0.997,-1.570) (1.001,-1.576) (1.002,-1.583) (1.001,-1.590) (1.001,-1.597) (1.001,-1.601)};
\draw[thick] plot[smooth] coordinates {(1.001,-1.601) (1.004,-1.603) (1.008,-1.605) (1.011,-1.608) (1.014,-1.610) (1.018,-1.610) (1.023,-1.611) (1.026,-1.613) (1.029,-1.616) (1.031,-1.619) (1.035,-1.621) (1.039,-1.621) (1.043,-1.622) (1.047,-1.622) (1.051,-1.622) (1.056,-1.622) (1.060,-1.622) (1.064,-1.623) (1.068,-1.624) (1.071,-1.626) (1.074,-1.629) (1.075,-1.633) (1.079,-1.635) (1.083,-1.636) (1.086,-1.639) (1.089,-1.642) (1.091,-1.646) (1.095,-1.647) (1.099,-1.647) (1.103,-1.646) (1.107,-1.645) (1.111,-1.647) (1.114,-1.649) (1.119,-1.648) (1.123,-1.649) (1.127,-1.649) (1.131,-1.648) (1.135,-1.647) (1.139,-1.646) (1.144,-1.645) (1.148,-1.645) (1.152,-1.644) (1.156,-1.643) (1.161,-1.643) (1.165,-1.642) (1.169,-1.643) (1.173,-1.643) (1.176,-1.645) (1.180,-1.647) (1.184,-1.647) (1.188,-1.647) (1.192,-1.647) (1.195,-1.650) (1.197,-1.653) (1.199,-1.657) (1.203,-1.659) (1.206,-1.662) (1.208,-1.665) (1.210,-1.669) (1.213,-1.671) (1.216,-1.673) (1.221,-1.675) (1.225,-1.675) (1.229,-1.676) (1.233,-1.677) (1.237,-1.679) (1.240,-1.681) (1.242,-1.685) (1.243,-1.689) (1.247,-1.691) (1.250,-1.693) (1.253,-1.697) (1.255,-1.700) (1.257,-1.704) (1.261,-1.704) (1.265,-1.704) (1.269,-1.703) (1.273,-1.703) (1.277,-1.704) (1.281,-1.703) (1.285,-1.702) (1.289,-1.700) (1.293,-1.698) (1.297,-1.698) (1.301,-1.698) (1.305,-1.700) (1.308,-1.702) (1.312,-1.701) (1.316,-1.704) (1.319,-1.706) (1.323,-1.707) (1.327,-1.707) (1.331,-1.704) (1.335,-1.704) (1.339,-1.704) (1.343,-1.706) (1.347,-1.704) (1.351,-1.705) (1.355,-1.704) (1.359,-1.703) (1.363,-1.701) (1.367,-1.700) (1.371,-1.699) (1.376,-1.698) (1.380,-1.697) (1.384,-1.696) (1.388,-1.695) (1.392,-1.694) (1.397,-1.693) (1.401,-1.692) (1.405,-1.691) (1.409,-1.690) (1.413,-1.690) (1.418,-1.689) (1.422,-1.688) (1.426,-1.687) (1.430,-1.686) (1.434,-1.685) (1.439,-1.684) (1.443,-1.683) (1.447,-1.683) (1.451,-1.683) (1.455,-1.682) (1.459,-1.683) (1.463,-1.684) (1.467,-1.684) (1.471,-1.682) (1.475,-1.682) (1.479,-1.683) (1.482,-1.686) (1.485,-1.688) (1.489,-1.689) (1.493,-1.691) (1.496,-1.693) (1.500,-1.693) (1.504,-1.693) (1.508,-1.691) (1.512,-1.690) (1.516,-1.690) (1.520,-1.691) (1.524,-1.692) (1.528,-1.692) (1.532,-1.692) (1.536,-1.693) (1.538,-1.697) (1.540,-1.700) (1.542,-1.704) (1.545,-1.706) (1.547,-1.710) (1.549,-1.714) (1.550,-1.717) (1.554,-1.720) (1.557,-1.722) (1.561,-1.724) (1.565,-1.725) (1.569,-1.727) (1.572,-1.730) (1.573,-1.733) (1.575,-1.737) (1.577,-1.741) (1.580,-1.743) (1.581,-1.747) (1.582,-1.751) (1.586,-1.753) (1.590,-1.755) (1.594,-1.755) (1.597,-1.758) (1.600,-1.760) (1.604,-1.761) (1.608,-1.763) (1.612,-1.763) (1.616,-1.764) (1.621,-1.764) (1.625,-1.765) (1.629,-1.765) (1.634,-1.765) (1.638,-1.766) (1.642,-1.768) (1.646,-1.768) (1.649,-1.771) (1.652,-1.774) (1.656,-1.774) (1.660,-1.776) (1.664,-1.777) (1.665,-1.781) (1.666,-1.785) (1.669,-1.788) (1.672,-1.791) (1.673,-1.795) (1.673,-1.799) (1.677,-1.802) (1.680,-1.804) (1.684,-1.806) (1.688,-1.808) (1.692,-1.809) (1.695,-1.812) (1.699,-1.814) (1.700,-1.818) (1.701,-1.822) (1.704,-1.825) (1.707,-1.827) (1.709,-1.831) (1.711,-1.834) (1.713,-1.838) (1.717,-1.839) (1.721,-1.839) (1.725,-1.838) (1.729,-1.839) (1.733,-1.840) (1.737,-1.839) (1.741,-1.837) (1.745,-1.835) (1.749,-1.834) (1.753,-1.834) (1.757,-1.836) (1.761,-1.836) (1.765,-1.837) (1.768,-1.839) (1.772,-1.838) (1.776,-1.836) (1.780,-1.835) (1.784,-1.835) (1.788,-1.833) (1.791,-1.831) (1.795,-1.829) (1.799,-1.826) (1.802,-1.824) (1.806,-1.822) (1.810,-1.820) (1.814,-1.819) (1.818,-1.820) (1.822,-1.819) (1.826,-1.818) (1.830,-1.818) (1.833,-1.821) (1.837,-1.822) (1.840,-1.824) (1.843,-1.827) (1.847,-1.828) (1.851,-1.829) (1.856,-1.828) (1.860,-1.828) (1.864,-1.829) (1.868,-1.830) (1.870,-1.833) (1.874,-1.836) (1.878,-1.837) (1.881,-1.840) (1.884,-1.843) (1.888,-1.842) (1.892,-1.842) (1.896,-1.840) (1.900,-1.841) (1.904,-1.839) (1.908,-1.837) (1.911,-1.834) (1.915,-1.832) (1.919,-1.831) (1.923,-1.832) (1.926,-1.834) (1.931,-1.833) (1.935,-1.835) (1.938,-1.836) (1.942,-1.837) (1.946,-1.836) (1.950,-1.834) (1.954,-1.832) (1.958,-1.833) (1.962,-1.834) (1.966,-1.833) (1.970,-1.832) (1.974,-1.832) (1.978,-1.831) (1.982,-1.830) (1.986,-1.828) (1.990,-1.826) (1.994,-1.825) (1.998,-1.824) (2.003,-1.822) (2.007,-1.821) (2.011,-1.820) (2.015,-1.819) (2.019,-1.817) (2.023,-1.816) (2.027,-1.815) (2.031,-1.814) (2.036,-1.813) (2.040,-1.812) (2.044,-1.811) (2.048,-1.809) (2.052,-1.808) (2.056,-1.807) (2.061,-1.806) (2.065,-1.805) (2.069,-1.804) (2.073,-1.803) (2.077,-1.802) (2.081,-1.801) (2.086,-1.800) (2.090,-1.799) (2.092,-1.799)};
\node[inner sep=1pt,above right] at (-0.423,2.787) {$D_1$};
\node[inner sep=1pt,above left] at (-3.233,1.915) {$D_2$};
\node[inner sep=1pt,left=6pt] at (0.000,0.000) {$D_0$};
\node[inner sep=1pt,right=3pt] at (2.092,-1.799) {$D_3$};
\filldraw[fill=white] (-1.001,1.601) circle (1.3pt) node[above left=1pt] {$\alpha$};
\filldraw[fill=white] (1.001,-1.601) circle (1.3pt) node[below left=1pt] {$-\alpha$};
\begin{scope}
\draw (6.400,0.350) -- (4.622,1.403);
\draw[line width=1.6pt] (6.168,1.883) -- (6.400,0.350) (6.168,1.883) -- (4.622,1.403) (6.400,0.350) -- (7.551,-0.639);
\filldraw[fill=gray!60] (6.400,0.350) circle (2.2pt);
\filldraw[fill=gray!60] (6.168,1.883) circle (2.2pt);
\filldraw[fill=gray!60] (4.622,1.403) circle (2.2pt);
\filldraw[fill=gray!60] (7.551,-0.639) circle (2.2pt);
\node[above=2pt] at (6.168,1.883) {$D_1$}; \node[left=2pt] at (4.622,1.403) {$D_2$};
\node[right=3pt] at (6.400,0.350) {$D_0$}; \node[right=3pt] at (7.551,-0.639) {$D_3$};
\node at (5.730,1.212) {$Q_0$}; \node[above right] at (6.975,-0.145) {$Q_1$};
\draw[->,dashed] (5.996,1.694) -- (4.870,1.344);
\draw[->,dashed] (4.877,1.403) -- (6.277,0.574);
\draw[->,dashed] (6.482,0.108) -- (7.299,-0.594);
\end{scope}
\end{tikzpicture}
\caption{Left: the Hubbard tree $\mathcal T$ of $P(z)=z^2+c_\circ$ for the primitive center $c_\circ\approx-0.15652+1.03225i$ of period $4$. The disks $D_0,\dots,D_3$, with $P^j(0)\in D_j$, are dark gray ($D_1$ and $D_2$ are small), the rest of the filled Julia set light gray; three arms of $\mathcal T$ meet at the fixed point $\alpha$, and the arm to $D_3$ passes through $D_0$ and $-\alpha$. So $\mathcal T\setminus D$ has two components, the closure of one meeting $D_0$, $D_1$ and $D_2$, that of the other $D_0$ and $D_3$. Right: the graph $\mathcal H$ of aligned arcs, a tree of complete graphs with the blocks $Q_0=\{D_0,D_1,D_2\}$ and $Q_1=\{D_0,D_3\}$. The path from $D_1$ to $D_3$ in $T(\mathcal H)$ is $D_1,Q_0,D_0,Q_1,D_3$, so $q=2$ in \cref{lem:flags}; the flags $\Pi(D_1,Q_0)$ and $\Pi(D_0,Q_1)$ are drawn thick. The edge path $D_1,D_2,D_0,D_3$ (dashed) has its first edge in $\Pi(D_1,Q_0)$ and its last in $\Pi(D_0,Q_1)$.}
\label{fig:hubbard4}
\end{figure}

\subsection{An expanding metric}\label{ssec:expand}

Let $\rho$ be the hyperbolic metric of $\mathbb C\setminus O$ and $\ell(\cdot)$ the $\rho$-length. Kahn draws the following lemma from the uniform expansion of $P$ on bounded sets \cite[\S4.5]{Kah06}.

\needspace{6\baselineskip}
\begin{lemma}[{\cite[Lemma~4.5]{Kah06}}, allowing intermediate contacts with $\partial D$]\label{lem:expand}
For every $L>0$ there is $\lambda=\lambda(P,L)<1$ with the following property. If $\sigma$ is a rectifiable path in $\mathbb C\setminus\operatorname{int}D$ with $\sigma(0)\in\partial D$ and $\ell(\sigma)\le L$, and $\tilde\sigma$ is a path with $P\circ\tilde\sigma=\sigma$, then $\ell(\tilde\sigma)\le\lambda\,\ell(\sigma)$.
\end{lemma}

We prove \cref{lem:expand} in \cref{ssec:modelproofs}. With it, Kahn's proof of \cite[Lemma~4.7]{Kah06} applies, the infimum of the $\rho$-lengths of the representatives of a horizontal arc being positive and finite, and shows that $P$ has no periodic horizontal arcs.

It also makes vertical arcs shrink under lifting \cite[\S4.9, item~(2)]{Kah06}, in the following sense. For a vertical path $b$ starting on $D$ let $\bar b$ be the part of $b$ up to its last point on $\mathcal T$, and for a vertical arc $\beta$ let $|\beta|$ be the infimum of $\ell(\bar b)$ over the representatives $b$ of $\beta$. A lift of $\beta$ that starts on $D$ represents a vertical arc $\beta'$ of $\mathbb C\setminus D$ once the other components of $P^{-1}(D)$ are filled, and only such lifts are meant here. Then $|\beta'|\le\lambda|\beta|$, where $\lambda<1$ depends only on $P$ and on a bound for $|\beta|$.

Hence Kahn's Lemma~4.8 holds: every arc of $\mathcal H$ contains at least two disjoint subarcs that $P^p$ maps onto arcs of $\mathcal H$. From it we derive, in \cref{ssec:modelproofs}, the property of the trees that the proof of amplification uses \cite[Corollary~4.10]{Kah06}: for every $l\ge1$ and the endpoints $v,v'$ of every arc of $\mathcal H$, the distance in the graph $\mathcal H_{pl}$ satisfies
\begin{equation}\label{eq:cor410}
\operatorname{dist}_{\mathcal H_{pl}}(v,v')\ge2^l.
\end{equation}
With $l=5$ and \cref{lem:flags} it gives at least $32$ disjoint flags that every retained walk (\cref{ssec:finite}) along an arc must cross (\cref{ssec:end}).

Likewise the iterated lifts of any vertical arc include every vertical arc that does not meet $\mathcal T$ \cite[Lemma~4.11]{Kah06}, which enters the alignment in \cref{sec:align}.

\section{Walks through many components}\label{sec:walks}

\Cref{sec:walks,sec:align} prove the following form of \cref{thm:main}.

\needspace{4\baselineskip}
\begin{theorem}\label{thm:general}
There is an absolute constant $c_0>0$ with the following property. Let $F$ be a $\psi$-quadratic-like map or a planar pair with a primitive cycle $\mathcal K$ of period $p\ge2$, holomorphic near $\mathcal K$ if it is a planar pair. Suppose that $F$ is marked by some $P$ up to time $8p$ and has dilatation at most $1.05$ up to time $8p$, and let $w$ be the local width of $K_0$. For every annulus $\mathbb A\subset U\setminus\mathcal K$ that separates $\mathcal K$ from $\partial U$ we have
\[
1/\modulus(\mathbb A)\ge c_0pw-p.
\]
\end{theorem}

For \cref{thm:main} take the cycle of small filled Julia sets, the marking by the superstable model (\cref{ssec:model}), dilatation $1$ and $\mathbb A=U\setminus K$. Then $1/\modulus(\mathbb A)=W(F)$ and $w=W(RF)$ by \eqref{eq:wRF}. The time $8p$ leaves room for $3p$ rounds of pruning and $5p$ further steps (\cref{ssec:pruning}), and the bound $1.05$ is small enough for the final count of \cref{ssec:end}.

The proof runs as follows. We pull back once by $g=f^{8p}$, as Kahn does, lift the leaves of the horizontal canonical rectangles by $\iota$, and follow each lift as a walk through the components of $g^{-1}(\mathcal K)$ (\cref{ssec:pullback,ssec:gaps}). The walks that use a segment of small canonical weight before meeting $m$ components other than the start (\cref{ssec:cutoffs}), and the other walks that meet $m$ components (\crefrange{ssec:galois}{ssec:count}), carry little mass. The remaining walks meet fewer than $m$ distinct components but may revisit them; those with many non-trivial segments carry little mass by the length--area argument, and we discard them and the walks carried by little mass (\cref{ssec:finite}). At most a constant times $p$ walks are left, each carried by leaves of mass at least a constant times $w$, and together they carry mass at least $pw/(4\kappa)$ up to a small multiple of $pw$ (\cref{prop:retained}); \cref{sec:align} shows that they cannot carry that much. From Kahn, Kapiamba and Lyubich \cite{KKL26} we take the lifting of the leaves, the division of the walks at the first segment that is not allowed, with the count of the choices before it, and the proof of the Wanderers Theorem, which \crefrange{ssec:galois}{ssec:count} follow; from Kahn and Lyubich \cite{KLqa}, the Galois closure, the routes and rectangles of good paths, and the lemmas that \cref{lem:fourleaves,lem:multiplicity} adapt. New are the bound $d$ on the degree of every component of $g^{-1}(\mathcal K)$ (\cref{lem:degree}), successive cutoffs on canonical weights, and the count from one starting component at a time, which keep the constants independent of $p$.

Throughout \cref{sec:walks,sec:align} suppose that \cref{thm:general} fails. For each $n\ge1$ take a counterexample with $c_0=1/n$. Then
\[
0\le W_{\rm out}:=1/\modulus(\mathbb A)<p(w/n-1),
\]
so $w>n$ and $W_{\rm out}/(pw)<1/n$. We suppress the index and write $\kappa\le1.05$ for the dilatation up to time $8p$. The constants in $O(p)$ depend only on the fixed auxiliary choices below, and $o(pw)$ denotes a quantity whose ratio to $pw$ tends to zero. Thus $O(p)+W_{\rm out}=o(pw)$ even if $p$ stays bounded. We use the notation of \cref{sec:setting}, with $\mathcal K=K_0\cup\dots\cup K_{p-1}$ and $\mathcal S$ the support of $X^h$, a set of at most $3p$ horizontal arcs of $U\setminus\mathcal K$.

\subsection{The estimate at one end}\label{ssec:oneend}

\begin{lemma}\label{lem:oneend}
Let $S$ be a Riemann surface of finite type, without cusps, with $\chi(S)<0$ and non-empty ideal boundary, $E$ an end of $S$ whose ideal boundary is a circle, with local width $w_E$, and $\alpha_1,\dots,\alpha_r$ distinct oriented arcs starting at $E$, with canonical weights $u_1,\dots,u_r$. Then the family of non-trivial proper paths from $E$ to the ends of $S$ that represent none of the $\alpha_j$ has extremal width at most
\begin{equation}\label{eq:oneend}
w_E-\sum_{j=1}^ru_j+2r .
\end{equation}
\end{lemma}

\begin{proof}
Let $\tau$ be the deck transformation of the universal covering $\mathbb D\to S$ that generates the stabilizer of an ideal interval $I$ over $E$. Map $\mathbb D$ conformally onto the strip $\{0<\operatorname{Im}z<1\}$ with $I$ going to the real line; then $\tau$ becomes $z\mapsto z+w_E$, and the arc $\partial\mathbb D\setminus\bar I$ goes to the line $\operatorname{Im}z=1$. A non-trivial proper path from $E$ lifts to a path from $I$ to an ideal interval $J\neq I$, a bounded interval of the upper line, and its oriented class corresponds to the orbit of $J$ under $\tau$. So the classes $\alpha_j$ correspond to disjoint intervals $J_1,\dots,J_r$ of the circle $\mathbb R/w_E\mathbb Z$, of lengths $l_1,\dots,l_r$. The quadrilateral $Q(I,J_j)$ is the strip with horizontal sides $\mathbb R$ and $J_j$; the density $1$ on the vertical strip over $J_j$ enlarged by $1$ on each side, and $0$ elsewhere, gives every path joining its horizontal sides length at least $1$, so $u_j+2\le l_j+2$, that is, $l_j\ge u_j$.

Let $C\subset\mathbb R/w_E\mathbb Z$ be the complement of $J_1\cup\dots\cup J_r$, and $C^+$ its closed $1$-neighborhood there. On the annulus $\{0<\operatorname{Im}z<1\}/\langle\tau\rangle$ put the density $1$ over $C^+$ and $0$ elsewhere. Its area is at most $|C|+2r\le w_E-\sum_ju_j+2r$, since $C$ has at most $\max(r,1)$ components and $|C|=w_E$ when $r=0$. Consider a path in the strip whose height tends to $0$ at its start and to $1$ at its end, and whose horizontal distance modulo $w_E$ to $C$ tends to $0$ at its end. Either it stays over $C^+$, and then it has length at least $1$ by its vertical extent, or it leaves $C^+$, and then after its last entry it moves horizontally by at least $1$ over $C^+$. Every path in the family lifts to such a path. Indeed, as $S$ has no cusps, the two tails of the lift lie in successively thinner lifted collars of the ends at $I$ and at $J$, so the height tends to $0$ and to $1$ and the horizontal distance to $J$ tends to $0$; and the image of $J$ in $\mathbb R/w_E\mathbb Z$ misses $J_1,\dots,J_r$, so it lies in $C$. Pushing the density down to $S$ by the square root of the sum of its squares over the sheets keeps the area and does not shorten lifts. This proves~\eqref{eq:oneend}.
\end{proof}

If $S'\to S$ is a finite covering and $E'$ is an end of $S'$ over $E$ of degree $\mu$, then $E'$ has local width $\mu w_E$, the oriented lifts at $E'$ of $\alpha_1,\dots,\alpha_r$ are $\mu r$ arcs with the same weights by \cref{ssec:wad}\cref{it:cov}, and \eqref{eq:oneend} at $E'$ for these lifts is $\mu$ times \eqref{eq:oneend} at $E$.

\subsection{The pullback}\label{ssec:pullback}

Put $N=8p$, $g=f^N\colon U_N\to U$ and $\iota=\iota_N\colon U_N\to U$, and let $d=2^8$. The \emph{primary} components in $U_n$ are the components $\iota_n^{-1}(K_j)$ of $\mathcal K_{(n)}$. The map $g$ is a branched cover of degree $2^N$, branched only over $\mathcal K$. By \cref{lem:iterates}, each $f_n$ maps the primary component $\iota_{n+1}^{-1}(K_j)$ onto $\iota_n^{-1}(K_{j+1})$, and the critical point of $f_n$ lies in $\iota_{n+1}^{-1}(K_0)$. The iterate and the degree $d$ of $g$ on the primary components are those of \cite[proof of Theorem~5.1 and \S6.4]{Kah06}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:degree}
$g$ maps each component of $g^{-1}(\mathcal K)$ onto some $K_j$ with degree a power of $2$ at most $d$, and each primary component with degree $d$.
\end{lemma}

\begin{proof}
Let $Y$ be a component of $g^{-1}(\mathcal K)$ and $Y_t=f^t(Y)\subset U_{N-t}$ for $0\le t\le N$. The degree of $g$ on $Y$ is the product over $t<N$ of the degree of $f_{N-t-1}$ on $Y_t$, which is $2$ when $Y_t$ contains the critical point of $f_{N-t-1}$, that is, when $Y_t$ is the primary component $\iota_{N-t}^{-1}(K_0)$, and $1$ otherwise. Images of primary components are primary, so the times $t$ at which $Y_t$ is primary form a final segment of $\{0,\dots,N\}$, along which $Y_t$ runs through the copies of $K_j,K_{j+1},\dots$ for some $j$. Among at most $N=8p$ consecutive times the copy of $K_0$ occurs at most eight times, and for a primary $Y$ exactly eight times.
\end{proof}

\emph{Smoothing.} Fix a map of the sequence. Choose disjoint collars of the ends $K_j$ in $U\setminus\mathcal K$ with conformal coordinates $\zeta_j$ onto $\{1<|\zeta|<r_0\}$, $|\zeta_j|\to1$ at $K_j$, and for small $\varepsilon>0$ let $B_j=K_j\cup\{|\zeta_j|\le1+\varepsilon\}$, a closed disk with smooth boundary that lifted leaves can cross transversally, and $B=B_0\cup\dots\cup B_{p-1}$. Compressing each collar part $\{1+\varepsilon<|\zeta_j|<r_0\}$ onto $\{1<|\zeta_j|<r_0\}$ linearly in $\log|\zeta_j|$, and fixing the rest, is a quasiconformal homeomorphism $U\setminus B\to U\setminus\mathcal K$ whose dilatation $\kappa_\varepsilon$ tends to $1$; it lifts to every covering in sight, holomorphic for the pulled back structures, with the same dilatation, and carries arcs to arcs. A $\kappa'$-quasiconformal map changes extremal widths, local widths and the widths of the quadrilaterals $Q(I,J)$ by factors in $[1/\kappa',\kappa']$. We take $\varepsilon$ so small that $\kappa_\varepsilon\le1+1/(2dw+2)$; then the inner local widths and incident weights, which are at most $\kappa w\le2w$ on the base and $d\kappa w\le2dw$ on its full $g$-pullback by \cref{lem:localwidths}, change by less than $1$, and all widths of quadrilaterals by factors in $[1/1.1,1.1]$. For $\varepsilon$ small and $0\le n\le N$, each component of $(f^n)^{-1}(B)$ contains exactly one component of $(f^n)^{-1}(\mathcal K)$, and it is a closed disk: a bounded complementary component $V$ of it in the disk $U_n$ would satisfy $f^n(\partial V)\subset\partial B_j$, so $f^n(V)$ would be either contained in $\operatorname{int}B_j$, against the choice of component, or contain $U\setminus B_j$, against properness. We call these components the \emph{disks} in $U_n$, and primary if they contain a primary component. Write $Z=U\setminus\operatorname{int}B$ and $Z_N=U_N\setminus\operatorname{int}g^{-1}(B)$; $g\colon Z_N\to Z$ is a finite covering. Arcs of $Z$ and of $U\setminus\mathcal K$ correspond.

\emph{Lifting the leaves.} Let $\ell$ be a leaf of the canonical rectangle of an arc of $\mathcal S$, oriented from $K_j$ to $K_k$. Since $\iota$ is injective near $\mathcal K_{(N)}$, the initial part of $\ell$ lifts by $\iota$ to a path starting at the primary component $\iota^{-1}(K_j)$. We continue the lift until it either tends to $\iota^{-1}(K_k)$, and then $\iota$ maps it onto $\ell$, or leaves every compact subset of $U_N$, as in the proof of \cite[Theorem~5.42]{KKL26}. We call the lift \emph{horizontal} in the first case and \emph{escaping} in the second, and use the same words for its trimmed lift $\xi$ below and for the walk of $\xi$ (\cref{ssec:gaps}). A lift cannot accumulate at an interior point of $U_N$ before its last time, by a local inverse of $\iota$ there. The lifts of distinct leaves are disjoint. On each lift $\tilde\ell$ we mark the point at half the height it attains in the flat coordinates of $\ell$, a point that depends measurably on $\ell$ and not on $\varepsilon$, and we keep the part $\xi$ of $\tilde\ell$ from its last departure from the primary disk at its start before the marked point to its first arrival at the primary disk at its end after it, or to its end if $\tilde\ell$ leaves every compact set; we call $\xi$ the \emph{trimmed lift} of $\ell$. For fixed $\ell$ the lift stays off $\mathcal K_{(N)}$, and its tails tend to its ends. So for $\varepsilon$ small, outside an exceptional set of leaves of mass less than $1$, the marked point lies outside the primary disks, $\xi$ meets no primary disk except at its two ends, and $\xi$ with the non-primary disks filled represents the same arc as $\tilde\ell$; we discard the exceptional leaves. By Sard's and Fubini's theorems, in local coordinates off the finitely many critical points of $g$, we can choose $\varepsilon$ such that almost every lift is transverse to $\partial g^{-1}(B)$. We discard the other leaves, and then each remaining $\xi$ crosses $\partial g^{-1}(B)$ transversally at finitely many points.

\subsection{Segments and walks}\label{ssec:gaps}

The components of $\xi\cap Z_N$ are the \emph{segments} of $\xi$ (\cref{fig:walks}, left); each joins the boundaries of two disks, or a disk to the end of $\xi$. A segment is \emph{trivial} if it joins a disk to itself and is homotopic into that disk with its endpoints sliding on its boundary, and non-trivial otherwise. The \emph{walk} of $\xi$ is the sequence of its non-trivial segments with their oriented proper homotopy classes in $Z_N$ and the disks they join; its classes form Kahn's itinerary of $\xi$ for $Z_N$ \cite[\S2.7]{Kah06}, here with orientations. Trivial segments can be pushed into their disks, so for any set of disks the class of $\xi$ in $U_N$ with those disks filled, split at the other disks and with trivial pieces omitted, is determined by the walk, the disks being simply connected.

\begin{lemma}\label{lem:walkfeatures}
\begin{enumerate}
\item\label{it:dchoices} Let $Y$ be a disk over $B_i$ and $\alpha$ an oriented arc of $Z$ starting at $B_i$. At most $\deg(g|Y)\le d$ arcs of $Z_N$ start at $Y$ and are mapped by $g$ to $\alpha$.
\item\label{it:filtration} For $0\le t\le N$ let $A_t=(f^t)^{-1}(\mathcal K_{(N-t)})\subset U_N$, so that $A_0=\mathcal K_{(N)}$, $A_N=g^{-1}(\mathcal K)$ and $A_0\subset A_1\subset\dots\subset A_N$. The union of the disks that contain components of $A_t$ is the preimage under $f^t\colon U_N\to U_{N-t}$ of the primary disks in $U_{N-t}$, and its complement covers the complement of these primary disks by $f^t$.
\end{enumerate}
\end{lemma}

\begin{proof}
For \cref{it:dchoices}, lift a representative of $\alpha$ under the covering $g\colon Z_N\to Z$ from the points of $\partial Y$ over its initial point; there are $\deg(g|Y)$ of them, and every arc in question is represented by one of these lifts. For \cref{it:filtration}, $A_t\subset A_{t+1}$ because $f(\mathcal K_{(n+1)})=\mathcal K_{(n)}$, and $g=f^{N-t}\circ f^t$; the critical values of $f^t$ lie in $\mathcal K_{(N-t)}$.
\end{proof}

By \cref{lem:walkfeatures}\cref{it:filtration}, filling the disks that contain no component of $A_t$ turns the non-trivial segments of $\xi$ into the \emph{time-$t$ segments} of $\xi$, paths in the complement of the disks of $A_t$, with trivial pieces omitted, each of which projects by $f^t$ to a definite class in the complement of the primary disks in $U_{N-t}$. On passing to arc classes we undo the smoothing on each remaining collar, lifting the compression of \cref{ssec:pullback} to its inverse collars and leaving the filled regions fixed; widths of quadrilaterals then change by factors in $[1/1.1,1.1]$. The time-$0$ segment of a horizontal $\xi$ is $\xi$ itself with all non-primary disks filled; it represents the lift by $\iota$ of the arc of $\ell$.

\subsection{Cutoffs}\label{ssec:cutoffs}

Fix $\eta>0$, a number $m$ to be chosen in \cref{ssec:count} in terms of $\eta$ and $d$ only, and then cutoffs $1>a_1\ge\dots\ge a_m>0$ chosen in this subsection in terms of $\eta$, $d$ and $m$. Follow the walk of a trimmed lift $\xi$; at a given time let $s$ be the number of distinct disks it has met, its starting disk included. A non-trivial segment used at that time is \emph{allowed} if $g$ maps it to an oriented horizontal arc $\alpha$ of $Z$ whose counterpart in $U\setminus\mathcal K$ has canonical weight at least $a_sw$ there, before smoothing. We stop on arrival at the $m$-th distinct disk other than the start, or at the end of $\xi$ if this comes first, and we \emph{reject} $\xi$ if before stopping it uses a non-trivial segment that is not allowed; a segment to the end of an escaping lift is never allowed. This division at the first segment that is not allowed is that of the proof of \cite[Proposition~5.33]{KKL26}, with the allowed classes chosen by cutoffs on the weights.

\begin{remark*}
In that proof the walks are divided at the first arc that is not a pullback of a good arc, and at most $6b$ oriented good arcs end at each small filled Julia set, for parabolically $b$-bounded combinatorics \cite[\S3.1]{KKL26}. The cutoffs give such a bound for every type: at most $2/a_s$ oriented arcs of weight at least $a_sw$ end at $K_j$, since their weights add up to at most $\kappa w$.
\end{remark*}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:cutoffs}
The cutoffs can be chosen so that the rejected leaves have mass less than $\eta pw+o(pw)$.
\end{lemma}

\begin{proof}
Suppose $\xi$ is rejected at a segment leaving a disk $Y$ at a time with $s$ distinct disks seen. Each of these disks other than the start was first reached by an allowed segment used with at most $s-1$ distinct disks seen, so of weight at least $a_{s-1}w$ (with $a_0=1$), from a disk seen earlier. Hence $Y$ is joined to the start by a sequence of at most $s-1$ such segments. We count the disks $Y$ over a fixed $B_i$ that arise in this way, over all primary starts. Projected to $Z$, such a sequence is a path of at most $s-1$ oriented horizontal arcs of weight at least $a_{s-1}w$ ending at $B_i$; at each $B_j$ at most $2/a_{s-1}$ oriented arcs of this weight end, an arc being counted once for each of its orientations that ends there, since their weights in $U\setminus\mathcal K$ add up to at most $X|K_j\le w_j\le\kappa w$. Enumerating backwards from $B_i$ gives at most $(2/a_{s-1})^k$ projected paths of length $k$; over the initial end of each there is exactly one primary disk, and lifting forwards gives at most $d$ choices per arc by \cref{lem:walkfeatures}\cref{it:dchoices}. So there are at most $M_s=\sum_{k<s}(2d/a_{s-1})^k$ disks $Y$ over each $B_i$, a number depending only on $d$, $m$ and $a_{s-1}$.

At such a $Y$, of degree $\mu\le d$ over $B_i$, the segments that cause rejection are non-trivial proper paths from $Y$ that represent no lift of an oriented horizontal arc at $B_i$ of weight at least $a_sw$. Let $r_i$ be the number of these oriented arcs and $\omega_i$ the quantity~\eqref{eq:oneend} at the end $B_i$ of $Z$ for them. By \cref{lem:oneend} and the remark after it, these segments form a family of width at most $\mu\omega_i$, and by \cref{lem:lengtharea}, applied with $\phi=\iota$, the leaves rejected at $Y$ have mass at most $\kappa d\omega_i$. By \cref{ssec:wad}\cref{it:thick}, \cref{lem:weights} and the smoothing,
\[
\begin{aligned}
\sum_i\omega_i &\le \sum_i\big(w_i-X|K_i\big)+\|X^v\|+6pa_sw+2\sum_ir_i+O(p)\\
&\le O(p)+W_{\rm out}+6pa_sw ,
\end{aligned}
\]
because ${\sum_ir_i\le6p}$ and each of the at most $3p$ horizontal arcs of weight below $a_sw$ has two ends. Thus the mass rejected with $s$ distinct disks seen is at most $\kappa dM_s(O(p)+W_{\rm out}+6pa_sw)$. After $a_{s-1}$ choose $a_s$ with $7dM_sa_s\le\eta/m$. Since $6\kappa\le7$, summing over $s\le m$ gives at most
\[
\eta pw+1.05d\Big(\sum_{s=1}^m M_s\Big)\big(O(p)+W_{\rm out}\big)=\eta pw+o(pw).
\]
\end{proof}

\begin{remark*}
With one cutoff $a$ for the whole walk, already at the second distinct disk the bound $M_2=1+2d/a$ on the number of possible disks cancels the saving $a$ in the discarded mass, as $M_2a=a+2d$. With successive cutoffs, $M_2$ is fixed by $a_1$ before $a_2$ is chosen, and $M_2a_2\to0$ as $a_2\to0$.
\end{remark*}

\subsection{The Galois closure}\label{ssec:galois}

By \cite[Proposition~3.1 and its proof]{KLqa} there is a Galois branched covering $G\colon\Sigma\to U$ that factors as $G=g\circ\varpi$ for a branched covering $\varpi\colon\Sigma\to U_N$; $G$ is ramified only over critical values of $g$, which lie in $\mathcal K$, so $\varpi$ is ramified only over points of $g^{-1}(\mathcal K)$, and the deck group of $G$ is the monodromy group of $g$. Let $e$ be the degree of $\varpi$. The components of $G^{-1}(B)$ are the \emph{islands}, and $\Sigma^\circ=\Sigma\setminus\operatorname{int}G^{-1}(B)$, so that $G\colon\Sigma^\circ\to Z$ is a covering. We follow the proof of the Wanderers Theorem \cite[Theorem~D.1]{KKL26}, from one starting island at a time, so that the additive constant is $O(p)$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:islands}
Each island is mapped onto its $B_i$ with degree at most $d_*=(d!)^{(d!)^8}$, and has topology bounded in terms of $d$. Every component of $\Sigma^\circ$, and of $\Sigma^\circ$ with some islands filled, meets the outer boundary $G^{-1}(\partial U)$.
\end{lemma}

\begin{proof}
At most eight critical values of $g$ lie in $B_i$: they are the points $f^{k+1}(c_k)$, $k<N$, where $c_k$ is the critical point of $f_k$, and $f^{k+1}(c_k)$ lies in $K_{k+1}$, indices modulo $p$, by \cref{lem:iterates}. So the local monodromy group of $g$ over $B_i$ is generated by at most eight permutations of the $2^N$ sheets, whose orbits, the components of $g^{-1}(B_i)$, have at most $d$ elements by \cref{lem:degree}. Number the sheets in each orbit and pad by fixed points to $d$ letters; orbits with the same eight-tuple of permutations of $\{1,\dots,d\}$ carry the same action, and there are at most $(d!)^8$ tuples. A word in the generators that is trivial on one orbit of each tuple is trivial everywhere, so the local group has order at most $d_*$. In the regular action that defines $G$, each island over $B_i$ is mapped with degree equal to the order of this group, and the Riemann--Hurwitz formula bounds its Euler characteristic and its number of boundary circles. Every component of $\Sigma^\circ$ covers the connected surface $Z$, so it meets the outer boundary.
\end{proof}

We discard the finitely many leaves whose trimmed lifts meet the branch values of $\varpi$, a set of mass zero. Each remaining trimmed lift $\xi$ lifts by $\varpi$ to $e$ paths in $\Sigma$; we count mass upstairs with all $e$ lifts. A lift $\tilde\xi$ starts on its \emph{starting island}, a component of $\varpi^{-1}$ of the primary disk at the start of $\xi$. Its segments are the lifts of the segments of $\xi$; homotopies lift under $G\colon\Sigma^\circ\to Z$, so a segment upstairs is non-trivial exactly when its image is. There are at most $ep$ starting islands. Suppose the walk of $\xi$ is not rejected and reaches $m$ distinct disks other than the start. Then $\tilde\xi$ reaches $m$ distinct islands other than its starting island $I_0$, and we cut it at its first arrival at the $m$-th of them. By the trim, $\xi$ does not return to its starting disk before its end, and $\tilde\xi$ is cut no later than that end, with equality only if the terminal disk differs from the start; so $\tilde\xi$ does not return to $I_0$. All non-trivial segments used are allowed at the last cutoff $a_m$.

In $S=\Sigma\setminus\operatorname{int}I_0$, with the other islands as marked sets, $\tilde\xi$ is a good path in the sense of Kahn and Lyubich \cite[\S2.3]{KLqa}: a path from $\partial S$ to an island whose interior misses $\partial S$ and that island. Let $I_1,\dots,I_m$ be the islands other than $I_0$ it meets, in the order of first arrival, $C_j$ its part up to the first point of $I_j$, and $\delta_j$ the last segment of $C_j$, its \emph{$j$-th terminal segment}. Two disjoint properly homotopic paths bound a \emph{big rectangle}, with its \emph{base} and \emph{roof} on the boundary \cite[Lemma~2.1(i)]{KLqa}, and two disjoint terminal segments in one class of $\Sigma^\circ$ bound a \emph{little rectangle}. Two such paths have the same \emph{route} if
\begin{enumerate}
\item\label{it:route1} their $C_j$ have the same proper homotopy classes in $S$ with the interiors of $I_j,I_{j+1},\dots$ and of the islands never met removed;
\item\label{it:route2} their $\delta_j$ have the same classes in $\Sigma^\circ$;
\item\label{it:route3} when the paths are disjoint, the big rectangles $R_j$ bounded by their $C_j$ share a base;
\item\label{it:route4} when the paths are disjoint, each $R_j$ shares its roof with the little rectangle $T_j$ bounded by their $j$-th terminal segments.
\end{enumerate}
Item~\cref{it:route1} is the route of \cite[\S2.3]{KLqa}, and \cref{it:route2,it:route3,it:route4} its roof and base parallelism \cite[\S2.2]{KLqa}. Paths with the same route are \emph{parallel} in the sense of \cite[\S2.3]{KLqa}. Every component of $\Sigma^\circ$ carrying a path between two different islands has at least three boundary circles, by \cref{lem:islands}, so \cite[Lemma~2.1]{KLqa} applies to all the surfaces below.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth,font=\footnotesize]
\def\lam{plot[smooth,tension=0.6] coordinates {(0.42,0.15) (0.95,0.45) (1.5,0.5) (2.1,0.3) (2.65,-0.15) (3.0,-0.3) (3.5,-0.05) (4.05,0.32) (4.25,0.62) (4.3,0.86) (4.45,1.03) (4.6,0.86) (4.63,0.62) (4.8,0.32) (5.35,0)}}
\def\lamA{plot[smooth,tension=0.6] coordinates {(0.3,-0.34) (0.8,-0.72) (1.45,-0.95)}}
\def\lamB{plot[smooth,tension=0.6] coordinates {(1.45,-0.95) (2.0,-1.07) (2.55,-1.03) (2.97,-0.54)}}
\draw[very thick] \lam;
\draw[gray,thick] \lamA;
\draw[gray,thick,dashed,dash phase=3pt] \lamB;
\filldraw[fill=gray!25] (0,0) circle (0.45) (5.8,0) circle (0.45);
\filldraw[fill=white] (1.5,0.5) circle (0.35) (3.0,-0.3) circle (0.35) (4.4,0.4) circle (0.35) (1.45,-0.95) circle (0.3);
\begin{scope}
\clip (1.5,0.5) circle (0.35) (3.0,-0.3) circle (0.35) (4.4,0.4) circle (0.35) (1.45,-0.95) circle (0.3);
\draw[gray] \lam \lamA \lamB;
\end{scope}
\fill (0,0) ellipse (0.17 and 0.1) (5.8,0) ellipse (0.17 and 0.1);
\node at (0,0.7) {primary};
\node at (5.8,0.7) {primary};
\node at (1.5,1.05) {$Y$};
\node at (3.6,0.28) {$\xi$};
\node at (0.7,-1.02) {$\xi'$};
\node at (4.45,1.27) {trivial};
\node at (2.45,-1.48) {not allowed};
\node at (5.3,-0.85) {$Z_N$};
\begin{scope}[xshift=7cm]
\fill[gray!15] (3.1,0.56) -- (5.9,0.56) -- (5.9,-0.56) -- (3.1,-0.56) -- cycle;
\foreach \o/\st in {0.56/1.12,0.42/1.26,-0.42/1.26,-0.56/1.12} {
  \draw[gray,thick] (\st,\o) -- (5.9,\o);
}
\draw[very thick] (1.4,0) -- (5.9,0);
\filldraw[fill=white] (0.7,0) circle (0.7) (3.1,0) circle (0.72) (5.9,0) circle (0.72);
\begin{scope}
\clip (3.1,0) circle (0.72);
\foreach \o in {0.56,0.42,0,-0.42,-0.56} {\draw[gray] (2.3,\o) -- (3.9,\o);}
\end{scope}
\node at (0.45,0) {$I_0$};
\node at (3.1,0.95) {$I_1$};
\node at (5.9,0.95) {$I_2$};
\node at (2.1,0.92) {buffer};
\node at (2.1,-0.82) {buffer};
\node at (4.5,0.9) {$\beta_1$};
\node at (4.5,-0.8) {$\beta_2$};
\node at (2.1,0.25) {$\tilde\xi$};
\node at (4.95,0.27) {$T_2$};
\node at (4.3,-0.22) {$\delta_2$};
\draw[<->] (1.2,-1.2) -- (5.3,-1.2) node[midway,fill=white,inner sep=2pt] {$R_2$};
\end{scope}
\end{tikzpicture}
\caption{Left: a trimmed lift $\xi$ in $U_N$ and its segments, the pieces of $\xi$ in $Z_N$ between the disks, one of them trivial; its walk is the sequence of its non-trivial segments, and a lift $\xi'$ that uses a segment not allowed by the cutoffs before stopping is rejected. Right: in $\Sigma$, a bundle of paths from the starting island $I_0$ with first hits $I_1,I_2$, its two buffers, and a flanked path $\tilde\xi$, whose second terminal segment $\delta_2$ lies in the little rectangle $T_2$ bounded by the second terminal segments of the buffer leaves $\beta_1$ and $\beta_2$; the big rectangle $R_2$ between the same leaves runs from $I_0$ across $I_1$ to $I_2$.}
\label{fig:walks}
\end{figure}

\subsection{Routes from one starting island}\label{ssec:routes}

Fix a starting island $I_0$, and on each boundary circle of each island one point, called forbidden. The lifted paths are disjoint, so each forbidden point lies on at most one of them, and we delete those finitely many paths. For a path from $I_0$ with ordered first hits $I_1,\dots,I_m$, sort the paths from $I_0$ into \emph{bundles} by the tuple $(I_1,\dots,I_m)$ and by the classes of their $C_j$ and $\delta_j$ in \cref{it:route1,it:route2} of \cref{ssec:galois}, taken through homotopies whose endpoints avoid the forbidden points. For two disjoint paths in one bundle, \cite[Lemma~2.1(ii)]{KLqa} puts the base of each big rectangle $R_j$ on the arc between the two starting points that misses the forbidden point, and the roofs of $R_j$ and of $T_j$ on the arc between the two $j$-th first hits that misses the forbidden point. So \cref{it:route3,it:route4} hold as well, and the two paths have the same route.

\begin{remark*}
The forbidden points exclude the configuration of \cite[Figure~2.1]{KLqa}, two disjoint paths with the same classes whose big and little rectangles have complementary roofs. They also give the big rectangles of two paths in a bundle one base, which the proof of \cref{lem:multiplicity} uses to trace a path back to its starting island.
\end{remark*}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:groups}
The paths from $I_0$ fall into at most $C(m,d,a_m)$ bundles.
\end{lemma}

\begin{proof}
It suffices to bound the number of bundles met by any finite sample of the paths from $I_0$. Its islands lie in the ball of radius $m$ about $I_0$ in the graph whose vertices are the islands and whose edges are the allowed segment classes; this graph has degree at most $2d_*/a_m$, since at most $2/a_m$ oriented arcs of weight at least $a_mw$ start at each $B_i$ and each lifts to at most $d_*$ classes from an island over $B_i$. Hence the islands of the sample are boundedly many, and its non-trivial segments lie in boundedly many classes, their number depending only on $m$, $d$ and $a_m$.

Take a regular neighborhood of the visited islands and of all segments of the sample, and let $\Sigma'$ be its union with every complementary disk that contains no island and misses the outer boundary. To bound the topology of $\Sigma'$ we remove segments from the neighborhood. A trivial segment and an arc of the boundary of its island bound a disk in $\Sigma^\circ$, and every other segment in this disk is trivial too, as the segments are disjoint. So we may start with an innermost one, whose disk contains no other segment. Its band and this disk can be removed together, and what is left, with its complementary disks added, is homeomorphic to $\Sigma'$. In this way we remove all trivial segments. Two properly homotopic segments now bound a rectangle in $\Sigma^\circ$ in which every segment is properly homotopic to both. We take two consecutive ones, with no segment between them, and remove the band of one of them together with the rectangle, again without changing the surface up to homeomorphism. In the end each class has at most one segment. So $\Sigma'$ is homeomorphic to a surface built from boundedly many islands of bounded topology, boundedly many bands and some disks, and its topology is bounded in $m$, $d$, $a_m$.

But $\Sigma'$ itself contains the whole sample, and we count there. For a fixed tuple and $j$, the sample's prefixes, respectively last segments, are disjoint arcs between different circles of $\Sigma'$ with the appropriate islands removed, and those in different classes of the full surface are in different classes there. A surface of genus $n_1$ with $b\ge2$ boundary circles, one marked point on each, and $n_0$ punctures carries at most
\[
6n_1+4b+3n_0-6
\]
disjoint pairwise non-homotopic arcs between different circles. To see this, slide the endpoints on each circle, keeping their order and avoiding the marked point, to one vertex, and complete the arcs to a triangulation whose vertices are these $b$ points and the punctures, with one boundary edge on each circle; by Euler's formula it has $6n_1+4b+3n_0-6$ interior edges. So there are boundedly many classes relative to the forbidden points, hence at most $C(m,d,a_m)$ bundles.
\end{proof}

The paths of a bundle are linearly ordered by their starting points on the start circle minus its forbidden point; by \cite[Lemma~2.1(iii)]{KLqa} a path between two others crosses their big rectangle from base to roof, and the little rectangles are nested under truncation \cite[Lemmas~2.9 and~2.11]{KLqa}. From each bundle we delete \emph{buffers} of mass $10$ (the value \cref{lem:fourleaves} needs) at its two ends in this order, and we delete the bundle entirely if its mass is at most $20$. By \cref{lem:groups} this costs mass at most $20\,C(m,d,a_m)\,ep$ upstairs, that is $O(p)$ after division by $e$. We call the paths that remain \emph{flanked} (\cref{fig:walks}, right). A flanked path lies between any leaf of one buffer of its bundle and any leaf of the other, so its $k$-th terminal segment lies in the little rectangle $T_k$ of any such pair of buffer leaves.

\subsection{Multiplicity}\label{ssec:multiplicity}

The buffers serve to compare two flanked paths whose $k$-th terminal segments pass, after deck transformations, through one point: two disjoint buffer paths of each bundle put the two segments in little rectangles $T_k$ that overlap, which forces the segments into one unoriented class (\cref{lem:multiplicity}), and the next lemma finds the four buffer paths, pairwise disjoint.

\needspace{4\baselineskip}
\begin{lemma}[{\cite[Lemma~2.14]{KLqa}}, for deck translates and quasiregular lifts]\label{lem:fourleaves}
Let $\mathcal B_1,\mathcal B_2$ be the two buffers of a bundle, and $\mathcal B_3,\mathcal B_4$ the images under one deck transformation of the two buffers of a bundle, possibly the same one. Then there are paths $\beta_k\in\mathcal B_k$ that are pairwise disjoint.
\end{lemma}

\begin{proof}
Lifted paths are pairwise disjoint, so the paths in $\mathcal B_1\cup\mathcal B_2$ are pairwise disjoint, like those in $\mathcal B_3\cup\mathcal B_4$. Each path in $\mathcal B_k$ is a copy of a part of a leaf, obtained by lifting through $\iota\circ\varpi$ and, for $k>2$, applying a deck transformation, and different copies of a leaf are counted separately in the mass. Off finitely many points, $\mathcal B_k$ is locally the image of the flat foliation of a canonical rectangle under a smooth branch of $(\iota\circ\varpi)^{-1}$, composed with the transformation. This branch is $\kappa$-quasiconformal, so in terms of the flat coordinates $(x_k,y_k)$ it gives we have $|\nabla x_k|^2dA\le\kappa\,dx_k\,dy_k$. The paths of $\mathcal B_k$ are disjoint and each has flat height at most $1$ in all, so $\int|\nabla x_k|^2\,dA\le10\kappa$ over their union. Now let $k\le2<l$. We divide the set of points that lie both on a path of $\mathcal B_k$ and on one of $\mathcal B_l$ into countably many Borel pieces, on each of which one branch gives the copies in $\mathcal B_k$ and one those in $\mathcal B_l$, and apply the area formula to the map $(x_k,x_l)$ on each piece. Its Jacobian is at most $|\nabla x_k||\nabla x_l|$. Adding over the pieces, we see that the integral over $\mathcal B_k\times\mathcal B_l$ of the number of intersections is at most $\int|\nabla x_k||\nabla x_l|\,dA\le10\kappa$, by the Cauchy--Schwarz inequality. Choosing $\beta_k$ independently according to normalized mass, each of the four pairs $(k,l)$ with $k\le2<l$ meets with probability at most $\kappa/10$, and the pairs within $\{1,2\}$ and within $\{3,4\}$ never meet. Since $4\kappa/10<1$, some choice is pairwise disjoint.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}[{\cite[Lemma~2.15]{KLqa}, with the deck group as in \cite[proof of Theorem~D.1]{KKL26}}]\label{lem:multiplicity}
For each $k\le m$ and each $y\in Z$, at most $2de$ points of $G^{-1}(y)$ lie on $k$-th terminal segments of flanked paths.
\end{lemma}

\begin{proof}
Fix $x\in G^{-1}(y)$. For each point $z$ of $G^{-1}(y)$ on the $k$-th terminal segment of a flanked path choose a deck transformation $\sigma$ with $\sigma(z)=x$. Compare two of the translated segments through $x$, from bundles $\mathcal G$ and $\mathcal G'$ with starting islands $I_0$ and $I_0'$ before translation, and let $\sigma$ and $\sigma'$ be the two transformations. We apply $\sigma^{-1}$ to both segments. Then $\mathcal G$ is back in its place, and only $\mathcal G'$ is translated, by $\sigma^{-1}\sigma'$. By \cref{lem:fourleaves}, applied to the buffers of $\mathcal G$ and the buffers of $\mathcal G'$ translated by $\sigma^{-1}\sigma'$, there are four pairwise disjoint buffer paths, $\beta_1,\beta_2$ for $\mathcal G$ and $\beta_3,\beta_4$ for the translate of $\mathcal G'$. The two segments lie in the corresponding little rectangles $T_k$, which therefore overlap. Since their vertical sides are disjoint, one vertical side of one of them crosses the other from base to roof, as in the proof of \cite[Proposition~2.12]{KLqa}, so the two segments have the same unoriented class in $\Sigma^\circ$. A proper non-trivial arc has distinct directions, as its two boundary lifts in the universal cover are distinct and no deck transformation interchanges them; so if the two segments project to the same oriented class in $Z$, they have the same oriented class upstairs.

In that case the two starting islands coincide after translation; this is what keeps the count at $2de$, whatever the number of bundles. To see this, interchange the two bundles if necessary, and let $C'$ be the translated buffer path whose $k$-th terminal segment is the side found, which crosses $T_k(\beta_1,\beta_2)$ positively. Let $I'$ be the island on which $C'$ starts. The big rectangle $R_k$ of the parts of $\beta_1$ and $\beta_2$ up to their $k$-th hits has its base on $\partial I_0$ and shares its roof, on $\partial I_k$, with $T_k(\beta_1,\beta_2)$; between them it meets no islands but $I_1,\dots,I_{k-1}$. We trace $C'$ backwards from its $k$-th hit, which lies on the roof. As $C'$ is disjoint from $\beta_1$ and $\beta_2$ and does not meet $I_k$ earlier, it can leave $R_k$ only through the base.

Suppose that it never reaches the base. Then $C'$ lies in $R_k$ up to its $k$-th hit, so $I'$ is one of $I_1,\dots,I_{k-1}$, and only $k-1$ other islands are available for its first $k$ hits, a contradiction. So $C'$ meets $I_0$ on the base. From its last point there it crosses $R_k$ from base to roof, so by \cite[Lemma~2.9]{KLqa}, all $R_j$ sharing the base, it meets $I_1,\dots,I_k$. If $I'\ne I_0$, then either $I'$ is one of $I_1,\dots,I_{k-1}$, and $C'$ returns to its starting island, which lifted paths do not do; or $C'$ meets the $k$ islands $I_0,I_1,\dots,I_{k-1}$ before $I_k$, which is then not its $k$-th hit. Hence $I'=I_0$.

Thus at $x$ all translated segments have at most two directions, and for each direction one translated starting island $I_x$. A deck transformation $\sigma$ with $\sigma^{-1}(I_x)$ a starting island is determined by $\sigma^{-1}(t)$ for a regular point $t\in I_x$, and $\sigma^{-1}(t)$ lies in the union of the starting islands over the same $B_i$, which has total degree $de$ over $B_i$ by \cref{lem:degree}. Hence there are at most $de$ such $\sigma$ per direction, and each contributes at most one point, namely $z=\sigma^{-1}(x)$.
\end{proof}

\subsection{The count}\label{ssec:count}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:many}
The leaves whose walks are not rejected and reach $m$ distinct disks other than the start have mass at most $4\kappa d\,pw/m+O(p)$, where the constant depends only on $d$, $m$ and the cutoffs.
\end{proposition}

\begin{proof}
By \cref{ssec:wad}\cref{it:max,it:cov} and the smoothing, each of the at most $6p$ oriented arcs $\alpha$ of $\mathcal S$ has a metric on $Z$ of area at most $W_{\rm can}(\alpha)+3$ giving every path in $Z$ that represents $\alpha$ length at least $1$. Their maximum $\rho$ has area at most $2\|X^h\|+18p\le p\kappa w+18p\le2pw+18p$, by \cref{lem:weights}, and gives every segment that represents a lift of an arc of $\mathcal S$ length at least $1$. For $k\le m$ let $\Delta_k$ be the union of the $k$-th terminal segments of the flanked paths upstairs, and put $\rho_k=G^*\rho$ on $\Delta_k$ and $0$ elsewhere. By \cref{lem:multiplicity} the area of $\rho_k$ is at most $2de(2pw+18p)$. The sets $\Delta_k$ are disjoint up to null sets, because the lifted paths are disjoint and the terminal segments of one path have disjoint interiors, so $\hat\rho=\sum_k\rho_k$ has area at most $2de(2pw+18p)m$, and every flanked path has $\hat\rho$-length at least $m$. By \cref{lem:lengtharea}, applied with $\phi=\iota\circ\varpi$, the flanked paths have mass at most $2\kappa de(2pw+18p)/m$ upstairs. Adding the buffers and dividing by $e$ gives the bound.
\end{proof}

We now choose $m\ge5d/\eta$, before the cutoffs, so that the leaves of \cref{prop:many} have mass at most $\eta pw+o(pw)$.

\subsection{Finitely many walks}\label{ssec:finite}

We now discard the rejected leaves and the leaves of \cref{prop:many}. The walks of the leaves not yet discarded are not rejected and meet fewer than $m$ distinct disks other than the start. Every such walk is horizontal, ends at a primary disk, and uses only allowed segments, so its disks lie within $m$ steps of its primary start in a graph of degree at most $2d/a_m$, by \cref{lem:walkfeatures}\cref{it:dchoices}. So the allowed non-trivial segment classes from all these disks number at most $C_1p$, counted with multiplicity, with $C_1$ depending on $d$, $m$, $a_m$. Each has canonical weight at most $\kappa w\le2w$ by \cref{ssec:wad}\cref{it:cov,it:thick} and \cref{lem:localwidths}, so by \cref{ssec:wad}\cref{it:max} the maximum of metrics testing them has area at most $C_1p(2w+3)$, and a walk with more than $r$ non-trivial segments has length at least $r$. By \cref{lem:lengtharea} these walks have mass at most $\kappa C_1p(2w+3)/r^2$, and we choose $r$ so large that this is at most $\eta pw$ for large $w$, and discard them. The walks with at most $r$ non-trivial segments are at most $C_2p$ in number, with $C_2=\sum_{k\le r}(2d/a_m)^k$, since a walk is determined by its primary start and its segments. We discard each family of leaves sharing one walk whose mass is less than $cw$, with $c=\eta/C_2$, at a cost of at most $\eta pw$. The leaves that remain, and their walks, are called \emph{retained}. Nothing in the choices of $m$, $a_1,\dots,a_m$, $r$ and $c$ depends on $p$. With \cref{lem:weights,lem:cutoffs,prop:many} we have proved the following.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:retained}
There are at most $C_2p$ retained walks, each carried by leaves of total mass at least $cw$, and the retained leaves have mass at least $pw/(4\kappa)-4\eta pw-o(pw)$.
\end{proposition}

\section{Alignment and the proof of amplification}\label{sec:align}

We continue with the sequence of maps fixed at the start of \cref{sec:walks}, with $\eta=1/200$ and the constants of \cref{prop:retained}. That proposition bounds the mass of the retained leaves from below; we bound from above, by $\kappa w/16$, the mass of the retained leaves in the canonical rectangle of each arc of $\mathcal S$, and the two bounds are incompatible for large $w$. Through the marking $h$ of \cref{thm:marking} we read arcs of $U\setminus\mathcal K$ as arcs of $\mathbb C\setminus D$, so that $\mathcal S$ becomes a set of at most $3p$ pairwise disjoint horizontal arcs of $\mathbb C\setminus D$. For a set $\mathcal E$ of horizontal arcs of $\mathbb C\setminus D$ let $P^*\mathcal E$ be the set of all lifts of its arcs to $\mathbb C\setminus P^{-1}(D)$. We say that a horizontal arc $\beta$ of $\mathbb C\setminus D$ is \emph{realized} from a set $T$ of horizontal arcs of $\mathbb C\setminus P^{-1}(D)$ if there are arcs $\alpha_1,\dots,\alpha_k\in T$ and representatives $a_1,\dots,a_k$ such that the concatenation of $a_1,\dots,a_k$, with consecutive endpoints joined inside the components of $P^{-1}(D)\setminus D$ they lie on, is a path, not necessarily embedded, that represents $\beta$ in $\mathbb C\setminus D$. Kahn's topological arrow \cite[\S5.1]{Kah06} is the special case of an embedded concatenation. Let
\[
\mathcal R(\mathcal E)=\{\beta\in\mathcal S:\ \beta\text{ is realized from }P^*\mathcal E\}.
\]
The operator $\mathcal R$ is monotone.

\subsection{The time-\texorpdfstring{$t$}{t} arcs of a walk}\label{ssec:timet}

Fix a retained walk, carried by a family of leaves of mass at least $cw$. For $0\le t\le N$ the non-trivial time-$t$ segments of the trimmed lifts of these leaves represent the same sequence of classes, since the walk determines this sequence for a trimmed lift with any set of disks filled. Let $\gamma$ be one of these classes. By \cref{lem:lengtharea}, applied with $\phi=\iota$, every metric on $U_N$ that gives length at least $1$ to the paths in the complement of the disks of $A_t$ representing $\gamma$ has area at least $cw/\kappa$. So by \cref{ssec:wad}\cref{it:max} and the smoothing, the canonical weight of $\gamma$ in $U_N\setminus A_t$, without smoothing, is at least $cw/(2\kappa)$ for large $w$. By \cref{lem:walkfeatures}\cref{it:filtration} and \cref{ssec:wad}\cref{it:cov}, the canonical WAD of $U_N\setminus A_t$ is the pullback under $f^t$ of that of $U_{N-t}\setminus\mathcal K_{(N-t)}$. The image under $f^t$ of an embedded path may cross itself, but $\gamma$ has positive weight, so it is a lift of an arc of positive weight. Hence the class $f^t(\gamma)$ is an arc of $U_{N-t}\setminus\mathcal K_{(N-t)}$, with an embedded representative, and it has the same canonical weight as $\gamma$. By \cref{ssec:wad}\cref{it:imm}, applied to $\iota_{N-t}$, which is $\kappa$-quasiregular and homotopic, relative to collars of the ends at $\mathcal K_{(N-t)}$, to a homeomorphism onto $U\setminus\mathcal K$ (\cref{thm:marking}), the canonical weight of $\iota_{N-t}f^t(\gamma)$ in $U\setminus\mathcal K$ is at least $cw/(2\kappa^2)-2$. The canonical weight of this horizontal arc is positive for large $w$, so it lies in $\mathcal S$. Let $\mathcal X_t\subset\mathcal S$ be the set of these arcs, for all non-trivial time-$t$ segments of the walk; through the identifications of \cref{lem:hnt,lem:filling} they are the classes of the time-$t$ segments in $\mathbb C\setminus D$ after projection by $P^t$. The time-$0$ arc is the arc $\beta\in\mathcal S$ of the leaves, so $\mathcal X_0=\{\beta\}$.

\begin{lemma}\label{lem:onestep}
$\mathcal X_t\subset\mathcal R(\mathcal X_{t+1})$ for $0\le t<N$.
\end{lemma}

\begin{proof}
Let $\gamma$ be a non-trivial time-$t$ segment. The disks of $A_{t+1}$ that are not disks of $A_t$ cut $\gamma$ into pieces, and its non-trivial pieces are time-$(t+1)$ segments. The trivial pieces can be pushed into the disks at their ends. Let $B'$ be the union of the primary disks in $U_{N-t-1}$. By \cref{lem:walkfeatures}\cref{it:filtration} the disks of $A_{t+1}$ have union $(f^{t+1})^{-1}(B')$, so $f^t$ maps their complement onto $U_{N-t}\setminus f^{-1}(B')$ as a covering, and we identify the resulting classes with the unsmoothed ones, in the complement of $f^{-1}(\mathcal K_{(N-t-1)})$, by the lifted compressions of \cref{ssec:pullback}. Thus the non-trivial pieces go to non-trivial classes there. These are arcs for the same reason as $f^t(\gamma)$, since the pieces have positive canonical weight in $U_N\setminus A_{t+1}$, which covers the complement of $f^{-1}(\mathcal K_{(N-t-1)})$ by $f^t$. Their images under $f$ are the projections of time-$(t+1)$ segments. These arcs concatenate, through the disks of $f^{-1}(\mathcal K_{(N-t-1)})$ that are not in $\mathcal K_{(N-t)}$, to a path representing $f^t(\gamma)$ in $U_{N-t}\setminus\mathcal K_{(N-t)}$. The lifts are taken before the auxiliary components are filled, and through the identifications of \cref{lem:hnt,lem:filling} the covering $f\colon U_{N-t}\setminus f^{-1}(\mathcal K_{(N-t-1)})\to U_{N-t-1}\setminus\mathcal K_{(N-t-1)}$ becomes $P\colon\mathbb C\setminus P^{-1}(D)\to\mathbb C\setminus D$, compatibly with filling. So the arc of $\gamma$ in $\mathbb C\setminus D$ is realized from lifts of arcs of $\mathcal X_{t+1}$.
\end{proof}

\needspace{6\baselineskip}
\subsection{Pruning}\label{ssec:pruning}

Put $\mathcal S_0=\mathcal S$ and $\mathcal S_{k+1}=\mathcal S_k\cap\mathcal R(\mathcal S_k)$.

\begin{lemma}\label{lem:pruning}
For every retained walk, $\mathcal X_t\subset\mathcal S_k$ whenever $t\le N-k$. There is $k_0\le3p$ such that $\mathcal S_k=\mathcal S_{k_0}$ for all $k\ge k_0$, and every arc of $\mathcal S_{k_0}$ is realized from $P^*\mathcal S_{k_0}$.
\end{lemma}

\begin{proof}
We argue by induction on $k$. For $k=0$, $\mathcal X_t\subset\mathcal S$ for every $t$. If $\mathcal X_t\subset\mathcal S_k$ for all $t\le N-k$, then for $t\le N-k-1$ both $\mathcal X_t$ and $\mathcal X_{t+1}$ lie in $\mathcal S_k$, and by \cref{lem:onestep} and monotonicity $\mathcal X_t\subset\mathcal R(\mathcal X_{t+1})\subset\mathcal R(\mathcal S_k)$, so $\mathcal X_t\subset\mathcal S_{k+1}$. The sets $\mathcal S_k$ decrease and $\mathcal S$ has at most $3p$ elements, so some $k_0\le3p$ has $\mathcal S_{k_0+1}=\mathcal S_{k_0}$, that is, $\mathcal S_{k_0}\subset\mathcal R(\mathcal S_{k_0})$, and then $\mathcal S_k=\mathcal S_{k_0}$ for all $k\ge k_0$.
\end{proof}

Since $N-3p=5p$, \cref{lem:pruning} gives $\mathcal X_0\cup\mathcal X_{5p}\subset\mathcal S_{k_0}$ for every retained walk.

\subsection{Alignment}\label{ssec:alignment}

In Kahn's terms, \cref{lem:pruning} says that $\mathcal S_{k_0}$ is invariant, except that the concatenations need not be embedded. Kahn proves that invariant horizontal arc diagrams are aligned with $\mathcal T$ \cite[Lemma~5.4]{Kah06}, and his proof uses invariance only through \cite[Lemma~5.3]{Kah06}, which holds for realization as well. For a vertical arc $\gamma$ of $\mathbb C\setminus P^{-1}(D)$ landing on $D$ we also write $\gamma$ for the arc of $\mathbb C\setminus D$ it represents.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:arrowvertical}
Let $\mathcal E$ be a set of horizontal arcs of $\mathbb C\setminus P^{-1}(D)$, $\beta$ a horizontal arc of $\mathbb C\setminus D$ realized from $\mathcal E$, and $\gamma$ a vertical arc of $\mathbb C\setminus P^{-1}(D)$ landing on $D$ with $\langle\alpha,\gamma\rangle=0$ for every $\alpha\in\mathcal E$. Then $\langle\beta,\gamma\rangle=0$.
\end{lemma}

\begin{proof}
Let $\alpha_1,\dots,\alpha_k\in\mathcal E$ be arcs from which $\beta$ is realized. Their geodesic representatives, for a hyperbolic metric on $\mathbb C\setminus P^{-1}(D)$ in which the holes are bounded by geodesics, together with that of $\gamma$, meet minimally, so $\gamma$ has a representative $c$ disjoint from representatives $a_1,\dots,a_k$. Joining the successive ends of the $a_j$ inside the components of $P^{-1}(D)\setminus D$ they lie on gives a path $b$, not necessarily embedded, that represents $\beta$, and $c$ avoids it, since $c$ meets $P^{-1}(D)$ only at its end on $D$, where the end of $b$ can be slid away. The least number of intersections of a path representing $\beta$ with one representing $\gamma$ is attained by geodesic representatives, which are embedded, so $\langle\beta,\gamma\rangle=0$.
\end{proof}

\begin{lemma}\label{lem:aligned}
Every arc of $\mathcal S_{k_0}$ is aligned with $\mathcal T$.
\end{lemma}

\begin{proof}
We follow Kahn's proof of \cite[Lemma~5.4]{Kah06}, with \cref{lem:arrowvertical} in place of his Lemma~5.3. The arcs of $\mathcal S_{k_0}$ are pairwise disjoint. The unbounded component of the complement of disjoint representatives and of $D$ meets $D$ on its boundary, which gives a vertical arc $\gamma_0$ with $\langle\alpha,\gamma_0\rangle=0$ for all $\alpha\in\mathcal S_{k_0}$. If $\gamma$ is a vertical arc with $\langle\alpha,\gamma\rangle=0$ for all $\alpha\in\mathcal S_{k_0}$ and $\gamma'$ is a lift of $\gamma$ landing on $D$, then $\gamma'$ meets no arc of $P^*\mathcal S_{k_0}$, and by \cref{lem:pruning,lem:arrowvertical} it meets no arc of $\mathcal S_{k_0}$. By induction the same holds for all iterated lifts of $\gamma_0$, which include every vertical arc that does not meet $\mathcal T$ \cite[Lemma~4.11]{Kah06}. So every arc of $\mathcal S_{k_0}$ has intersection number $0$ with every vertical arc that does not meet $\mathcal T$, and a horizontal arc with this property is aligned with $\mathcal T$, as Kahn observes at the start of \cite[\S4.9]{Kah06}. Indeed, as the complement of $\mathcal T$ in the sphere is connected, each arc of $\partial D_j$ between consecutive points at which components of $\mathcal T\setminus D$ are attached can be joined to $\infty$ off $\mathcal T$; disjoint such vertical arcs cut $\mathbb C\setminus D$ into simply connected pieces, each containing one component $X$ of $\mathcal T\setminus D$ and meeting each disk on the closure of $X$ in one boundary arc. A horizontal arc with intersection number $0$ with each of them has a representative, a geodesic one, that meets none of them, which lies in one piece and there can be pushed into the closure of $X$, its ends sliding on $D$.
\end{proof}

\subsection{Flags and the end of the proof}\label{ssec:end}

\begin{proof}[Proof of \cref{thm:general}]
As in Kahn's entropy argument \cite[Lemma~5.10]{Kah06}, fix an arc $\beta\in\mathcal S$ and consider all retained walks whose leaves belong to the canonical rectangle of $\beta$. If there are any, $\beta\in\mathcal S_{k_0}$, so $\beta$ is an edge of $\mathcal H$ by \cref{lem:aligned}; let $v,v'$ be its endpoints. In $U_N$ with only the disks of $A_{5p}$ marked, the homeomorphisms of \cref{lem:hnt} identify the complement of these disks with $\mathbb C\setminus P^{-5p}(D)$ and $f^{5p}$ with $P^{5p}$, and after filling the other disks the identification agrees with the one through $\iota$ (\cref{lem:filling}). The non-trivial time-$5p$ segments of a retained walk project by $P^{5p}$ to arcs of $\mathcal X_{5p}$, which are aligned with $\mathcal T$ by \cref{lem:aligned}, so they are aligned with $\mathcal T^{5p}=P^{-5p}(\mathcal T)$, since the lift of a path in a component of $\mathcal T\setminus D$ lies in a component of $\mathcal T^{5p}\setminus P^{-5p}(D)$. Hence the time-$5p$ segments of a retained walk along $\beta$ form an edge path in the tree of complete graphs $\mathcal H_{5p}$ from $v$ to $v'$. By~\eqref{eq:cor410} with $l=5$ the distance from $v$ to $v'$ in $\mathcal H_{5p}$ is $q\ge32$, and \cref{lem:flags} gives pairwise disjoint flags $\Pi_0,\dots,\Pi_{q-1}$ of $\mathcal H_{5p}$, each containing an edge of every such edge path.

Fix $i<q$. The map $P^{5p}$ carries $\Pi_i$ bijectively onto a flag of $\mathcal H$ at some $D_j$ \cite[\S4.7]{Kah06}, so the classes of $\Pi_i$ used by retained walks along $\beta$ go to distinct arcs of $U\setminus\mathcal K$ with an end at $K_j$. By \cref{ssec:timet} each of them has canonical weight $u$ at least $cw/(2\kappa)$ without smoothing, and its image has canonical weight $u'$ with $u+2\le\kappa(u'+2)$, so $u'\ge cw/3$ for large $w$. The canonical weights of distinct arcs at $K_j$ add up to at most $w_j\le\kappa w$, by \cref{ssec:wad}\cref{it:thick} and \cref{lem:localwidths}. So at most $3\kappa/c\le4/c$ classes of $\Pi_i$ are used, the sum of their weights $u+2$ is at most $\kappa(\kappa w+8/c)\le\kappa^2w+9/c$, and by \cref{ssec:wad}\cref{it:max} and the smoothing there is a metric $\rho_i$ on $U_N$ of area at most $1.1(\kappa^2w+9/c)+1\le2w$ that gives length at least $1$ to every path in the complement of the disks of $A_{5p}$ representing one of them.

On each retained leaf along $\beta$ choose, for each $i<q$, the first non-trivial time-$5p$ segment in a class of $\Pi_i$; these segments are distinct, since the flags are disjoint, and segments of distinct leaves are disjoint. Let $G_i$ be the union over the leaves of the segments chosen for $i$, and let $\rho=\rho_i$ on $G_i$ and $\rho=0$ elsewhere. Then $\rho$ has area at most $2qw$, and every retained leaf along $\beta$ has $\rho$-length at least $q$. By \cref{lem:lengtharea}, applied with $\phi=\iota$, these leaves have mass at most $2\kappa w/q\le\kappa w/16$.

Summing over the at most $3p$ arcs of $\mathcal S$, the retained leaves have mass at most $3\kappa pw/16$. By \cref{prop:retained} with $\eta=1/200$ their mass is at least $pw/(4\kappa)-pw/50-o(pw)$, and $3\kappa/16<1/(4\kappa)-1/50$ for $\kappa\le1.05$, since $0.197<0.218$. This is a contradiction for large $w$, so \cref{thm:general} holds.
\end{proof}

\section{A priori bounds at primitive levels}\label{sec:towers}

We prove \cref{thm:bounds} and its two corollaries. At a parameter of a primitive copy the small filled Julia sets are pairwise disjoint (\cref{lem:copylevels}). So \cref{thm:main} bounds their local widths, and an annulus about the central one can be pulled back along the cycle (\cref{prop:levelbounds}); the pull-back is \cref{prop:pullback} of the next section, proved there also for nearly holomorphic maps.

\subsection{Small copies and their types}\label{ssec:disjoint}

A small copy of $M$ is the image $\tau(M)\ne M$ of the tuning map $\tau$ of a hyperbolic component of period $p>1$, the homeomorphism of $M$ onto $\tau(M)$ inverse to straightening the simple renormalization of period $p$ off the root, extended continuously at a satellite root \cite[(5.2)]{Lyu99}; its period is $p$ and its center is $\tau(0)$. Here a renormalization of $f_c$ of period $p$, with central small filled Julia set $K$, is simple if the sets $f_c^i(K)$, $0\le i<p$, are pairwise disjoint except perhaps for touching at their $\beta$-fixed points \cite[\S7.3]{McM94}; the sets are determined by $c$ and $p$ \cite[Theorem~7.1]{McM94}. We also call a small copy a \emph{type}, and a type is \emph{prime}, called maximal in \cite[\S5.1]{Lyu99}, if no small copy lies strictly between it and $M$ \cite[\S1.1]{KKL26}. Two small copies are disjoint or nested, and every small copy is $\tau_1\circ\dots\circ\tau_n(M)$ for a unique finite \emph{word} $\tau_1,\dots,\tau_n$ of tuning maps of prime types \cite[(5.1)]{Lyu99}, its \emph{letters}; a letter is called primitive or satellite as its copy is. The only center of period $2$ is $-1$, and its component is attached to the main cardioid at $-3/4$. So every primitive small copy has period $p\ge3$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:copylevels}
Let $N$ be a primitive small copy of $M$, of period $p$, and let $c\in N$. Then the last letter of $N$ is primitive, and $f_c$ has a simple renormalization of period $p$, whose small filled Julia sets are pairwise disjoint.
\end{lemma}

\begin{proof}
Let $\tau_1,\dots,\tau_n$ be the word of $N$, let $N_k=\tau_1\circ\dots\circ\tau_k(M)$, of period $p_k$, and put $N_0=M$ and $p_0=1$. The satellites of a hyperbolic component are the images of the satellites of the main cardioid under the tuning map of that component \cite[Remark~6.4, Theorem~8.2 and Appendix~B]{Mil00}, and conversely a component attached at its root to another is its satellite \cite[Lemmas~6.1--6.3]{Mil00}. The copies of the satellites of the main cardioid are the satellite prime types. Such a copy is prime, since otherwise the root of the satellite would lie in a larger small copy, off its root, and the parabolic fixed point would be a common point of two small filled Julia sets, hence repelling \cite[Theorem~7.3]{McM94}. So the main component of a copy is attached at its root to another hyperbolic component exactly when the last letter of the copy is satellite, and $\tau_n$ is primitive.

For $1\le k<n$ the parameter $c$ is not the root of $N_k$, since then $1/4$ would lie in the small copy $\tau_{k+1}\circ\dots\circ\tau_n(M)$. But $1/4$ lies in no small copy: it lies on the main cardioid and is none of the points at which the satellite copies are attached to it, so it lies in no prime copy \cite[Theorem~43.17]{LyuBook}, while every small copy lies in its first letter, a prime copy. Since $\tau_n$ is primitive, also the root of $N$ causes no exception, and $f_c$ has simple renormalizations of the periods $p_1<\dots<p_n=p$ \cite[\S\S5.1--5.2]{Lyu99}.

Put $q=p_{n-1}$, $d=p/q$ and $g=f_c^q$. Let $K_i$, $i\in\mathbb Z/p$, be the small filled Julia sets of period $p$, with $0\in K_0$ and $K_i=f_c^i(K_0)$. The set $K_0$ lies in the small filled Julia set of period $q$ that contains $0$, so each $K_i$ lies in one of the $q$ sets of period $q$, its parent, with the index read modulo $q$. The map $g$ permutes the $d$ sets in one parent, its children, cyclically, since it maps $K_i$ to $K_{i+q}$. The children of the parent that contains $0$ are the small filled Julia sets of the renormalization of period $d$ of the renormalization of period $q$. This renormalization of period $d$ has type $\tau_n(M)$. Indeed, the straightening $f_y$ of the renormalization of period $q$ has $y\in\tau_n(M)$, and the hybrid conjugacy from $f_y$ to that renormalization takes its small filled Julia sets of period $d$ onto these children~\cite[Theorem~7.1]{McM94}. As this copy is prime and not attached to the main cardioid, it is attached at its root to no hyperbolic component \cite[\S5.1]{Lyu99}, so these children are pairwise disjoint \cite[\S\S2.2.3--2.2.4]{DL26}. If two children of another parent met, they would still meet after applying the iterate of $f_c$ that maps this parent onto the one containing $0$ and distinct children onto distinct children. Now let children $A\subset K$ and $A'\subset K'$ of distinct parents meet at $x$. Two distinct small filled Julia sets of period $q$ meet at most in a repelling fixed point of $g$ \cite[Theorem~7.3]{McM94}, so $g(x)=x$. The child $g(A)$ of $K$ differs from $A$ and contains $x$, so two children of $K$ meet, a contradiction.
\end{proof}

\Cref{ssec:interior,ssec:reduction} recognize primitive copies by the following criterion.

\needspace{4\baselineskip}
\begin{lemma}\label{rem:satellite}
Let $M'$ be a small copy of $M$ of period $p$, and let $c\in M'$ have a simple renormalization of period $p$. Its small filled Julia sets are pairwise disjoint if and only if $M'$ is primitive, that is, if and only if the last letter of $M'$ is primitive.
\end{lemma}

\begin{proof}
By the first paragraph of the proof of \cref{lem:copylevels}, $M'$ is primitive exactly when its last letter $\tau_n$ is, and if it is, the small filled Julia sets are pairwise disjoint by that lemma. Let $\tau_n$ be satellite, of period $d$. If $n\ge2$, then, as in the proof of \cref{lem:copylevels}, $c$ is not the root of $\tau_1\circ\dots\circ\tau_{n-1}(M)$, since $1/4\notin\tau_n(M)$, so $f_c$ has a simple renormalization of period $p/d$ \cite[\S\S5.1--5.2]{Lyu99}; if $n=1$ this is $f_c$ itself. It is hybrid equivalent to $f_y$ with $y\in\tau_n(M)$; the hybrid conjugacy carries the small filled Julia sets of period $p$ inside its filled Julia set onto those of the renormalization of $f_y$ of period $d$ \cite[Theorem~7.1]{McM94}, and these are not pairwise disjoint, since $\tau_n(M)$ is the copy of a satellite component \cite[\S2]{Sch99}.
\end{proof}

\subsection{The bounds}\label{ssec:widthslevels}

For quadratic-like maps, and more generally for semi-quadratic-like maps, Kahn obtains a renormalization of period $p$ and definite modulus from a bound on the length of the geodesic about the central small filled Julia set in the complement of the cycle \cite[Theorem~8.11]{Kah06}. This length is $\pi$ times the width of the canonical renormalization, which \cref{thm:main} bounds in terms of the width of the map. For infinitely renormalizable quadratic polynomials, McMullen obtains at simple levels an unbranched renormalization, of large modulus when a geodesic in the complement of the postcritical set is short \cite[Theorem~10.3]{McM94}. Neither statement includes the disjointness of the sets $f^i(V')$ in \cref{prop:levelbounds} below, or the nearly holomorphic maps of \cref{prop:recover}.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:levelbounds}
For every $L>0$ there is $m(L)>0$ with the following property. Let $f\colon U'\to U$ be a quadratic-like map with connected filled Julia set, of width at most $L$, that is primitively renormalizable with period $p\ge2$, and let $K_0$ be its central small filled Julia set. Then there are disks $V'\Subset V\subset U$ such that $f^p\colon V'\to V$ is a quadratic-like map with filled Julia set $K_0$ and $\modulus(V\setminus\overline{V'})\ge m(L)$, and the sets $f^i(V')$, $1\le i<p$, lie in $U'$, are pairwise disjoint and are disjoint from $V$.
\end{proposition}

\begin{proof}
The small filled Julia sets form a primitive cycle (\cref{ssec:widths}), and $f$ is marked by its superstable model up to every time (\cref{thm:marking}) and has dilatation $1$. So \cref{prop:pullback}, with $\mathbb A=U\setminus K(f)$ and $1/\modulus(\mathbb A)=W(f)\le L$, gives disks $V'\Subset V\subset U$ with $\modulus(V\setminus\overline{V'})\ge m(L)=m_L$ such that $f^p\colon V'\to V$ is proper of degree two and the sets $f^i(V')$, $1\le i<p$, lie in $U'$, are pairwise disjoint and are disjoint from $V$. The critical point of $f$ and its orbit under $f^p$ stay in $K_0\subset V'$, so the quadratic-like map $f^p\colon V'\to V$ has connected filled Julia set. The renormalization of period $p$ is another quadratic-like restriction of $f^p$ about $K_0$. The component $E$ of the intersection of the two sources that contains $K_0$ is a disk, compactly contained in both targets, and contains the image under $f^p$ of the critical point of $f$, which lies in $K_0$. So in each source the preimage of $E$ is a disk that $f^p$ maps onto $E$ with degree two, and by properness the two are the component $E'$ of $f^{-p}(E)$ that contains the critical point of $f$, with $E'\Subset E$. The restriction $f^p\colon E'\to E$ lies inside each of the two, so all three have the same filled Julia set \cite[Theorem~5.11]{McM94}, and $f^p\colon V'\to V$ has filled Julia set $K_0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:bounds}]
Let $N$ be a primitive small copy of period $p$, let $c\in N$, and let $G_c$ be the Green function of $f_c$. The restriction $f_c\colon\{G_c<1/2\}\to\{G_c<1\}$ is quadratic-like with filled Julia set $K(f_c)$ and width $2\pi$ (\cref{ssec:psiql}). By \cref{lem:copylevels} it is primitively renormalizable with period $p$, and \cref{prop:levelbounds} with $L=2\pi$ gives the theorem with $m_*=m(2\pi)$.
\end{proof}

\subsection{The critical orbit and the Julia set}\label{ssec:julia}

Let $c\in M$ be infinitely renormalizable, with infinitely many primitive levels, and write $f=f_c$. Every cycle of $f$ is repelling, and the filled Julia set has no interior, so it is the Julia set $J$ \cite[Theorem~8.1]{McM94}. In particular $c$ is the root of no level, and for the period $p$ of each level $f$ has a simple renormalization of period $p$ (\cref{ssec:disjoint}). Let $K_p$ be its central small filled Julia set, and put $T_p=\bigcup_{0\le i<p}f^i(K_p)$. The periods of the simple renormalizations are totally ordered by division, and the sets $K_p$ and $T_p$ decrease as $p$ increases \cite[Corollaries~7.15 and~7.16]{McM94}. If $p$ is the period of a primitive level, we call $p$ primitive and fix the restriction $f^p\colon U_p'\to U_p$ of \cref{thm:bounds}. Its filled Julia set is $K_p$ (\cref{prop:levelbounds}). The critical point $0$ lies in $K_p$, and for $0<i<p$ the set $f^i(K_p)\subset f^i(U_p')$ does not meet $U_p$. So for $j\ge0$
\begin{equation}\label{eq:phase}
f^j(0)\in U_p\quad\text{only if $p$ divides $j$},
\end{equation}
and $T_p$, which contains the closure of the critical orbit, meets $U_p$ only in $K_p$.

\begin{proof}[Proof of \cref{cor:critical}]
By the last remark the renormalization $f^p\colon U_p'\to U_p$ is unbranched for every primitive $p$, in the sense of \cite[\S10.1]{McM94}. Its modulus is at least $m_*$, and there are infinitely many such $p$. By \cite[Theorems~9.4 and~10.7]{McM94} the closure $\mathcal P$ of the orbit of the critical value is a Cantor set of zero area and equals $\bigcap_pT_p$, and $f$ on $\mathcal P$ is topologically conjugate to $x\mapsto x+1$ on the inverse limit of the groups $\mathbb Z/n$ over the periods $n$ of all simple renormalizations. As these periods are totally ordered by division, the inverse limit over the infinite subset $p_1,p_2,\dots$ is the same. Since $0\in K_p$ for all $p$, the point $0$ lies in $\mathcal P$, and $\mathcal P$ is the closure of the critical orbit.
\end{proof}

We note two consequences. The set $\bigcap_pK_p$ is a nested intersection of continua, hence connected, it contains $0$, and it lies in the Cantor set $\mathcal P$. So
\begin{equation}\label{eq:shrink}
\bigcap_pK_p=\{0\}.
\end{equation}
Every orbit of $x\mapsto x+1$ on the inverse limit is recurrent, so $0$ is a limit of points $f^j(0)$, $j\ge1$. Hence no disk $\Delta$ about $0$ lies in $U_p$ for infinitely many primitive $p$: choose $j\ge1$ with $f^j(0)\in\Delta$, and by~\eqref{eq:phase} each such $p$ divides $j$.

Let $R$ be the set of points $x\in J$ all of whose limit points under iteration lie in $\mathcal P$. Let $x\in R$. Then the orbit of $x$ meets every $K_p$. It is enough to see this for primitive $p$, since the $K_p$ decrease. The sets $f^i(K_p)$, $0\le i<p$, are compact and pairwise disjoint, $f$ maps each into the next, and the distance from $f^n(x)$ to their union $T_p$ tends to $0$. So for large $n$ the index $i$ of the set closest to $f^n(x)$ increases by $1$ modulo $p$ at each step, and there is $n$ such that $f^{n+kp}(x)\in U_p'$ for all $k\ge0$. Then $f^n(x)\in K_p$. Let $t_p(x)$ be the least $t\ge0$ with $f^t(x)\in K_p$, and let $L_p(x)$ be the component of $f^{-t}(K_p)$ that contains $x$, for $t=t_p(x)$. In Lyubich's terms the periods of the levels are the renormalization periods of $f$ greater than $1$ \cite[Corollary~28.29, Theorem~31.22 and Proposition~43.10]{LyuBook}, $\mathcal P=\bigcap_pT_p$ is the postcritical impression \cite[(28.8)]{LyuBook}, and $R$ is its realm of attraction. So by \cite[Proposition~45.19]{LyuBook}, $J$ is locally connected if for every $x\in R$ the diameter of $L_p(x)$ tends to $0$ as $p$ runs through the periods of the levels.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:landing}
Let $x\in R$, let $p$ be primitive, and put $t=t_p(x)$. Let $B$ be the component of $f^{-t}(U_p)$ that contains $x$. Then $f^t$ maps $B$ conformally onto $U_p$, and $\operatorname{diam}L_p(x)\le2e^{2\pi/m_*}\operatorname{dist}(x,\partial B)$.
\end{lemma}

\begin{proof}
For $0\le k\le t$ let $B_k$ be the component of $f^{-k}(U_p)$ that contains $f^{t-k}(x)$. Then $B_0=U_p$ and $B_t=B$, each $B_k$ is simply connected by the maximum principle, and $f\colon B_k\to B_{k-1}$ is proper. If $0\notin B_k$, this map is an unbranched covering of a disk, hence injective. So we have to show that $0\notin B_k$ for $1\le k\le t$.

Suppose that $0\in B_k$. Then $f^k(0)\in U_p$, so $k=bp$ with $b\ge1$, by~\eqref{eq:phase}. Since $f^p\colon U_p'\to U_p$ is proper, $U_p'$ is open and closed in $f^{-p}(U_p)$. Hence a connected set that meets $K_p$ and is mapped into $U_p$ by $f^p$ lies in $U_p'$. We apply this to $f^{ip}(B_k)$ for $i=b-1,\dots,0$ in turn. This set contains $f^{ip}(0)\in K_p$, and $f^p$ maps it onto $f^{(i+1)p}(B_k)$, which is $U_p$ for $i=b-1$ and lies in $U_p'\subset U_p$ for smaller $i$, by the step before. So the points $f^{ip}(y)$, $0\le i<b$, lie in $U_p'$ for $y=f^{t-k}(x)\in B_k$. Since $f^{bp}(y)=f^t(x)\in K_p$, we get $y\in K_p$. This contradicts the choice of $t$, as $t-k<t$.

So $f^t\colon B\to U_p$ is conformal. It maps $L_p(x)$, which is connected and therefore contained in $B$, onto $K_p$. The ring $U_p\setminus K_p$ contains $U_p\setminus\overline{U_p'}$, and this annulus separates $K_p$ from $\partial U_p$. So $\modulus(B\setminus L_p(x))=\modulus(U_p\setminus K_p)\ge m_*$, and \cref{lem:circle} gives the second claim, since $x\in L_p(x)$.
\end{proof}

\begin{proof}[Proof of \cref{cor:julia}]
Let $x\in R$. We first let $p$ run through the primitive periods, and show that $\operatorname{diam}L_p(x)\to0$. Otherwise, by \cref{lem:landing}, there is a disk $\Delta$ about $x$ with $f^{t_p(x)}(\Delta)\subset U_p$ for infinitely many primitive $p$. If the times $t_p(x)$ are unbounded along these $p$, take a sequence of them that tends to infinity. Since $p\ge3$, the set $U_p$ contains neither $f(0)$ nor $f^2(0)$, by~\eqref{eq:phase}. So the iterates $f^{t_p(x)}$ omit these two values on $\Delta$; they are distinct, since the critical orbit is infinite. By Montel's theorem a subsequence converges locally uniformly on $\Delta$ as maps to the sphere. The limit is $\infty$ at all points of $\Delta\setminus J$, which are dense in $\Delta$, and finite at $x$, a contradiction. So the times are bounded, and one time $t$ occurs for infinitely many of these $p$. Then $f^t(x)=0$ by~\eqref{eq:shrink}, and the open set $f^t(\Delta)$ contains a disk about $0$ that lies in $U_p$ for infinitely many primitive $p$. This was excluded above.

It remains to show that $L_b(x)\subset L_a(x)$ if $a<b$ are the periods of two levels, primitive or satellite. Put $s=t_a(x)$ and $t=t_b(x)$. Then $s\le t$, since $K_b\subset K_a$. If $t-s$ were not a multiple of $a$, the point $f^t(x)$ would lie in $K_a$ and in another small filled Julia set $f^i(K_a)$, so it would be periodic \cite[Theorem~7.3]{McM94}, and its cycle, made of limit points of the orbit of $x\in R$, would lie in $\mathcal P$. But $\mathcal P$ contains no periodic point \cite[Theorem~8.1]{McM94}. So $t-s=ha$ with $h\ge0$. The set $K_a$ is open and closed in $f^{-a}(K_a)$, since $K_a=U'\cap f^{-a}(K_a)$ for a quadratic-like restriction $f^a\colon U'\to U$ with filled Julia set $K_a$. Hence a connected set that meets $K_a$ and is mapped into $K_a$ by $f^a$ lies in $K_a$. We apply this to the sets $f^{s+ia}(L_b(x))$ for $i=h-1,\dots,0$ in turn. Each contains $f^{s+ia}(x)\in K_a$, and $f^{s+ha}(L_b(x))\subset K_b\subset K_a$. So $f^s(L_b(x))\subset K_a$, and $L_b(x)\subset L_a(x)$. As there are infinitely many primitive levels, $\operatorname{diam}L_p(x)\to0$ along all levels, for every $x\in R$. By \cite[Proposition~45.19]{LyuBook}, $J$ is locally connected.
\end{proof}

\section{Recovering a restriction for the polynomial}\label{sec:return}

Let $F$ be the polynomial $f_c$ composed with a diffeomorphism supported very near a central small set $K_0$, and suppose that $F$ has a primitive cycle, is marked and has nearly holomorphic iterates up to time $8p$. We show that $f_c^p$ itself then has a restriction $V'\to V$ of degree two and definite modulus about $K_0$ (\cref{prop:recover}). This is applied to the maps of \cref{sec:parabolic}, and to $f_c$ itself for $c$ in a primitive copy. We pull back a disk $V$ cut at a fixed height in the annular cover at $K_0$. This puts the support of the change in $V'$, bounds the size of $V$ in terms of $K_0$, for compactness after rescaling, and keeps the images $f_c^i(V')$ disjoint, as the conditions in \cref{sec:charts} require.

We write $\mathbb D_r=\{|z|<r\}$ and $f_c(z)=z^2+c$. In this section we consider planar pairs $F\colon F^{-1}(\mathbb D_8)\to\mathbb D_8$ of the form $F=f_c\circ\varphi$, where $|c|<4$ and $\varphi$ is a diffeomorphism of $\mathbb C$ fixing $0$, holomorphic near $0$, such that
\begin{enumerate}
\item\label{it:R1} $F^{-1}(\mathbb D_8)\Subset\mathbb D_8$, and $F$ has a primitive cycle $\mathcal K=K_0\cup\dots\cup K_{p-1}\subset\mathbb D_5$ with $0\in K_0$, and $F$ is holomorphic near the whole cycle;
\item\label{it:R2} $F$ is marked by some $P$ up to time $8p$, and its dilatation up to time $8p$ is $\kappa$;
\item\label{it:R3} every point of the support of $\varphi$ lies within distance $\varepsilon\operatorname{diam}K_0$ of $K_0$.
\end{enumerate}

\begin{proposition}\label{prop:recover}
There are absolute $\kappa_*>1$, $m_0,b>0$ and $D_*>0$ with the following property. Let $F=f_c\circ\varphi$ satisfy \cref{it:R1,it:R2,it:R3} with $p\ge2$, $\kappa\le\kappa_*$ and $\varepsilon<b$. Then there are disks $V'\Subset V\subset\mathbb D_8$ such that $f_c^p\colon V'\to V$ is proper of degree two,
\[
\modulus(V\setminus\overline{V'})\ge m_0,\qquad
\operatorname{diam}V\le D_*\operatorname{diam}K_0,
\]
and $V'$ contains the closed $b\operatorname{diam}K_0$-neighborhood of $K_0$. The sets $f_c^i(V')$, $1\le i<p$, are pairwise disjoint, disjoint from $V$, and contained in $\mathbb D_8$.
\end{proposition}

\subsection{Two estimates for cylinders}\label{ssec:cylinders}

In annular covers the pullback of \cref{lem:pull} is a nearly conformal homeomorphism followed by a holomorphic map. We estimate its effect on heights. For $h>0$ let $\mathbb A_h=(\mathbb R/\mathbb Z)\times(0,h)$, a cylinder of modulus $h$, and call its second coordinate $t$ the height. Fix $\nu>0$ and $k\in\{1,2\}$. We consider maps $J\circ\chi\colon \mathbb A_{h/k}\to \mathbb A_{h'}$ with $h\ge \nu$, where $\chi\colon \mathbb A_{h/k}\to \mathbb A_m$ is a $\kappa$-quasiconformal homeomorphism that preserves the two ends, and $J\colon \mathbb A_m\to \mathbb A_{h'}$ is holomorphic, of degree one on fundamental groups, and maps a neighborhood of the lower end homeomorphically onto a neighborhood of the lower end. We use $k=1$ to separate the intermediate images and $k=2$ to put the source inside the target.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:cylinders}
Consider sequences of such maps with $\kappa\to1$.
\begin{enumerate}
\item\label{it:cyl1} If $k=1$, then for every sufficiently small $s>0$, depending only on $\nu$, the circle $\{t=s\}$ is eventually mapped into $\{t<\nu/3\}$.
\item\label{it:cyl2} If $k=2$ and $h'=h$, then for every $s\in(0,\nu/4)$ there is $\delta=\delta(\nu,s)>0$ such that the circle $\{t=s/2\}$ is eventually mapped into $\{t\le s-\delta\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Lift $\chi$ to a map of strips that commutes with $z\mapsto z+1$, normalize it by a real translation so that it fixes $0$, and extend it by successive reflections in the boundary lines, using the boundary extension of quasiconformal maps of disks. The result is a $\kappa$-quasiconformal map of the plane that commutes with $z\mapsto z+1$, so it fixes $0$ and $1$. By compactness of normalized quasiconformal maps of bounded dilatation \cite[Theorem~10.2]{Lyu99}, any limit of these maps as $\kappa\to1$ is $\kappa_0$-quasiconformal for every $\kappa_0>1$, hence $1$-quasiconformal and so conformal by Weyl's lemma; so they tend to the identity, locally uniformly. Hence $\chi$ changes the height by $o(1)$, uniformly on the circles of $\mathbb A_{h/k}$ whose height lies in a fixed compact interval of $(0,\infty)$. Also $m/(h/k)\in[1/\kappa,\kappa]$, since $\chi$ changes moduli by at most the factor $\kappa$.

Let $v=\operatorname{Im}J$, a positive harmonic function on $\mathbb A_m$ that tends to $0$ at the lower end. A lift of $J$ to strips has the form $z+\sum_nb_ne^{2\pi inz}$, since $J$ has degree one, so the mean of $v$ on the circle of height $t$ is $t+\operatorname{Im}b_0$. Letting $t\to0$ we get $\operatorname{Im}b_0=0$, so this mean is $t$.

For \cref{it:cyl1}, eventually $m\ge3\nu/4$, since $h\ge\nu$. On the circle $t=\nu/2$ the function $v$ has mean $\nu/2$, so $v\le C(\nu)$ there by Harnack's inequality in the fixed cylinder $0<t<3\nu/4$. By the maximum principle $v$ is at most the linear function $2C(\nu)t/\nu$ for $0<t<\nu/2$. Take $s<\nu/4$ with $2C(\nu)\,2s/\nu<\nu/3$. Eventually $\chi$ maps the circle $t=s$ below height $2s$, where $v<\nu/3$.

For \cref{it:cyl2}, $v<h$, and comparison with the linear function that has the boundary values $0$ and $h$ gives $v\le ht/m$. The nonnegative harmonic function $ht/m-v$ has mean $(h/m-1)t$ on the circle of height $t$, with $h/m\to2$. By Harnack's inequality in the fixed cylinder $0<t<\nu/3$, it is eventually bounded below on $s/3\le t\le2s/3$ by a positive constant that depends only on $\nu$ and $s$. Take $\delta$ less than half this lower bound. The map $\chi$ takes the circle $t=s/2$ to height $s/2+o(1)$, where $ht/m=s+o(1)$. On its image $v\le s-2\delta+o(1)$, which is eventually at most $s-\delta$.
\end{proof}

\begin{remark*}
The gain in \cref{it:cyl2} needs the full return. For $k=1$ the identity of a cylinder is allowed, and it leaves the circle at height $s$ where it is. For the full return the pullback starts at height $s/2$, and in the conformal case the mean image height is still $s/2$; Harnack's inequality turns this deficit in the mean into a uniform deficit all around the circle.
\end{remark*}

\subsection{Funnels}\label{ssec:funnels}

The disks pulled back in \cref{lem:pull} are bounded by circles of constant height in annular covers. Let $F\colon U'\to U$ be a planar pair, or a quadratic-like map with connected filled Julia set, with a primitive cycle $\mathcal K=K_0\cup\dots\cup K_{p-1}$, and put $S=U\setminus\mathcal K$. Let $w_i$ be the local width of $K_i$, let $h_i=1/w_i$, and let $\gamma_i$ be the geodesic of $S$ around $K_i$. The annular cover of $S$ at the end $K_i$ is the cylinder $\mathbb A_{h_i}$, with $K_i$ at its lower end, and $\gamma_i$ lifts to its core.

The component $S_i$ of $S\setminus\gamma_i$ that faces $K_i$ is an annulus whose fundamental group is generated by $\gamma_i$. So it lifts one-to-one to the annular cover, together with a collar of $\gamma_i$, and the only frontier of the lift is the core. Hence $S_i$ is isometric to the lower half of $\mathbb A_{h_i}$, and we call it the \emph{funnel} of $K_i$. The funnels are pairwise disjoint, since the $\gamma_i$ are disjoint and $S_i$ meets no end of $S$ other than $K_i$. For $0<t<h_i/2$ let $V_i(t)$ be the disk bounded by the circle of height $t$ in the funnel of $K_i$, which contains $K_i$. Then $\modulus(V_i(t)\setminus K_i)=t$, and $V_i(t)\cap V_j(t')=\emptyset$ for $i\ne j$, whatever $t$ and $t'$.

The following bound is used only in the supplement.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:hbound}
There is an absolute $\nu>0$ such that every pair $F$ satisfying \cref{it:R1,it:R2} with $\kappa\le1.05$ has $h_i\ge\nu$ for every $i$.
\end{lemma}

\begin{proof}
The pair $F$ is holomorphic near its cycle. The annulus $\mathbb A=\mathbb D_8\setminus\overline{\mathbb D}_5$ separates $\mathcal K$ from the boundary and has $1/\modulus(\mathbb A)=2\pi/\log(8/5)$. By \cref{thm:general} and $p\ge2$,
\[
w\le\frac{1+2\pi/(p\log(8/5))}{c_0}\le w_*:=\frac{1+\pi/\log(8/5)}{c_0}.
\]
By \cref{lem:localwidths}, $w_i\le\kappa w\le2w_*$ for every $i$, and we take $\nu=1/(2w_*)$.
\end{proof}

\begin{lemma}\label{lem:pull}
For every $\nu>0$ there are $s\in(0,\nu/4)$, $\delta>0$ and $\kappa_\nu>1$ with the following property. Let $F\colon U'\to U$ be a planar pair, or a quadratic-like map with connected filled Julia set, with a primitive cycle $\mathcal K$ and heights $h_i$ as above, of dilatation $\kappa\le\kappa_\nu$ up to time $p$, with $h_i\ge \nu$ for every $i$, and put $V=V_0(s)$. Then the component $V'$ of $F^{-p}(V)$ that contains $K_0$ is a Jordan domain with $\overline{V'}\subset V_0(s-\delta/2)$, so that $\modulus(V\setminus\overline{V'})\ge\delta/2$; the map $F^p\colon V'\to V$ is proper of degree two; $\modulus(V'\setminus K_0)\ge s/(2\kappa)$; and the sets $F^i(V')$, $1\le i<p$, lie in the pairwise disjoint disks $V_i(\nu/3)$, which miss $V$.
\end{lemma}

\begin{proof}
Take $s<\nu/4$ so small that \cref{lem:cylinders}\cref{it:cyl1} applies, and $\delta=\delta(\nu,s)$ as in \cref{lem:cylinders}\cref{it:cyl2}. For some $\kappa_\nu>1$ both conclusions hold for all maps $J\circ\chi$ of \cref{ssec:cylinders} with $\kappa\le\kappa_\nu$, since otherwise a sequence of such maps with $\kappa\to1$ would violate one of them.

For $1\le j\le p$ consider $F^{j}\colon F^{-j}(U)\to U$, holomorphic for the structure $\sigma_{j}$ pulled back by $F^{j}$. It maps the component $K_{p-j}$ of $F^{-j}(\mathcal K)$, indices modulo $p$, onto $K_0$ with degree $k=1$ for $j<p$ and $k=2$ for $j=p$, since only the last pullback has the critical value in its target. So for $\sigma_j$ the annular cover of $F^{-j}(U)\setminus F^{-j}(\mathcal K)$ at the end $K_{p-j}$ covers the annular cover $\mathbb A_{h_0}$ of $S$ at $K_0$ with degree $k$, and it is $\mathbb A_{h_0/k}$. For $0<t<h_0/2$ let $W_t$ be the component of $F^{-j}(V_0(t))$ that contains $K_{p-j}$. As $t\to0$, the closures of the $W_t$ decrease to a continuum in $F^{-j}(K_0)$ that contains $K_{p-j}$, hence to $K_{p-j}$. The critical values of $F^j$ lie in $\mathcal K$ (\cref{lem:iterates}), so none lies in $V_0(t)\setminus K_0$. For small $t$ the set $W_t$ meets no other component of $F^{-j}(\mathcal K)$, so $W_t\setminus K_{p-j}$ is a connected covering of the annulus $V_0(t)\setminus K_0$, hence an annulus, and its degree is $k$. As $t$ increases, this covering extends over the larger annuli and gains nothing but a collar at its outer end. So for every $t<h_0/2$ the component $W_t$ is $K_{p-j}$ with a single annulus around it, which corresponds to the part of $\mathbb A_{h_0/k}$ below height $t/k$. In particular, the component $W_s$ of $F^{-j}(V)$ is a Jordan domain.

We compare this with the annular cover $\mathbb A_{h_{p-j}}$ of $S$ at $K_{p-j}$. For the usual structure the former cover is a cylinder $\mathbb A_m$, and the identity is a $\kappa$-quasiconformal homeomorphism $\chi\colon\mathbb A_{h_0/k}\to\mathbb A_m$. Since $F^{-j}(\mathcal K)$ contains $\mathcal K$, the surface $F^{-j}(U)\setminus F^{-j}(\mathcal K)$ is contained in $S$, and the inclusion lifts to a holomorphic map $J\colon\mathbb A_m\to\mathbb A_{h_{p-j}}$, of degree one on fundamental groups. Near the lower end $J$ is one-to-one, since collars of the lower ends of both covers project homeomorphically onto a common collar of $K_{p-j}$ in the plane. So the choice of $\kappa_\nu$ applies to $J\circ\chi$, with $h=h_0$ and $h'=h_{p-j}$.

For $j<p$ this puts the boundary of the component of $F^{-j}(V)$ that contains $K_{p-j}$ below height $\nu/3$ in the funnel of $K_{p-j}$, so the component lies in $V_{p-j}(\nu/3)$, by the Jordan curve theorem. For $j=p$ it puts the boundary of $V'$ at height at most $s-\delta$ in the funnel of $K_0$, so $\overline{V'}\subset V_0(s-\delta/2)$. The set $F^{i}(V')$, $1\le i<p$, is the component found for $j=p-i$, so it lies in $V_i(\nu/3)$. These disks are pairwise disjoint and miss $V=V_0(s)$, since each lies in its own set $K_i$ with its funnel, and the funnels are pairwise disjoint. Since $F^p(V')=V$ and the steps after the first are one-to-one, $F^p\colon V'\to V$ is proper of degree two. The annulus $V'\setminus K_0$ covers $V\setminus K_0$ twice, so its modulus is $s/2$ for $\sigma_p$ and at least $s/(2\kappa)$ for the usual structure.
\end{proof}

\subsection{The circle estimate}

\begin{lemma}\label{lem:circle}
Let $V\subset\mathbb C$ be a bounded simply connected domain and $K\subset V$ a full continuum with $\modulus(V\setminus K)\ge m>0$. Then $\operatorname{dist}(K,\mathbb C\setminus V)\ge\frac12e^{-2\pi/m}\operatorname{diam}K$.
\end{lemma}

This is a form of Teichm\"uller's module theorem \cite[proof of Theorem~2.1]{McM94}, with an explicit constant.

\begin{proof}
Let $x\in K$ and $y\notin V$ with $|x-y|=d=\operatorname{dist}(K,\mathbb C\setminus V)$, and put $R=\frac12\operatorname{diam}K$; we may assume $d<R$. Let $\gamma$ be a closed curve in $V\setminus K$ separating $K$ from $\mathbb C\setminus V$. The trace of $\gamma$ is connected, so the bounded components of its complement are simply connected. The set $K$ lies in one of them, and $y$ does not lie in the same one. For $d<t<R$ the circle $|z-x|=t$ meets $K$, which is connected and contains $x$ and a point at distance at least $R$ from $x$. If it missed $\gamma$, it would lie in the same component as $K$, and so would the disk it bounds, which contains $y$. So $\gamma$ meets every such circle, and the metric $|dz|/|z-x|$ on $\{d<|z-x|<R\}$, of area $2\pi\log(R/d)$, gives $\gamma$ length at least $\log(R/d)$. The extremal length of these curves is $1/\modulus(V\setminus K)\le1/m$, so $\log(R/d)\le2\pi/m$.
\end{proof}

\subsection{Pulling back under a width bound}\label{ssec:pullbackprop}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:pullback}
For every $L>0$ there are $\kappa_L>1$ and $m_L,b_L,D_L>0$ with the following property. Let $F\colon U'\to U$ be a quadratic-like map with connected filled Julia set, or a planar pair, with a primitive cycle $\mathcal K=K_0\cup\dots\cup K_{p-1}$ of period $p\ge2$, holomorphic near $\mathcal K$, marked by some $P$ up to time $8p$ and of dilatation at most $\kappa_L$ up to time $8p$. Suppose that an annulus $\mathbb A\subset U\setminus\mathcal K$ separating $\mathcal K$ from $\partial U$ has $1/\modulus(\mathbb A)\le L$. Then there are disks $V'\Subset V\subset U$ such that $F^p\colon V'\to V$ is proper of degree two, $\modulus(V\setminus\overline{V'})\ge m_L$, $V'$ contains the closed $b_L\operatorname{diam}K_0$-neighborhood of $K_0$, $\operatorname{diam}V\le D_L\operatorname{diam}K_0$, and the sets $F^i(V')$, $1\le i<p$, lie in $U'$, are pairwise disjoint and are disjoint from $V$.
\end{proposition}

\begin{proof}
By \cref{thm:general}, $c_0pw-p\le L$, so $w\le(1+L/2)/c_0$, and by \cref{lem:localwidths} with $\kappa\le1.05$ every height satisfies $h_i\ge\nu_L:=c_0/(1.05(1+L/2))$. Take $s,\delta,\kappa_\nu$ from \cref{lem:pull} for $\nu=\nu_L$, and put $\kappa_L=\min(\kappa_\nu,1.05)$, $m_L=\delta/2$, $b_L=\frac12e^{-8\pi/s}$ and $D_L=2e^{4\pi s+2\pi/s}$. \Cref{lem:pull} gives $V'\Subset V=V_0(s)$; the sets $F^i(V')$, $1\le i<p$, lie in $F^{-1}(U)=U'$, since $F^{p-i}$ maps them into $V\subset U$. As $\modulus(V'\setminus K_0)\ge s/(2\kappa)$, \cref{lem:circle} puts the exterior of $V'$ at distance at least $\frac12e^{-4\pi\kappa/s}\operatorname{diam}K_0>b_L\operatorname{diam}K_0$ from $K_0$. Fix $x_0\in K_0$ and let $d$ be the distance from $x_0$ to $\partial V_0(2s)$, defined since $2s<\nu/2$. Comparing $V_0(2s)\setminus K_0$, of modulus $2s$, with the round annulus $\{\operatorname{diam}K_0<|z-x_0|<d\}$ when $d>\operatorname{diam}K_0$ gives $d\le e^{4\pi s}\operatorname{diam}K_0$, the bound being immediate otherwise; and $V_0(2s)\setminus\overline V$ has modulus $s$, so $d\ge\frac12e^{-2\pi/s}\operatorname{diam}V$ by \cref{lem:circle}.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{prop:recover}}{Proposition 6.1}}

The annulus $\mathbb A=\mathbb D_8\setminus\overline{\mathbb D}_5$ separates $\mathcal K$ from $\partial\mathbb D_8$ and has $1/\modulus(\mathbb A)=L_0:=2\pi/\log(8/5)$. Put $\kappa_*=\kappa_{L_0}$, $m_0=m_{L_0}$, $b=b_{L_0}$ and $D_*=D_{L_0}$. Then \cref{prop:pullback} with $L=L_0$ gives $V'\Subset V\subset\mathbb D_8$ for $F$, with the required modulus and diameter, such that $V'$ contains the closed $b\operatorname{diam}K_0$-neighborhood of $K_0$ and the sets $F^i(V')$, $1\le i<p$, are pairwise disjoint, disjoint from $V$ and contained in $F^{-1}(\mathbb D_8)\subset\mathbb D_8$. These disks also serve for $f_c$. By \cref{it:R3} and $\varepsilon<b$, $V'$ contains the support of $\varphi$, and hence $\varphi(V')=V'$. The sets $F^i(V')$, $1\le i<p$, miss $V$ and with it the support of $\varphi$. Hence $F^i=f_c^i\circ\varphi$ on $V'$, and $f_c^i(V')=F^i(V')$, for $1\le i\le p$. \qed

\section{Replacing the return by a given germ}\label{sec:parabolic}

Let the returns of $f_c$ along a sequence of parameters, in the coordinate $\zeta=z/z_p$, which puts $z_p$ at $1$, converge to a germ $g$ with connected filled Julia set $K(g)$; their own filled Julia sets need not be connected. In \cref{prop:replace} we compose $f_c$ with a diffeomorphism close to the identity, so that this return becomes equal to $g$ near $K(g)$, and we show that the changed maps satisfy the hypotheses of \cref{prop:recover}. This is used in \cref{prop:interior}. A path from $0$ to $f_c^p(0)$ supplies the marking of the changed map (\cref{lem:replacementmarking}), and its component in the space of path classes also identifies the copy at a zero in \cref{lem:zeros}.

Throughout this section $p\ge3$, as for every primitive small copy by \cref{ssec:disjoint}, ${z_i=z_i(c)=f_c^i(0)}$, and $N$ is a primitive small copy of period $p$ with tuning map $\tau$ and center $a=\tau(0)$. For $c\in N$ let $K_0(c)$ be the small filled Julia set of period $p$ of $f_c$ that contains $0$. The sets $f_c^i(K_0(c))$, $0\le i<p$, are pairwise disjoint (\cref{lem:copylevels}).

\subsection{Path classes}\label{ssec:classes}

Let $X_p$ be the set of parameters $c$ for which $z_0,\dots,z_{p-1}$ are pairwise distinct and $z_p\ne z_i$ for $1\le i<p$. Its complement is finite, contains $0$ and $-1$, and the centers of exact period $p$ lie in $X_p$. For $c\in X_p$ put $Y_c=\mathbb C\setminus\{z_1,\dots,z_{p-1}\}$, which contains $0$ and $z_p$, and consider the \emph{path classes}, the homotopy classes with fixed endpoints of paths in $Y_c$ from $0$ to $z_p$. Moving the punctures by homeomorphisms supported in small disjoint disks, and appending a short path to the moving endpoint $z_p$, identifies these path classes for nearby parameters, also through $z_p=0$, since $0$ is not a puncture. So the pairs $(c,[\gamma])$ form a covering space $\mathcal C_p$ of $X_p$, in which a path is a motion of the parameter with a path class transported along it.

A path in $\mathcal C_p$ is represented by a path $c_s$ in $X_p$ and paths $\gamma_s$ in $Y_{c_s}$ from $0$ to $z_p(c_s)$, continuous in $s$. Representatives over short parameter intervals are joined by holding the parameter fixed while a homotopy runs, and in the same way $\gamma_s$ can be prescribed, within its path class, at either or both ends. At a center $c$ of period $p$ we have $z_p=0$, and the path class of the constant path is the \emph{constant path class} at $c$. The component of $\mathcal C_p$ that contains it will single out the copy with center $c$ (\cref{lem:sheet,lem:copylift}).

\needspace{4\baselineskip}
\begin{lemma}\label{lem:sheet}
The component of $\mathcal C_p$ that contains the constant path class at a center $a$ contains no constant path class at any other parameter.
\end{lemma}

We prove \cref{lem:sheet} at the end of \cref{ssec:replacementmarking}, from the uniqueness in Thurston's characterization of rational maps \cite[Theorem~1]{DH93}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:copylift}
$N\subset X_p$, and there is a continuous map $c\mapsto(c,\ell(c))$ from $N$ to the component of $\mathcal C_p$ that contains the constant path class at $a$, where $\ell(c)$ is the path class of every path from $0$ to $z_p$ in a sufficiently small disk about $K_0(c)$.
\end{lemma}

\begin{proof}
For $c\in N$ the disjoint sets $f_c^i(K_0(c))$, $0\le i<p$, contain the respective $z_i$, and $z_p\in K_0(c)$, so $c\in X_p$. The full continuum $K_0(c)$ has arbitrarily small disk neighborhoods. Those that miss $z_1,\dots,z_{p-1}$ all give the same path class $\ell(c)$, since any two of them contain a common smaller one. The $p$ small filled Julia sets lie in distinct faces of a ray graph, a union of finitely many periodic and preperiodic external rays with their landing points, cut off by the equipotential $\{G_c=1\}$; it is the graph of a Yoccoz puzzle, and the faces have Jordan boundaries that vary continuously, locally on $N$ (\cref{lem:faces}). The face that contains $K_0(c)$ misses $z_1,\dots,z_{p-1}$, and paths in it from $0$ to $z_p$ have the path class $\ell(c)$. For nearby parameters of $N$ the corresponding face still contains such a path, with a short segment appended to the moving endpoint, so $\ell$ is continuous. At $a$ we have $z_p=0$, so $\ell(a)$ is the constant path class, and $N$ is connected.
\end{proof}

\subsection{The changed map}\label{ssec:replacement}

We now change $f_c$ inside the source of a return, so that in the coordinate $\zeta=z/z_p$ the return equals a given germ $g$ near $K(g)$. \emph{Admissible disks} for $c\in X_p$ are disks $E\Subset V\subset\mathbb D_8$ such that $f_c^p\colon E\to V$ is proper of degree two, $0$ and $z_p$ lie in $E$, and the open sets $f_c^i(E)$, $1\le i<p$, are pairwise disjoint, disjoint from $V$ and contained in $\mathbb D_8$. The return need not have connected filled Julia set. The disk $V$ misses $z_1,\dots,z_{p-1}$, so paths in $V$ from $0$ to $z_p$ have a single path class, the path class of $V$. We tie $c$ to $N$ by asking that the path class of $V$ lie in the component of $\mathcal C_p$ containing the constant path class at $a$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:replace}
Let $N_j$ be primitive copies of periods $p_j$ with centers $a_j$, and let ${c_j\in X_{p_j}}$ with $|c_j|<4$ have admissible disks $E_j\Subset V_j$ whose path classes lie in the component of $\mathcal C_{p_j}$ containing the constant path class at $a_j$. Suppose that $z_{p_j}(c_j)\ne0$ and that the maps ${G_j(\zeta)=f_{c_j}^{p_j}(z_{p_j}\zeta)/z_{p_j}}$, with $z_{p_j}=z_{p_j}(c_j)$, converge uniformly on a neighborhood $\mathcal N$ of $K(g)$ to $g$, where $g$ has a quadratic-like restriction with connected filled Julia set $K(g)$, $g(0)=1$, and $z_{p_j}\mathcal N\subset E_j$. Then $0\in K(g)$, and for large $j$, with $c=c_j$, $p=p_j$ and $K_0=z_pK(g)$, which contains $0$ and $z_p$, there is an odd orientation preserving diffeomorphism $\varphi_j$ of $\mathbb C$, holomorphic near $0$ and equal to the identity off a compact subset of $E_j$, with the following properties.
\begin{enumerate}
\item The map $F=f_c\circ\varphi_j$ satisfies $F^p(z)=z_p\,g(z/z_p)$ near $K_0$. The planar pair $F\colon F^{-1}(\mathbb D_8)\to\mathbb D_8$ satisfies conditions \cref{it:R1,it:R2,it:R3} of \cref{sec:return} with this $K_0$ and with $\varepsilon=b/2$; it is marked by $f_{a_j}$ up to every time, and its dilatation up to time $8p$ tends to $1$ as $j\to\infty$.
\item For large $j$, \cref{prop:recover} applies to $F$. The disks $V'\Subset V$ that it gives are admissible disks for $c$, and the path class of $V$ is the path class of $V_j$, so it lies in the component of $\mathcal C_p$ containing the constant path class at $a_j$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Symmetry.} The maps $G_j$ are even. The disk $E_j$ is symmetric, being the component through $0$ of the preimage of $V_j$ under the even map $f_c^p$, so we may take $\mathcal N$ symmetric and $g$ even on it, replacing $\mathcal N$ by $\mathcal N\cup(-\mathcal N)$ and extending $g$ evenly. As $f_c^p\colon E_j\to V_j$ has degree two, $0$ is the only critical point of $G_j$ on $E_j/z_p\supset\mathcal N$. The critical point of the quadratic-like restriction of $g$ lies in $K(g)$, and by Hurwitz's theorem applied to $G_j'\to g'$ it is $0$; so $0\in K(g)$. Take a quadratic-like source of $g$ inside $\mathcal N$, by pulling back. The deck involution of $g$ on it is the negation near $0$, as $g$ is even with a simple critical point at $0$, and hence everywhere. So the source and $K(g)$ are symmetric, and $g$ identifies exactly the opposite points.

\emph{The diffeomorphism.} We first find an odd map $\hat\varphi_j$ near $K(g)$ with $G_j\circ\hat\varphi_j=g$. Write $G_j(\zeta)=\Phi_j(\zeta^2)$ and $g(\zeta)=\Phi(\zeta^2)$. Then $\Phi$ is univalent on a neighborhood of ${K(g)^2=\{\zeta^2:\zeta\in K(g)\}}$, and $\Phi_j$ on $\{\zeta^2:\zeta\in E_j/z_p\}$, since $G_j$ is even and of degree two there. As $\Phi_j\to\Phi$ uniformly, Rouché's theorem on the boundary of an intermediate Jordan disk defines $\Phi_j^{-1}\circ\Phi$ for large $j$ on a fixed smaller neighborhood of $K(g)^2$. It tends uniformly to the identity and fixes $0$, since $\Phi_j(0)=1=\Phi(0)$, so it has the form $s\mapsto s\,u_j(s)$ with $u_j\to1$ uniformly, and $\hat\varphi_j(\zeta)=\zeta\,u_j(\zeta^2)^{1/2}$, with the principal root, is odd and holomorphic, with $G_j\circ\hat\varphi_j=g$, on a fixed symmetric neighborhood $\mathcal N_1$ of $K(g)$, and tends to $\mathrm{id}$ in $C^1$.

We extend it to the plane within the support that condition \cref{it:R3} of \cref{sec:return} allows. With $b$ as in \cref{prop:recover}, fix a smooth even function $\eta$ with values in $[0,1]$, equal to $1$ near $K(g)$, supported compactly in $\mathcal N_1$ within distance $\frac b2\operatorname{diam}K(g)$ of $K(g)$. Then $\check\varphi_j=\mathrm{id}+\eta(\hat\varphi_j-\mathrm{id})$ tends to the identity in $C^1$ on $\mathbb C$. For large $j$, $|D\check\varphi_j-\mathrm{id}|<1/2$, so $\check\varphi_j$ is a diffeomorphism of $\mathbb C$, odd, with dilatation tending to $1$. Put $\varphi_j(z)=z_p\check\varphi_j(z/z_p)$ and $F=f_c\circ\varphi_j$.

\emph{The cycle of $F$.} The support of $\varphi_j$ is a compact subset of $E_j$, and its points lie within $\frac b2\operatorname{diam}K_0$ of $K_0$, since $\operatorname{diam}K_0=|z_p|\operatorname{diam}K(g)$ and $K(g)$ is non-degenerate. For $z\in E_j$ and $1\le i<p$ the points $F^i(z)=f_c^i(\varphi_j(z))$ lie in $f_c^i(E_j)$, which misses $E_j$. Hence $F^p=f_c^p\circ\varphi_j$ on $E_j$, and near $K_0$
\begin{equation}\label{eq:exact}
F^p(z)=z_p\,g(z/z_p).
\end{equation}
Put $K_i=F^i(K_0)$. Then $K_p=K_0$, and $K_i\subset f_c^i(E_j)$ for $1\le i<p$, so $K_0,\dots,K_{p-1}$ are pairwise disjoint. Since $F$ is even and $K_0$ is symmetric, $F^{-1}(K_1)=K_0$, mapped with degree two. As $F^p$ has degree two on $K_0$, each $F\colon K_i\to K_{i+1}$ with $i\ne0$ is a homeomorphism. Pulling a quadratic-like target of~\eqref{eq:exact} back along the cycle shows that each $K_i$ is a full non-degenerate continuum and, for $1\le i<p$, has arbitrarily small disk neighborhoods mapped univalently onto disk neighborhoods of $K_0$ by $F^{p-i}$.

\emph{The hypotheses of \cref{prop:recover}.} Since $|z_p|<8$, $\varphi_j$ moves points by $o(1)$. If $|F(z)|<8$, then $|\varphi_j(z)|^2<8+|c|<12$, and hence $|z|<5$ eventually. This gives $F^{-1}(\mathbb D_8)\Subset\mathbb D_8$, and the cycle, which lies in $E_j\cup\bigcup_{1\le i<p}f_c^i(E_j)\subset\mathbb D_8$, lies in $\mathbb D_5$. Hence $\mathcal K=K_0\cup\dots\cup K_{p-1}$ is a primitive cycle of the planar pair $F\colon F^{-1}(\mathbb D_8)\to\mathbb D_8$, which is holomorphic near $\mathcal K$ and near its critical point $0$, and $z_i=F^i(0)\in K_i$ because $\varphi_j(0)=0$. This is \cref{it:R1}, and \cref{it:R3} holds with $\varepsilon=b/2$. For \cref{it:R2}, after a point of $E_j$ the next $p-1$ points of an orbit miss $E_j$, so at most eight of the first $8p$ points lie in the support of $\varphi_j$. The dilatation of $F$ up to time $8p$ is therefore at most the eighth power of the dilatation of $\varphi_j$, which tends to $1$. By \cref{lem:replacementmarking} below, applied with the admissible disks $E_j\Subset V_j$, $F$ is marked by $f_{a_j}$ up to every time. Now \cref{prop:recover} applies for large $j$, and it gives $V'\Subset V$ with $K_0\subset V'$. Both $V$ and $V_j$ are disks that miss $z_1,\dots,z_{p-1}$ and contain $K_0$, so a small disk about the full continuum $K_0$ lies in both, and a path in it from $0$ to $z_p$ represents both path classes.
\end{proof}

\needspace{4\baselineskip}
\subsection{The marking of the changed map}\label{ssec:replacementmarking}

\begin{lemma}\label{lem:replacementmarking}
Let $c\in X_p$ have admissible disks $E\Subset V$ whose path class lies in the component of $\mathcal C_p$ containing the constant path class at $a$, and let $\varphi$ be an orientation preserving diffeomorphism of $\mathbb C$ that fixes $0$ and is the identity off a compact subset of $E$. Suppose that $F=f_c\circ\varphi$ has a primitive cycle $\mathcal K=K_0\cup\dots\cup K_{p-1}$ with $0\in K_0\subset E$. Let $P=f_a$, and let $D=D_0\cup\dots\cup D_{p-1}$ be the closure of its immediate basin ($D_0,\dots,D_{p-1}$ are pairwise disjoint by \cref{lem:copylevels} at $c=a$). Then there are orientation preserving homeomorphisms $h\colon\mathbb C\setminus D\to\mathbb C\setminus\mathcal K$, mapping the end of $D_i$ to the end of $K_i$, and $\tilde h\colon\mathbb C\setminus P^{-1}(D)\to\mathbb C\setminus F^{-1}(\mathcal K)$ with $F\circ\tilde h=h\circ P$ and $\tilde h\simeq h$ as maps into $\mathbb C\setminus\mathcal K$. Hence every planar pair $F\colon F^{-1}(U)\to U$ with $\mathcal K\subset U$ is marked by $P$ up to every time.
\end{lemma}

The last assertion is \cref{lem:planarmarking}.

\begin{proof}
We match the critical orbits by homeomorphisms $\Upsilon_0,\Upsilon'$ of $\mathbb C$, fit these to disks about the continua, and lift over the remaining annuli. Write $O=\{z_0(a),\ldots,z_{p-1}(a)\}$ for the superattracting cycle of $P$ and $O_c=\{z_0,\ldots,z_{p-1}\}$. Since $\varphi$ fixes $0$ and is supported in $E$, we have $F^i(0)=z_i\in K_i$ for $0\le i\le p$, with $K_p=K_0$. Choose disjoint closed Jordan disks $\Delta_i$ about the $K_i$, with $\Delta_0\subset E$, and likewise $\Delta_i^a$ about the $D_i$, with unions $\Delta$ and $\Delta^a$.

\emph{The marked points.} Along a path in $\mathcal C_p$ we join $f_c$ to $P$ by branched covers with periodic critical point. By \cref{ssec:classes} there are a path $c_s$, $0\le s\le1$, in $X_p$ from $c$ to $a$ and paths $\gamma_s$ in $Y_{c_s}$ from $0$ to $z_p(c_s)$, continuous in $s$, with $\gamma_0$ a path in $\operatorname{int}\Delta_0$, which represents the path class of $V$ as $\Delta_0\subset V$, and $\gamma_1$ constant. Pushing $z_p(c_s)$ to $0$ along $\gamma_s$ reversed, by an isotopy stationary near the other marks and chosen continuously in $s$ by subdividing into short pieces, each a translation cut off in a small disk missing the other marks, we get homeomorphisms $\Pi_s$ with $\Pi_s(z_p(c_s))=0$, fixing $z_1(c_s),\dots,z_{p-1}(c_s)$, with $\Pi_1=\mathrm{id}$ and $\Pi_0$ supported in $\operatorname{int}\Delta_0$. The maps $\hat f_s=\Pi_s\circ f_{c_s}$ are branched double covers with critical point $0$ and critical value $z_1(c_s)$. They permute cyclically the points $z_0(c_s),\dots,z_{p-1}(c_s)$, which are distinct, as $c_s\in X_p$. Let $\Upsilon_s$ be an isotopy of $\mathbb C$ with $\Upsilon_1=\mathrm{id}$ and $\Upsilon_s(z_i(a))=z_i(c_s)$ for $0\le i<p$. Since $\Upsilon_s\circ P$ and $\hat f_s$ are double covers branched over the same point, and $\hat f_1=P$, the identity continues in $s$ to a lift $\tilde\Upsilon_s$ with $\hat f_s\circ\tilde\Upsilon_s=\Upsilon_s\circ P$ and $\tilde\Upsilon_1=\mathrm{id}$. Since $\hat f_s^{-1}(z_{(i+1)\bmod p}(c_s))=\{\pm z_i(c_s)\}$, two points that stay distinct for $i\ge1$, we have $\tilde\Upsilon_s(z_i(a))=z_i(c_s)$ for all $s$ by continuity. So $\Upsilon_s^{-1}\circ\tilde\Upsilon_s$ is an isotopy relative to $O$ from the identity.

\emph{Changing the map and fitting the disks.} Put $\hat F=\Pi_0\circ F$ and $\Upsilon'=\varphi^{-1}\circ\tilde\Upsilon_0$. Then $\hat F\circ\Upsilon'=\Upsilon_0\circ P$, and both homeomorphisms take $z_i(a)$ to $z_i$. They are isotopic relative to $O$, since $\varphi$ is isotopic to the identity relative to $O_c$ by the Alexander trick in $E$ about $0$. We may suppose that $\Upsilon_0(\Delta_i^a)=\Delta_i$. Indeed, shrinking both systems of disks about the $z_i$ to the same small round disks gives an ambient isotopy $I_t$ from the identity relative to $O_c$ with $I_1$ taking $\Upsilon_0(\Delta_i^a)$ to $\Delta_i$. Its lift through $\hat F$ starting at the identity fixes $\hat F^{-1}(O_c)\supset O_c$, so we may postcompose $\Upsilon_0$ with $I_1$ and $\Upsilon'$ with the endpoint of the lift.

\emph{The continua.} Outside the interiors of $\Delta^a$ and $P^{-1}(\Delta^a)$ take $h=\Upsilon_0$ and $\tilde h=\Upsilon'$, respectively. Since $\Pi_0$ is supported in $\operatorname{int}\Delta_0$, we have $\hat F^{-1}(\Delta)=F^{-1}(\Delta)$, and $\hat F=F$ off the interior of this set, which gives $F\circ\tilde h=h\circ P$ there. Extend $h$ over each half-open annulus $\Delta_i^a\setminus D_i$ by any homeomorphism onto $\Delta_i\setminus K_i$ matching the boundary values, and extend $\tilde h$ over the preimage annuli by lifting, starting at their outer circles. The map $\Upsilon'$ pairs the preimage disks, and the coverings of paired annuli by $P$ and by $F$ have equal degrees, two over the disk of the critical value and one on each other sheet. Hence the lifts are homeomorphisms, and $F\circ\tilde h=h\circ P$ everywhere.

\emph{The homotopy.} The complement of the interior of $P^{-1}(\Delta^a)$ is a deformation retract of $\mathbb C\setminus P^{-1}(D)$, by the same annuli, so we may restrict both maps to it. There, as maps into $\mathbb C\setminus O_c$, $\tilde h=\Upsilon'$ is homotopic to $\Upsilon_0$ by the isotopy relative to $O$, and $\Upsilon_0$ to $h$ by retracting $\Delta_i^a\setminus D_i$ onto its outer circle, where the two agree. The inclusion $\mathbb C\setminus\mathcal K\subset\mathbb C\setminus O_c$ is a homotopy equivalence, since both sides retract by annuli onto the complement of the interior of $\Delta$. Therefore $\tilde h\simeq h$ also as maps into $\mathbb C\setminus\mathcal K$.
\end{proof}

\begin{proof}[Proof of \cref{lem:sheet}]
Suppose a path in $\mathcal C_p$ joins the constant path class at another center $a'$ to that at $a$. The paragraph \emph{The marked points} of the proof of \cref{lem:replacementmarking}, in its notation, with $c=a'$, $\gamma_0$ constant and $\Delta_0$ a small disk about $0$, gives $\Pi_0\circ f_{a'}\circ\tilde\Upsilon_0=\Upsilon_0\circ f_a$, where $\tilde\Upsilon_0\simeq\Upsilon_0$ relative to $O$ and, by the Alexander trick in $\Delta_0$ about $0$, $\Pi_0\simeq\mathrm{id}$ relative to $\Upsilon_0(O)$. So $\Pi_0^{-1}\circ\Upsilon_0$ and $\tilde\Upsilon_0$, extended by $\infty\mapsto\infty$, make $f_a$ and $f_{a'}$ equivalent \cite[p.~264]{DH93}. The orbifold of $f_a$ has weight $\infty$ at the $p+1\ge4$ points of $O\cup\{\infty\}$, so it is hyperbolic \cite[Proposition~9.1 and p.~289]{DH93}, and \cite[Theorem~1]{DH93} gives a M\"obius map $\mu$ with $f_{a'}=\mu\circ f_a\circ\mu^{-1}$. As $f_{a'}(0)=a'\ne0$, $\mu$ fixes $\infty$ and $0$, so $\mu(z)=\lambda z$ with $\lambda=1$, and $a'=a$.
\end{proof}

\section{Charts along one hybrid class}\label{sec:charts}

Fix $y\in M\setminus\{0\}$, so that $f_y$ does not fix its critical point, which the charts use (\cref{ssec:charts}). We construct finitely many charts for the hybrid class of $f_y$, the same for all primitive copies $N$. In each copy, chart $i$ gives an open set $\mathcal O_i$ of parameters and an analytic function $\Psi_i(R_c)$ of the normalized return $R_c$, which on $\overline{\mathcal O_i}$ vanishes at most at $\tau(y)$, and there simply (\cref{lem:zeros}). Where this function is small, $c$ lies in the open set of some chart and $R_c$ near the reference map of that chart (\cref{prop:interior,lem:limitchart} and the first step of the proof of \cref{prop:maximum}). Finitely many charts suffice, since by \cref{prop:recover} the returns form a family with compact closure (\cref{lem:shapes}). For the maximum principle in \cref{sec:maximum} we also separate the reference map of each chart from its boundary by finitely many Taylor coefficients.

Let $N$ have period $p\ge3$, center $a$ and tuning map $\tau$, and put $x=\tau(y)$. Write $z_i=f_c^i(0)$ and
\[
A=A(c)=\tfrac12(f_c^p)''(0)=2^{p-1}z_1z_2\cdots z_{p-1},\qquad R_c(Z)=A\,f_c^p(Z/A)\quad(A\ne0).
\]
We call $Z=Az$ the $A$-coordinate, and compare returns of all periods in it. As $f_c^p$ is even,
\[
R_c(Z)=B(c)+Z^2+O(Z^4),\qquad B(c)=R_c(0)=A(c)z_p,
\]
and $B(c)$ is a polynomial in $c$. In \cref{sec:parabolic} we used the coordinate $\zeta=Z/B(c)=z/z_p$, in which the return sends $0$ to $1$. Here the coefficient of $Z^2$ is $1$ instead, so that the returns of all periods lie in one family and depend holomorphically on $c$ also near the center $a$, where $B$ vanishes.

\subsection{A compact family of returns}\label{ssec:shapes}

A quadratic-like map has \emph{class} $y$ if it is hybrid equivalent to $f_y$, that is, its filled Julia set is connected and its straightening is $f_y$ \cite[Theorem~5.7]{McM94}. We need limits of returns at the points $\tau(y')$ of $N$, for \cref{cor:distance}, and at parameters, perhaps outside $N$, where an equation is small, for \cref{prop:interior}. \Cref{prop:recover} gives disks $V'\Subset V$ in both cases, with the same constants.
\begin{enumerate}
\item For $c\in N$ take $F=f_c$, with the identity as diffeomorphism and $K_0=K_0(c)$. The hypotheses hold: $|c|\le2$, so $f_c^{-1}(\mathbb D_8)\Subset\mathbb D_8$; the small filled Julia sets lie in $\overline{\mathbb D}_2$ and are disjoint by \cref{lem:copylevels}; and the restriction over $\mathbb D_8$ is quadratic-like, so it is marked up to every time by \cref{thm:marking}. The map $f_c^p\colon V'\to V$ has filled Julia set $K_0(c)$ by uniqueness of renormalization \cite[Theorem~7.1]{McM94}, since the critical orbit under the return stays in $K_0(c)$.
\item For a sequence as in \cref{prop:replace}, at every large index take the map $F=f_c\circ\varphi_j$ of that proposition, with $K_0=z_pK(g)$, which contains $0$ and $z_p$; it satisfies the hypotheses of \cref{prop:recover}. The polynomial return need not have connected filled Julia set.
\end{enumerate}
In both cases $V'\Subset V$ are admissible disks whose path class lies in the component of $\mathcal C_p$ containing the constant path class at $a$, by \cref{lem:copylift,prop:replace}.

Write $\mathcal V'=AV'$ and $\mathcal V=AV$. The \emph{frame} of $V'\Subset V$ is the pair $(\psi,\phi)$ of Riemann maps of $\mathbb D$ onto $\mathcal V',\mathcal V$ with $\psi(0)=0$, $\phi(0)=B(c)$ and positive derivatives at $0$, and we call limits of frames frames too. The frame of $V'\Subset V$ satisfies
\begin{equation}\label{eq:shape}
 R_c(\psi(t))=\phi(t^2),\qquad \phi'(0)=\psi'(0)^2.
\end{equation}
Indeed $\phi^{-1}\circ R_c\circ\psi$ is a proper self-map of $\mathbb D$ of degree two with a double zero at $0$, so it is a rotation times the square, and comparison of second coefficients gives both assertions; for a limit of frames the first identity, with a map $G$ in place of $R_c$, defines that map on $\psi(\mathbb D)$ (\cref{lem:shapes}), and the second holds in the limit. Since $0$ and $B(c)$ lie in $AK_0$, the inner and outer bounds of \cref{prop:recover} and Schwarz's lemma put both derivatives between $b\operatorname{diam}(AK_0)$ and $D_*\operatorname{diam}(AK_0)$. With~\eqref{eq:shape} this gives
\[
 b/D_*^2\le \operatorname{diam}(AK_0)\le D_*/b^2.
\]
In particular there is an absolute $L>0$ such that
\begin{equation}\label{eq:critical}
 \mathcal V'\subset\mathcal V\subset\mathbb D_{L/4},\qquad |B(c)|<L/4.
\end{equation}
The margins are used twice: limits of returns stay below the bound $L/2$ that the charts impose (\cref{ssec:charts}), and the sets where $|B|\le L/2$ stay off the level $|B|=L$ that bounds $\Omega$ (\cref{sec:maximum}).
The source also stays well inside the target: $\mathcal V'\subset\phi(\mathbb D_{r_*})$ with $r_*=1-\frac18e^{-2\pi/m_0}$. Indeed $\mathcal V'$ is a Jordan domain, by the proof of \cref{prop:pullback} (\cref{lem:pull}), so the continuum $K_\phi=\phi^{-1}(\overline{\mathcal V'})$ is full. It contains $0=\phi^{-1}(B(c))$, and $\modulus(\mathbb D\setminus K_\phi)\ge m_0$. If $\operatorname{diam}K_\phi<1/2$, then $K_\phi\subset\mathbb D_{1/2}$. Otherwise $\operatorname{dist}(K_\phi,\partial\mathbb D)\ge\frac14e^{-2\pi/m_0}$ by \cref{lem:circle}. The constants $L$ and $r_*$ do not depend on $y$.

The next lemma is McMullen's compactness of polynomial-like maps of modulus bounded below \cite[Theorem~5.8]{McM94} in the coordinates of~\eqref{eq:shape}, with our normalization and for returns whose filled Julia sets need not be connected.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:shapes}
The frames $(\psi,\phi)$ from the two cases have compact closure for locally uniform convergence. Each frame in it defines a quadratic-like map $G$ by~\eqref{eq:shape} with $G$ in place of $R_c$, and convergence of frames gives uniform convergence of maps on compact subsets of the limiting source. The frames with $G$ of class $y$ form a compact set $\mathcal X_y$. In fact limits of frames of classes $y'\to y$ belong to $\mathcal X_y$.
\end{lemma}

\begin{proof}
By Montel's theorem and the bounds for the derivatives at $0$, the closure is compact and consists of pairs of univalent maps. The inclusion $\psi(\mathbb D)\subset\phi(\overline{\mathbb D}_{r_*})$ passes to limits, so the source of $G$ is compactly contained in its target. If frames converge, the inverse maps converge on compact subsets of the limiting disks by Rouché's theorem, and hence so do the maps.

Now let frames converge whose maps have classes $y'\to y$. A point of a source whose image also lies in the source belongs to $\psi(\overline{\mathbb D}_{\sqrt{r_*}})$, by~\eqref{eq:shape}, since the source lies in $\phi(\overline{\mathbb D}_{r_*})$. So the critical orbits, which never leave the sources, stay in the sets $\psi(\overline{\mathbb D}_{\sqrt{r_*}})$. By induction along the orbit, they converge to the critical orbit of $G$. This orbit therefore stays in the source of $G$, and $G$ has connected filled Julia set \cite[\S5.3]{McM94}. The maps converge uniformly on a deep quadratic-like source with closure in the limiting source, and straightening is continuous \cite[Theorem~4.13]{Lyu99}, so $G$ has class $y$. With $y'=y$ this shows that $\mathcal X_y$ is compact.
\end{proof}

\subsection{Hybrid classes in Banach slices}\label{ssec:slices}

The equation for the maps of class $y$, due to Lyubich, is local, on a space of functions on a fixed disk. In \cref{sec:maximum} we compare two such equations, also at nearby returns with disconnected filled Julia sets. For a Jordan disk $\mathcal U\ni0$ with analytic boundary let $\mathcal B(\mathcal U)$ be the affine Banach space of functions $f$ holomorphic in $\mathcal U$ and continuous on its closure with $f(Z)=f(0)+Z^2+O(Z^3)$, with the supremum norm. Two restrictions of degree two, one inside the other, have the same filled Julia set \cite[Theorem~5.11]{McM94}.

Let $g$ be of class $y$ with critical point $0$ and second coefficient $1$. Inside any neighborhood of $K(g)$ in its source there is a restriction $g\colon Q'\to Q$ with analytic Jordan boundaries that extends properly over a collar of $\overline Q$. To find one, take an analytic Jordan disk enclosing the closed source inside the target and pull it back repeatedly. The resulting disks contain the critical orbit and shrink to $K(g)$. We follow this restriction to nearby maps with the target $Q\Subset\mathcal U$ fixed. For $f$ close to $g$ in $\mathcal B(\mathcal U)$ let $Q'_f$ be the component through $0$ of the preimage of $Q$ under $f$. Then $f\colon Q'_f\to Q$ is proper of degree two with $\overline{Q'_f}\subset Q$, and we call it the \emph{continued restriction} and $Q'_f$ its \emph{continued source}. To see this, pull back under $g$ a slightly larger closed disk about $\overline Q$ to a closed disk inside $Q$. By Rouché's theorem on its boundary, for $f$ close to $g$ every value in $\overline Q$ has two preimages under $f$ in this closed disk, counting multiplicity, and $0$ is the only critical point there. Since $f(0)\in Q$, the preimages over $Q$ form one disk, whose boundary varies continuously with $f$ by local inversion.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:equation}
There are arbitrarily small such $\mathcal U$ about $K(g)$ with a holomorphic submersion $\Psi$ on a neighborhood $\mathcal W$ of $g$ in $\mathcal B(\mathcal U)$ whose zeros are exactly the maps with continued restriction of class $y$.
\end{lemma}

We call $\Psi$ the \emph{equation} of the class $y$ near $g$, and say that it is small at $f$ when $|\Psi(f)|$ is small.

\begin{proof}
Here $\mathcal U$ is a sufficiently deep quadratic-like source of $g$, and $Q$ lies inside it. The equation comes from Lyubich's description of the maps with connected filled Julia set near $g$ \cite[Lemma~4.17 and its proof]{Lyu99}; we show below that its zeros are exactly those of class $y$. The tangent space of $\mathcal B(\mathcal U)$ is the space of variations, the functions $h$ holomorphic in $\mathcal U$ and continuous on its closure with $h(Z)=h(0)+O(Z^3)$, and the tangent space of the class of $g$ in $\mathcal B(\mathcal U)$ is the intersection of this space with the tangent space of the class in the space of germs \cite[(4.1), (4.5) and \S4.8]{Lyu99}. Take product coordinates about $g$ in $\mathcal B(\mathcal U)$, horizontal along this subspace and vertical along a complex line transverse to it. Through each map with connected filled Julia set near $g$ passes a leaf of its hybrid class which is the graph of an analytic function of the horizontal coordinate. All these functions are defined on one ball and have slopes bounded by one constant, and two of the leaves are equal or disjoint. We let $\Psi$ be the difference of the vertical coordinate and the function whose graph is the leaf through $g$.

No other leaf of class $y$ comes near $g$. Otherwise there would be maps $f_n\to g$ of class $y$ on leaves that do not contain $g$. As the leaf of $f_n$ is a graph over the whole ball, it meets the vertical line through $g$, and by the bound for the slopes the distance from $g$ to this intersection is at most a constant times the distance from $g$ to $f_n$. So points of class $y$ different from $g$ would accumulate at $g$ on this line. But they are isolated. By internal mating every map $f$ of class $y$ equals $i_y(\pi(f))$, where $\pi$ is the analytic projection to external classes and $i_y$ the analytic mating with $f_y$, and the class of $y$ is a complex analytic submanifold of the space of quadratic-like germs, whose tangent space at $g$ is the image of the differential of $i_y$ \cite[Theorem~3.10, Lemmas~4.4 and~4.5, and Theorem~4.11 with its proof]{Lyu99}. Write the line as $t\mapsto g+tv$. On a small disk about $K(g)$ the map $t\mapsto g+tv-i_y(\pi(g+tv))$ is analytic near $0$, and its zeros are the points of class $y$ on the line. Its derivative at $0$ is $v-D(i_y\circ\pi)(g)\,v$, where $D(i_y\circ\pi)(g)\,v$ is tangent to the class and $v$ is not. So the derivative does not vanish, and $g$ is the only point of class $y$ on the line near $g$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:division}
At every zero $g'$ of $\Psi$ the equation $\Psi$ agrees up to a holomorphic nonvanishing factor with the equation on any sufficiently small such disk $\mathcal U'\Subset\mathcal U$ about the same filled Julia set, pulled back by restriction.
\end{lemma}

\begin{proof}
Choose the smaller disk $\mathcal U'$ inside the continued source of $g'$. For $f$ near $g'$ the continued restriction for $\mathcal U'$ lies inside the one for $\mathcal U$, so the two have the same filled Julia set, and the two equations have the same zeros near $g'$. The differential of the restriction map $\mathcal B(\mathcal U)\to\mathcal B(\mathcal U')$ has dense range, by polynomial approximation on $\overline{\mathcal U'}$ and correction of the coefficients of degrees one and two by Cauchy's estimates. Hence the pullback of the smaller equation has nonzero differential at $g'$, even if $g'\ne g$. In local coordinates near $g'$ with first coordinate $\Psi$ the pullback vanishes where $\Psi=0$, so division by $\Psi$ gives a holomorphic factor, nonzero at $g'$ since the differential is nonzero.
\end{proof}

\subsection{Charts}\label{ssec:charts}

A chart is a neighborhood of one map of class $y$ on which a single equation detects the class. At each frame of $\mathcal X_y$, with map $G$, choose disks
\[
 K(G)\subset Q'\Subset Q\Subset\mathcal U\Subset\mathcal U^+\Subset\psi(\mathbb D)
\]
with $Q',Q,\mathcal U$ as in \cref{ssec:slices} for $g=G$, and with every point of $\overline{\mathcal U^+}$ at distance less than $\frac b2\operatorname{diam}K(G)$ from $K(G)$. The larger disk $\mathcal U^+$ serves to extract limits: maps bounded on $\mathcal U^+$ by one constant have subsequences that converge uniformly on $\overline{\mathcal U}$. It is close to $K(G)$ so as to lie in the sources that \cref{prop:interior} recovers when returns converge to $G$, as needed for~\eqref{eq:boundary}. With the equation $\Psi$ on $\mathcal W$ from \cref{ssec:slices}, take a closed ball $\overline{\mathcal W}_0$ about $G$ in $\mathcal W$ so small that the continued restriction exists throughout it, with $0,f(0)\in Q'_f$ and $f(0)\ne0$. This is possible because $G(0)\ne0$, as $y\ne0$. These data form a \emph{chart} about $G$, with \emph{reference map} $G$.

A map $f$ \emph{belongs to the chart} if it is defined on a neighborhood of $\overline{\mathcal U^+}$, lies on $\mathcal U$ in the interior of $\overline{\mathcal W}_0$, and satisfies $\sup_{\mathcal U^+}|f|<L/2$. For the map of a frame in $\mathcal X_y$ we require that $\overline{\mathcal U^+}$ lie in its source. If such a map $f$ belongs to the chart, then $\Psi(f)=0$, since its continued restriction is a restriction of $f$ of the same degree, so it has the same filled Julia set. The reference map itself belongs to the chart, by~\eqref{eq:critical} and passage to the limit.

Index charts by $i$, writing $Q_i,\mathcal U_i,\Psi_i$ and so on. For the copy $N$ let $\mathcal O_i$ be the set of $c$ with $A(c)\ne0$ such that
\needspace{3\baselineskip}
\begin{enumerate}
\item\label{it:Ochart} $R_c$ belongs to chart $i$;
\item\label{it:Odisk} $|c|<4$, and the closure of $Q_i/A$ lies in $\mathbb D_8$;
\item\label{it:Odisj} with $Q'_{i,c}$ the continued source of $R_c$ over $Q_i$, the closed sets $f_c^j(\overline{Q'_{i,c}}/A)$, $1\le j<p$, are pairwise disjoint, lie in $\mathbb D_8$ and miss $\overline{Q_i}/A$;
\item\label{it:Oclass} the path class of the paths from $0$ to $z_p$ in $Q_i/A$ lies in the component of $\mathcal C_p$ that contains the constant path class at $a$.
\end{enumerate}
Condition~\cref{it:Oclass} singles out the copy $N$ (\cref{lem:sheet,lem:copylift}), so that the only possible zero in the chart is $\tau(y)$ (\cref{lem:zeros}). By \cref{it:Ochart} the function $\Psi_i(R_c)$ is defined. By \cref{it:Odisj} we have $c\in X_p$, as \cref{it:Oclass} requires, since $0,z_p\in Q'_{i,c}/A$ and $z_j\in f_c^j(Q'_{i,c}/A)$ for $1\le j<p$, and by \cref{it:Odisk,it:Odisj} the disks $Q'_{i,c}/A\Subset Q_i/A$ are admissible disks. The set $\mathcal O_i$ is open, since $R_c$ and the closed sets in \cref{it:Odisk,it:Odisj} vary continuously with $c$ and the path class in \cref{it:Oclass} is transported as in \cref{ssec:classes}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:closure}
Let $c\in\overline{\mathcal O_i}$. Then $A(c)\ne0$, $|c|<4$, $|B(c)|\le L/2$, and $c$ has the admissible disks ${E=Q'_{i,c}/A\Subset V=Q_i/A}$, whose path class lies in the component of $\mathcal C_p$ containing the constant path class at $a$. The set $\overline{\mathcal O_i}$ is compact, and $c\mapsto\Psi_i(R_c)$ is holomorphic on a neighborhood of it.
\end{lemma}

\begin{proof}
On $\mathcal O_i$ we have $Q_i/A\subset\mathbb D_8$, and $Q_i$ contains a fixed disk about $0$, so $|A|$ is bounded below on $\mathcal O_i$ and on its closure. By continuity $R_c$ lies on $\mathcal U_i$ in the closed ball $\overline{\mathcal W}_{0,i}$, so it has a continued restriction with $0,B(c)\in Q'_{i,c}$, and $|R_c|\le L/2$ on $\mathcal U_i^+$, so $|B(c)|=|R_c(0)|\le L/2$. The open sets $f_c^j(Q'_{i,c}/A)$, $1\le j<p$, are pairwise disjoint and miss $Q_i/A$. Otherwise, by Rouché's theorem on small disks about the preimages of a common point, two of them would still meet at nearby parameters of $\mathcal O_i$. These sets and $Q_i/A$ lie in $\overline{\mathbb D}_8$ by continuity, and in $\mathbb D_8$ since they are open. So $c\in X_p$ as above, and $E\Subset V$ are admissible disks. Since $p\ge3$, $z_1=c$ and $z_2=c^2+c$ lie in $\mathbb D_8$, so $|c|^2-|c|<8$ and $|c|<4$. The path class of $Q_i/A$ is transported from nearby parameters of $\mathcal O_i$, so it stays in the component. The last assertions follow, since $\overline{\mathcal O_i}$ is bounded and $\Psi_i$ is defined on the open set $\mathcal W_i\supset\overline{\mathcal W}_{0,i}$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:zeros}
Every zero of $c\mapsto\Psi_i(R_c)$ in $\overline{\mathcal O_i}$ equals $x$ and is simple.
\end{lemma}

\begin{proof}
\emph{The zero is $x$.} Let $\Psi_i(R_c)=0$ with $c\in\overline{\mathcal O_i}$, and let $E\Subset V$ be the admissible disks of \cref{lem:closure}. By the choice of $\Psi_i$ the restriction $f_c^p\colon E\to V$ is hybrid equivalent to $f_y$. Let $K$ be its filled Julia set. The sets $f_c^j(E)$, $1\le j<p$, are pairwise disjoint and miss $V\supset E$, so the $p$ compact sets $f_c^j(K)$, $0\le j<p$, are pairwise disjoint. They contain the full critical orbit, so $c\in M$. This simple renormalization puts $c$ in a small copy $N'$ of period $p$ \cite[Theorems~31.22 and~43.1]{LyuBook}, with $c=\tau'(y)$ for its tuning map $\tau'$ \cite[\S\S5.1--5.2]{Lyu99}. The copy $N'$ is primitive since the small filled Julia sets are disjoint (\cref{rem:satellite}), and its central small filled Julia set is $K$ \cite[Theorem~7.1]{McM94}. By \cref{lem:copylift} for $N'$, the class of a path from $0$ to $z_p$ in a small disk about $K$, which is the path class of $V$, lies in the component of $\mathcal C_p$ containing the constant path class at the center $a'$ of $N'$. By \cref{lem:closure} it lies in the component containing the constant path class at $a$. By \cref{lem:sheet}, $a'=a$, so $N'=N$ and $c=\tau(y)=x$.

\emph{The zero is simple.} The quadratic family is transverse to hybrid classes and renormalization preserves transversality \cite[Theorem~4.11 and Lemma~5.3]{Lyu99}. The renormalization in \cite[\S\S5.2--5.3]{Lyu99} is the restricted iterate rescaled by $A$, and for a primitive copy its domain includes the root, which is $x$ when $y=1/4$. The restriction of $R_x$ given by the chart has the filled Julia set of this renormalization, so it represents it. Thus the curve $c\mapsto R_c$ is transverse at $x$ to the class defined by $\Psi_i$, and the zero is simple. By \cref{lem:division} this may be checked on an arbitrarily small slice.
\end{proof}

\needspace{6\baselineskip}
\subsection{Where an equation is small}\label{ssec:interior}

Where the equation of one chart is small, the returns have limits in $\mathcal X_y$ with recovered disks (\cref{prop:interior}), and $c$ lies in the open set of every chart to which such a limit belongs (\cref{lem:limitchart}). Recovery is needed because on $\overline{\mathcal O_i}$ only the open sets of condition~\cref{it:Odisj} stay disjoint (\cref{lem:closure}). The recovered source $AV'$ eventually contains the closed disk $\overline{\mathcal U_l^+}$ of each chart $l$ to which the limit belongs, so the closed sets of condition~\cref{it:Odisj} for chart $l$ lie in the disjoint open sets $f_c^j(V')$, which gives that condition back. Fix a chart $i$, and suppose that $c\in\overline{\mathcal O_i}$ along a sequence of copies with $\Psi_i(R_c)\to0$. The maps $R_c$ are bounded by $L/2$ on $\mathcal U_i^+$, so after extraction they converge uniformly on $\overline{\mathcal U_i}$ to a map $g$ in the closed ball $\overline{\mathcal W}_{0,i}$, with $\Psi_i(g)=0$. Its continued restriction is therefore of class $y$, and $g(0)\ne0$ by the choice of the ball.

\begin{proposition}\label{prop:interior}
Let $c\in\overline{\mathcal O_i}$ along a sequence of copies, with $\Psi_i(R_c)\to0$ and $R_c\to g$ uniformly on $\overline{\mathcal U_i}$. After further extraction there are admissible disks $V'\Subset V$ for $c$, whose path class lies in the component of $\mathcal C_p$ containing the constant path class at $a$ and whose frames in the $A$-coordinate converge to a frame in $\mathcal X_y$. Its map $G$ agrees with $g$ near $K(g)$, and $K(G)=K(g)$. Moreover $AV'$ eventually contains the closed $\frac b2\operatorname{diam}K(g)$-neighborhood of $K(g)$.
\end{proposition}

\begin{proof}
In the coordinate $\zeta=Z/B(c)=z/z_p$ we have
\[
 f_c^p(z_p\zeta)/z_p=R_c(B(c)\zeta)/B(c)\longrightarrow
 \hat g(\zeta)=g(g(0)\zeta)/g(0)
\]
uniformly on a fixed neighborhood $\mathcal N$ of $K(\hat g)=K(g)/g(0)$, and $\hat g(0)=1$. The continued sources $Q'_{i,c}$ converge to that of $g$, which contains $K(g)$. So for small $\mathcal N$ eventually ${B(c)\mathcal N\subset Q'_{i,c}}$, that is, $z_p\mathcal N$ lies in the source of the admissible disks of \cref{lem:closure}, and \cref{prop:replace} gives admissible disks $V'\Subset V$ as in the second case of \cref{ssec:shapes}, with
\[
 AK_0=B(c)K(\hat g)=\frac{B(c)}{g(0)}K(g)\longrightarrow K(g).
\]
Let $\mathcal N_g$ be the open $\frac b2\operatorname{diam}K(g)$-neighborhood of $K(g)$. By \cref{prop:recover}, $AV'$ contains the closed $b\operatorname{diam}(AK_0)$-neighborhood of $AK_0$, so it eventually contains the closure of $\mathcal N_g$.

By \cref{lem:shapes} the frames $(\psi,\phi)$ of these $V'\Subset V$ in the $A$-coordinate converge after extraction, and the source of the limiting map $G$ contains $\mathcal N_g$, by kernel convergence \cite[Theorem~5.1]{McM94}, since $\mathcal N_g$ is connected and contains $0$. The maps $R_c$ converge to $G$ on compact subsets of $\mathcal N_g$ and to $g$ on $\overline{\mathcal U_i}$, so $G=g$ near $K(g)$. Pull back the restriction of $g$ until it lies in the neighborhood of $K(g)$ where the two agree. It is also a restriction of $G$ of the same degree, so $K(G)=K(g)$ and $G$ has class $y$.
\end{proof}

\needspace{4\baselineskip}
\phantomsection\label{par:limitchart}
\begin{lemma}\label{lem:limitchart}
Let the frames of admissible disks $V'\Subset V$, as in \cref{prop:interior} or from the first case of \cref{ssec:shapes}, converge to a frame in $\mathcal X_y$ whose map belongs to a chart $l$. Then eventually $c\in\mathcal O_l$.
\end{lemma}

\begin{proof}
Let $G$ be the map of the limiting frame. Then $R_c\to G$ uniformly on a neighborhood of $\overline{\mathcal U_l^+}$, so eventually $R_c$ belongs to chart $l$ and $\overline{\mathcal U_l^+}\subset AV'$. Then $\overline{Q_l}/A$ and $\overline{Q'_{l,c}}/A$ lie in $V'$, and the properties of the admissible disks $V'\Subset V$, with $|c|<4$ by \cref{lem:closure} for the disks of \cref{prop:interior} and $|c|\le2$ for those of \cref{ssec:shapes}, since then $c\in N\subset M$, give \cref{it:Odisk,it:Odisj}. The disk $Q_l/A$ lies in $V$ and contains $0$ and $z_p$, so its path class is that of $V$, which gives \cref{it:Oclass}.
\end{proof}

\subsection{Choosing finitely many charts}\label{ssec:finite-charts}

We use Taylor coefficients to penalize maxima on chart boundaries in \cref{sec:maximum}. For each chart $i$, with reference map $G_i$, let $\mathbf J_i(f)$ consist of finitely many initial Taylor coefficients of $f$ at $0$ times a common positive constant, and put $P_i(f)=\|\mathbf J_i(f)-\mathbf J_i(G_i)\|^2$. We can choose the number and the constant so that for every copy
\begin{equation}\label{eq:boundary}
 P_i(R_c)\ge 3\quad(c\in\partial\mathcal O_i).
\end{equation}
Otherwise, for each $n$ there would be a point $c\in\partial\mathcal O_i$ for some copy such that the first $n$ coefficients of $R_c$ are within $1/n$ of those of $G_i$. By normality on $\mathcal U_i^+$ and the identity theorem, $R_c\to G_i$ uniformly on $\overline{\mathcal U_i}$. Hence $\Psi_i(R_c)\to0$, and \cref{prop:interior} applies with $g=G_i$. By the choice of $\mathcal U_i^+$ its closure lies in the open $\frac b2\operatorname{diam}K(G_i)$-neighborhood of $K(G_i)$, hence in the source of the limiting frame, and the map of this frame is $G_i$ there by analytic continuation. So the map of this frame belongs to chart $i$ itself, and by \cref{lem:limitchart} eventually $c\in\mathcal O_i$, which is impossible, since $\mathcal O_i$ is open.

By \cref{lem:shapes}, the condition that the map belongs to the chart, together with $P_i<1$, defines an open neighborhood of the frame of the reference map $G_i$ in $\mathcal X_y$. By compactness choose finitely many such neighborhoods covering $\mathcal X_y$, and keep just these charts.

\section{Bounding the quotients}\label{sec:maximum}

We divide a Riemann map of a domain $\Omega\supset N$ by each equation of \cref{sec:charts} and bound the quotients by one maximum over all charts (\cref{prop:maximum}), so that $\tau(y')$ is hyperbolically close to $\tau(y)$ in $\Omega$ for $y'$ near $y$ (\cref{cor:distance}). At a chart boundary a large quotient puts the return near the reference map of another chart, by \cref{prop:interior,lem:limitchart}, and we weight the quotients so that this chart gives a larger value (\cref{fig:charts}). A large maximum is then interior, where subharmonicity excludes it.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize]
\draw plot[smooth cycle,tension=0.8] coordinates {(-0.4,1.4) (0.3,0.25) (2.5,-0.2) (5.5,-0.15) (8.2,0.3) (9.0,1.5) (8.3,2.8) (5.6,3.25) (2.4,3.2) (0.3,2.7)};
\fill[gray!15] plot[smooth cycle] coordinates {(5.0,1.65) (5.6,1.05) (6.6,1.1) (7.1,1.65) (6.6,2.25) (5.6,2.3)};
\fill[gray!40] plot[domain=0:360,samples=120,smooth cycle] ({2.75+1.2*(cos(\x)/2-cos(2*\x)/4)},{1.6+1.2*(sin(\x)/2-sin(2*\x)/4)});
\fill[gray!40] (1.55,1.6) circle (0.3);
\draw[thick] plot[smooth cycle] coordinates {(2.2,1.5) (2.9,0.75) (4.3,0.85) (5.15,1.15) (5.4,1.55) (5.2,1.95) (4.5,2.3) (3.0,2.25)};
\draw[dashed] plot[smooth cycle] coordinates {(4.4,1.65) (5.2,0.6) (6.9,0.6) (7.8,1.65) (6.9,2.7) (5.3,2.65)};
\fill (2.5,1.55) circle (1.5pt) (5.4,1.55) circle (1.5pt);
\node[right] at (2.5,1.55) {$x$};
\node[below right] at (5.35,1.6) {$c$};
\node at (6.4,1.75) {$P_l<1$};
\node at (1.55,2.2) {$N$};
\node at (3.6,2.55) {$\mathcal O_i$};
\node at (7.55,2.75) {$\mathcal O_l$};
\node at (0.35,0.75) {$\Omega$};
\node[right] at (9.0,1.5) {$|B|=L$};
\end{tikzpicture}
\caption{Schematic of the parameter plane in the proof of \cref{prop:maximum}, with two of the charts. The domain $\Omega$ contains the copy $N$ (dark gray), with $x=\tau(y)\in N$. The open sets $\mathcal O_i$ and $\mathcal O_l$ (solid and dashed boundaries) have their closures in $\{|B|\le L/2\}$ and may contain parameters outside $N$. On $\overline{\mathcal O_i}$ the function $\Psi_i(R_c)$ vanishes at most at $x$ (\cref{lem:zeros}), and on $\partial\mathcal O_i$ we have $P_i(R_c)\ge3$ by~\eqref{eq:boundary}; the part of $\mathcal O_l$ where $P_l(R_c)<1$ (light gray) has its closure in $\mathcal O_l$. At a point $c\in\partial\mathcal O_i\cap\Omega$ where the quotient of the Riemann map of $\Omega$ by $\Psi_i(R_c)$ exceeds a bound depending only on $y$, $c$ lies in $\mathcal O_l$ with $P_l(R_c)<1$ for some chart $l$, and there the weighted quotient is larger in chart $l$ than in chart $i$.}
\label{fig:charts}
\end{figure}

For every primitive copy $N$ let $\Omega$ be the component of $\{|B|<L\}$ containing $N$, with $L$ from~\eqref{eq:critical}. It is bounded since $B$ is a nonconstant polynomial, and simply connected by the maximum principle inside Jordan curves. For each chart at $y$ the set $\hat{\mathcal O}_i=\overline{\mathcal O_i}\cap\Omega$ is compact by \cref{lem:closure}, since $|B|\le L/2$ on $\overline{\mathcal O_i}$ and $|B|=L$ on $\partial\Omega$. Let $\pi_\Omega\colon\Omega\to\mathbb D$ be conformal with $\pi_\Omega(x)=0$, where $x=\tau(y)$. Then
\[
 \Xi_i(c)=\pi_\Omega(c)/\Psi_i(R_c)
\]
is holomorphic near $\hat{\mathcal O}_i$, with any singularity removed, since by \cref{lem:zeros} the denominator vanishes at most at $x$, and there simply.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:maximum}
There is $C(y)$ such that $|\Xi_i|\le C(y)$ on $\hat{\mathcal O}_i$ for every chart $i$ and every primitive small copy $N$.
\end{proposition}

\begin{proof}
We first show that a large value in one chart is nearly attained well inside another. There is $M_*>1$, depending only on $y$, such that if $c\in\hat{\mathcal O}_i$ and $|\Xi_i(c)|>M_*$, then for some $l$
\[
 c\in\mathcal O_l,\qquad P_l(R_c)<1,\qquad
 |\Xi_l(c)|\ge|\Xi_i(c)|/M_*.
\]
Otherwise there are counterexamples for each $n\ge1$ in place of $M_*$, and after extraction the chart $i$ is fixed. Along them $\Psi_i(R_c)\to0$, since $|\pi_\Omega|\le1$. Let $g$ and $G$ be the limits of \cref{prop:interior}, and choose a chart $l$ of the cover of $\mathcal X_y$ whose neighborhood contains the limiting frame. The first two conditions hold eventually, by \cref{lem:limitchart} and since $R_c\to G$ uniformly on $\mathcal U_l$.

For the third we compare $\Psi_i$ and $\Psi_l$ through one equation on a smaller disk. The maps $R_c$ converge uniformly on $\mathcal U_i$ to $g$ and on $\mathcal U_l$ to $G$, which agree near $K(g)=K(G)$, the filled Julia set of both continued restrictions. Let $\Psi_*$ be the equation on a small disk about this set, as in \cref{lem:division}. After restriction to this disk $\Psi_*=e_i\Psi_i=e_l\Psi_l$, with holomorphic factors that are bounded above and away from zero along the sequence, since they do not vanish at $g$ and $G$. These identities hold near each parameter in the tail, so $\Xi_l=(e_l/e_i)\Xi_i$ there, also at a removed singularity. This gives the last inequality eventually, a contradiction.

We now weight the quotients. Put $S(c)=\sum_l\|\mathbf J_l(R_c)\|^2$. All $P_i(R_c)$ and $S(c)$ are bounded on the union of the $\hat{\mathcal O}_l$ independently of the copy, by Cauchy's estimates on one common circle about $0$ inside all the disks $\mathcal U_l^+$, where $|R_c|\le L/2$. Fix $\beta>0$ with $2\beta>\log M_*$. On the compact sets $\hat{\mathcal O}_i$ maximize over $i$ and $c$ the functions
\[
 u_i(c)=\log|\Xi_i(c)|+\beta\big(S(c)-P_i(R_c)\big)+|c|^2,
\]
where $\log0=-\infty$. The term $-\beta P_i$ favors the chart near whose reference map $R_c$ lies, and the others make $u_i$ strictly subharmonic. We may assume that some value is finite.

The maximum does not occur in $\mathcal O_i\cap\Omega$. Indeed $\|\mathbf J_i(R_c)\|^2$ cancels in $S(c)-P_i(R_c)$, which is therefore harmonic plus a sum of squared moduli of holomorphic functions, so $u_i$ is strictly subharmonic in this open set. At a maximum in $\partial\mathcal O_i$ we have $P_i(R_c)\ge3$ by~\eqref{eq:boundary}. If $|\Xi_i(c)|>M_*$ there, then $c\in\hat{\mathcal O}_l$ and $P_i(R_c)-P_l(R_c)>2$ for the chart $l$ above, so $u_l(c)-u_i(c)>2\beta-\log M_*>0$, which is impossible. So $|\Xi_i(c)|\le M_*$ at the maximum, which is therefore bounded above independently of the copy, since $|c|<4$. The terms added to $\log|\Xi_i|$ are bounded in both directions, and the proposition follows.
\end{proof}

\needspace{4\baselineskip}
\begin{corollary}\label{cor:distance}
For every $\varepsilon>0$ there is a neighborhood of $y$ in $M$ such that, for all $y'$ in it and all primitive small copies, the hyperbolic distance $\operatorname{dist}_\Omega(\tau(y),\tau(y'))$ is less than $\varepsilon$.
\end{corollary}

\begin{proof}
Otherwise take a sequence of copies and $y'\to y$ along which the distance is at least $\varepsilon$, and put $c=\tau(y')\in N$. The frames of class $y'$ from the first case of \cref{ssec:shapes} converge, after extraction, to a frame of class $y$, by \cref{lem:shapes}. Let $i$ be a chart of the cover of $\mathcal X_y$ whose neighborhood contains it. By \cref{lem:limitchart}, eventually $c\in\mathcal O_i\cap N\subset\hat{\mathcal O}_i$, and $\Psi_i(R_c)\to0$, since $\Psi_i$ vanishes at the limit. Hence $|\pi_\Omega(c)|\le C(y)|\Psi_i(R_c)|\to0$ by \cref{prop:maximum}, whereas the distance is $2\operatorname{artanh}|\pi_\Omega(c)|$.
\end{proof}

\section{The size of primitive copies}\label{sec:size}

We prove \cref{thm:size,cor:mlc}. A primitive copy $N$ has bounded hyperbolic diameter in the domain $\Omega$ of \cref{sec:maximum} (\cref{lem:domain}). Since $|B'(a)|=1/(2r)$ (\cref{lem:multiplier}), Schwarz's lemma bounds the conformal radius of $\Omega$ at $a$ by a multiple of $r$, and Koebe's theorem puts $N$ in $D(a,Cr)$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:domain}
There is an absolute $k$ such that every primitive small copy $N$ has hyperbolic diameter at most $2k$ in the domain $\Omega$ of \cref{sec:maximum}.
\end{lemma}

\begin{proof}
The set $Y=M\setminus\mathbb D_{1/8}$ is compact and connected: $\overline{\mathbb D}_{1/4}\subset M$, since $f_c$ maps $\mathbb D_{1/2}$ into itself for $|c|<1/4$, and a separation of $Y$ would leave the circle $|c|=1/8$ on one side, which with the closed disk would separate $M$. By \cref{cor:distance} with $\varepsilon=1$, applied at each point of $Y$, and by compactness, there are points $y_1,\dots,y_k\in Y$ and relatively open sets $Y_1,\dots,Y_k$ that cover $Y$, with $y_m\in Y_m$, such that, for every primitive small copy $N$ and every $m$, the set $\tau(Y_m)$ has hyperbolic diameter at most $2$ in $\Omega$. We fix these choices; they do not depend on $N$.

Since $Y$ is connected, so is the graph of intersections of the $Y_m$, and
\begin{equation}\label{eq:hypdiam}
\operatorname{diam}_\Omega\tau(Y)\le2k.
\end{equation}
The rest of $N$ lies in $\tau(\overline{\mathbb D}_{1/8})$, the closed Jordan domain bounded by the image of the circle $|y|=1/8$, which is a curve in $\tau(Y)$. Under a Riemann map of $\Omega$ that sends a point $c$ to $0$, the closed hyperbolic balls about $c$ become closed Euclidean disks about $0$, so such a ball contains the interior of every Jordan curve in it. The ball of radius $2k$ about a point of $\tau(Y)$ contains $\tau(Y)$ by~\eqref{eq:hypdiam}, hence all of $N$. Therefore the ball of radius $2k$ about any point of $N$ contains $\tau(Y)$, and again all of $N$.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:multiplier}
Let $N$ be a primitive small copy of $M$, $H$ its main hyperbolic component, $a$ the center of $H$, and $\rho(c)$ the multiplier of the attracting cycle of $f_c$ for $c\in H$. Then $H\subset N$, the map $\rho\colon H\to\mathbb D$ is conformal with $\rho(a)=0$, and $\rho'(a)=2B'(a)$. So the conformal radius $r$ of $H$ at $a$ satisfies $1/r=2|B'(a)|$.
\end{lemma}

\begin{proof}
The map $\rho\colon H\to\mathbb D$ is conformal by \cite[Theorem~6.5]{Mil00}, and $\rho(a)=0$. By \cite[\S5.1]{Lyu99}, tuning maps the interior of the main cardioid onto $H$, so $H\subset N$.

To compute $\rho'(a)$ we use the $A$-coordinate. Since $a\in X_p$ by \cref{lem:copylift}, $A\ne0$ near $a$, and $R_c(Z)=B(c)+Z^2+O(Z^4)$ with coefficients holomorphic in $c$. At $c=a$ we have $B(a)=0$, and $0$ is a fixed point of $R_a$ with multiplier $0$. So for $c$ near $a$ the map $R_c$ has a fixed point $Z_0(c)$ near $0$, holomorphic in $c$ with $Z_0(a)=0$, and it corresponds to a point of the attracting cycle of $f_c$. From
\[
Z_0=B+Z_0^2+O(Z_0^4),\qquad\rho=R_c'(Z_0)=2Z_0+O(Z_0^3)
\]
we get $Z_0'(a)=B'(a)$ and $\rho'(a)=2Z_0'(a)=2B'(a)$. The inverse of $\rho$ maps $\mathbb D$ conformally onto $H$ and $0$ to $a$, so $r=1/|\rho'(a)|$.
\end{proof}

From $B=Az_p$ and $z_p(a)=0$ we get $B'(a)=A(a)z_p'(a)$. Here $A(a)=\Lambda$, and differentiating $z_{j+1}=z_j^2+c$ gives $z_p'(a)=\Lambda\bigl(1+\sum_{0<j<p}1/(2z_1\cdots2z_j)\bigr)$, so $1/r=2|B'(a)|$ is~\eqref{eq:scale}.

\begin{proof}[Proof of \cref{thm:size}]
\emph{The inclusions.} By Koebe's quarter theorem for $\rho^{-1}\colon\mathbb D\to H$ and by \cref{lem:multiplier}, $D(a,r/4)\subset H\subset N$. For the last inclusion let $L$, $k$ and $\Omega$ be as in \cref{sec:maximum,lem:domain}, and let $\omega\colon\mathbb D\to\Omega$ be conformal with $\omega(0)=a$. The function $B\circ\omega/L$ maps $\mathbb D$ into itself and vanishes at $0$, so $|\omega'(0)|\le L/|B'(a)|=2Lr$ by Schwarz's lemma. Since $N$ has hyperbolic diameter at most $2k$ in $\Omega$, it lies in $\omega(\{|t|\le t_0\})$ with $t_0=\tanh k$, the curvature being $-1$, and Koebe's growth theorem gives
\[
|c-a|\le\frac{t_0}{(1-t_0)^2}\,|\omega'(0)|\le\frac{2Lt_0}{(1-t_0)^2}\,r\qquad(c\in N).
\]
So $N\subset D(a,Cr)$ with the absolute constant $C=1+2Lt_0/(1-t_0)^2$. Finally $\operatorname{diam}N\le2Cr$ and $\operatorname{diam}H\ge r/2$, so $\operatorname{diam}N\le4C\operatorname{diam}H$.

\emph{The sum.} A small copy is determined by its main component, and distinct hyperbolic components are disjoint. So the disks $D(a,r/4)$ of all primitive copies are pairwise disjoint. They lie in $M$, hence in the disk of radius $2$ about $0$, and comparing areas we get $\sum r^2\le64$ and
\[
\sum(\operatorname{diam}N)^2\le4C^2\sum r^2\le256C^2.
\]

\emph{The decay.} Let $N_0\supsetneq N_1\supsetneq\cdots$ be primitive copies, with centers $a_j$, conformal radii $r_j$ and diameters $d_j$. For $i\ge j$ the disks $D(a_i,r_i/4)$ are pairwise disjoint and lie in $N_j$, which lies in a closed disk of radius $d_j$. Comparing areas again, we get $\sum_{i\ge j}r_i^2\le16d_j^2$, so the sums $S_j=\sum_{i\ge j}d_i^2$ satisfy
\[
d_j^2\le S_j\le4C^2\sum_{i\ge j}r_i^2\le64C^2d_j^2.
\]
Hence $S_{j+1}=S_j-d_j^2\le\lambda^2S_j$ with $\lambda=(1-1/(64C^2))^{1/2}$, and
\[
d_{j+l}^2\le S_{j+l}\le\lambda^{2l}S_j\le64C^2\lambda^{2l}d_j^2,
\]
that is, $d_{j+l}\le8C\lambda^ld_j$.
\end{proof}

\begin{proof}[Proof of \cref{cor:mlc}]
Let $N_0\supsetneq N_1\supsetneq\cdots$ be the copies of the primitive levels of $c$. By the decay in \cref{thm:size} their diameters tend to $0$, so the small copies containing $c$, which are nested, shrink to $c$. In particular they meet only in $c$, and $M$ is locally connected at $c$ by \cref{lem:nest}.

For the area, each of these parameters lies in infinitely many primitive copies. There are countably many primitive copies, since for each $p$ their centers are zeros of the nonconstant polynomial $z_p$. A copy $N$ has area at most $\pi(\operatorname{diam}N)^2$, and the sum of these bounds over all primitive copies is finite. So by the Borel--Cantelli lemma the set of points in infinitely many primitive copies has zero area.
\end{proof}

\appendix

\section{The marking, the model and measurability}\label{app:marking}

Kahn leaves the proof of his form of the first assertion of \cref{thm:marking} to the reader, suggesting a comparison of the Yoccoz puzzles of the polynomial and of its superstable model, or Thurston's theorem \cite[\S4.1]{Kah06}. \Crefrange{ssec:iterimm}{ssec:graphcopy} prove the theorem by the first route, with the puzzles in \cref{ssec:modelfacts,ssec:graphcopy}. For the proof of \cref{thm:marking} let $F=(i,f)\colon U'\to U$ be primitively renormalizable with period $p$, with filled Julia set $K$, $K'=i^{-1}(K)=f^{-1}(K)$ and cycle $\mathcal K=K_0\cup\dots\cup K_{p-1}$, and let $P(z)=z^2+c_\circ$, $O$ and $D=D_0\cup\dots\cup D_{p-1}$ be as in \cref{ssec:model}. All homeomorphisms preserve orientation. For a disk or plane $X$ and a compact set $Z\subset X$ with finitely many components, each a full continuum, the surface $X\setminus Z$ has an end for each component of $Z$ and an outer end, and we require homeomorphisms between such surfaces to map outer ends to outer ends. Since $\mathcal K\subset K$ (\cref{ssec:reduction}) and $f(i^{-1}(\mathcal K)\cap K')=\mathcal K$, we have $i^{-1}(\mathcal K)\subset f^{-1}(\mathcal K)$, so $i$ maps $U'\setminus f^{-1}(\mathcal K)$ into $U\setminus\mathcal K$.

\subsection{The iterated immersions}\label{ssec:iterimm}

Let $n\ge1$. The set $\iota_n^{-1}(K)$ is compact and connected (\cref{ssec:psiql}), and $\iota_n$ maps it bijectively onto $K$ and is injective on a neighborhood of it. Indeed $\iota_n(\iota_n^{-1}(K))$ is open and closed in $K$, since $\iota_n$ is a local homeomorphism and $\iota_n^{-1}(K)$ is compact, so it equals $K$. Let $\mathcal N$ be a relatively compact neighborhood of $\iota_n^{-1}(K)$ whose boundary misses $\iota_n^{-1}(K)$, and $V$ a Jordan disk about $K$ that misses the compact set $\iota_n(\partial\mathcal N)$. Then $\iota_n\colon\mathcal N\cap\iota_n^{-1}(V)\to V$ is proper, so each component of $\mathcal N\cap\iota_n^{-1}(V)$ is mapped homeomorphically onto $V$ and meets $\iota_n^{-1}(K)$; as $\iota_n^{-1}(K)$ is connected, there is only one. Choose a closed Jordan disk $E\subset\mathcal N\cap\iota_n^{-1}(V)$ with $\iota_n^{-1}(K)\subset\operatorname{int}E$. Then $\iota_n(E)$ is a closed Jordan disk with $K$ in its interior, and $U_n\setminus\operatorname{int}E$ and $U\setminus\iota_n(\operatorname{int}E)$ are half-open annuli; extending the boundary map across them gives a homeomorphism $\Phi_n\colon U_n\to U$ equal to $\iota_n$ on $E$. As $\iota_n^{-1}(\mathcal K)\subset\iota_n^{-1}(K)$, we get $\Phi_n(\iota_n^{-1}(\mathcal K))=\mathcal K$ and $\Phi_n^{-1}(\mathcal K)=\iota_n^{-1}(\mathcal K)$. Let $r_s$, $0\le s\le1$, be the deformation of $U_n$ that fixes $E$ and maps $(\theta,t)$ to $(\theta,(1-s)t)$ in a parametrization $\partial E\times[0,1)$ of $U_n\setminus\operatorname{int}E$. The maps $\iota_n\circ r_s$, followed by $\Phi_n\circ r_{1-s}$, form a homotopy from $\iota_n$ to $\Phi_n$ that is stationary on $E$. For $x\notin\iota_n^{-1}(\mathcal K)$ its values avoid $\mathcal K$: if $r_s(x)\in E$, then $r_s(x)$ is $x$ or lies on $\partial E$, and both maps take the value $\iota_n(r_s(x))\notin\mathcal K$; otherwise $r_s(x)\notin\iota_n^{-1}(K)$, which contains $\iota_n^{-1}(\mathcal K)=\Phi_n^{-1}(\mathcal K)$. This is the second assertion of \cref{thm:marking}.

\emph{Proof of \cref{lem:filling}.} The map $h_{n,t}$ need not extend over the filled sets, since it may twist without limit near their boundaries, so we change it near them. The homotopy from $h_{n,t}$ to $h_{n,0}$ carries peripheral loops of the holes that survive in $U_n^0$ to peripheral loops, and those of the other holes to null loops. In a collar of each filled component of $P^{-t}(D)$ choose a Jordan curve. Its image is a Jordan curve that is null-homotopic in $U_n^0$, so it bounds a closed disk there, which contains the corresponding filled set. Inside the curve we replace $h_{n,t}$ by a homeomorphism between the two closed disks that extends it on the curve, which exists by the Schoenflies theorem. The result is a homeomorphism $\mathbb C\setminus D\to U_n^0$ that agrees with $h_{n,t}$ outside the collars. It carries every arc to the same arc as $h_{n,0}$ does, although the homotopy need not be proper. Indeed, the fundamental group of the surface outside the collars maps onto that of the filled surface, so the new map and $h_{n,0}$ induce the same isomorphism of fundamental groups up to conjugation. An arc is given by the two boundary components of the universal cover that a lift of it joins, up to deck transformations, and each of these is determined by its stabilizer, which is generated by a peripheral loop, since $\chi(\mathbb C\setminus D)=1-p<0$.

\emph{Proof of \cref{lem:iterates}.} It suffices to treat $n=2$ and the pair $(i_1,f_1)$, and then to induct. A point $(x,y)\in U_2$ has $i(i_1(x,y))=i(y)\in K_j$ if and only if $y\in K'_j$, and then $i(x)=f(y)\in K_{j+1}$, so $x\in K'_{j+1}$ is determined by $y$. Hence $i_1^{-1}(K'_j)$ is mapped bijectively onto $K'_j$ by $i_1$ and onto $K_j$ by $i\circ i_1$, and $f_1$ maps it onto $K'_{j+1}$. For $j\ne0$ it does so injectively, since $f$ is injective on $K'_j$, hence homeomorphically.
Each $K'_j$ is full in $U'$, since $i$ maps a neighborhood $C$ of $K'_j$ homeomorphically onto a Jordan disk about $K_j$, so $C\setminus K'_j$ is connected and meets every component of $U'\setminus K'_j$. The critical points of $f_1$ are the points $(x,c)$ with $c$ the critical point of $f$ and $i(x)=f(c)\in K_1$, so there is exactly one, and it lies in $i_1^{-1}(K'_0)$. As $f_1$ is proper and open, each component of $U_2$ maps onto $U'$ and so contains this point, the only point over $x$; hence $U_2$ is connected, and by the Riemann--Hurwitz formula it is a disk. Finally $f_1^{-1}(K'_1)$ consists of the points with $x\in K'_1$, that is, with $f(y)\in K_1$, that is, with $y\in K'_0$; so it equals $i_1^{-1}(K'_0)$. The critical values of $f^n$ are images of critical points of the $f_k$, which lie in the cycles, and $f_k$ maps the cycle of $(i_{k+1},f_{k+1})$ into that of $(i_k,f_k)$.

\subsection{Reduction to quadratic polynomials}\label{ssec:reduction}

Let $F_W=f\circ(i|_{W'})^{-1}\colon i(W')\to W$ be Kahn's quadratic-like restriction about $K$, where $W\subset U$ is a disk about $K$, $W'=f^{-1}(W)$, $i$ is injective on $W'$ and $\overline{i(W')}\subset W$ \cite[Theorem~7.3 and its proof]{Kah06}. A quadratic-like restriction of $F$ that exhibits its renormalizability has the form $F_V=f\circ(i|_{V'})^{-1}\colon i(V')\to V$, with $i$ injective on $V'$ and $f\colon V'\to V$ proper of degree two, so that $V'=f^{-1}(V)$. We show that it has filled Julia set $K$ and agrees with $F_W$ near $K$. The critical point $c_f$ of $f$ lies in $K'$, since otherwise $f$ would be a trivial double cover over a disk about $K$ and $K'$ would be disconnected. For $w\in V$ we have $F_V^{-1}(w)=i(f^{-1}(w))$, and likewise for $F_W$ on $W$; so $u=i(c_f)\in K$ is the critical point of both maps, and both have the backward orbit $O^-(u)$ of $u$ obtained by applying $w\mapsto i(f^{-1}(w))$ repeatedly, which lies in $K$, as $i(f^{-1}(K))=K$. The filled Julia set $K(F_V)$ of $F_V$ is connected, so it contains $u$, and $K$ lies in the filled Julia set $K(F_W)$, as $F_W(K)=K$; so $O^-(u)$ lies in both. Moreover $F_V(u)=F_W(u)=f(c_f)$ lies in a small filled Julia set of $F_V$ other than the central one, as $p\ge2$, so $u$ is not fixed. Straightening carries $u$ to the critical point $0$ of a quadratic polynomial other than $z^2$, a point that is not exceptional \cite[Lemma~3.6]{Mil90}, so the closure of its backward orbit contains the Julia set \cite[Lemma~3.7]{Mil90}. Hence $\overline{O^-(u)}$ contains the Julia sets of $F_V$ and of $F_W$, and as filled Julia sets are full, $K(F_V)$ and $K(F_W)$ both equal the union of $\overline{O^-(u)}$ and the bounded components of its complement, which lies in $K$ as $K$ is full. With $K\subset K(F_W)$ we get $K(F_V)=K(F_W)=K$, and the small filled Julia sets of $F_V$ lie in $K$. Finally $(i|_{V'})^{-1}$ and $(i|_{W'})^{-1}$ both map $K$ into $i^{-1}(K)=K'$, on which $i$ is injective, so they agree on $K$ and hence near $K$, and $F_V=F_W$ near $K$.

Renormalizability with period $p$ and the small filled Julia sets therefore depend only on the germ of $F$ at $K$ \cite[Theorems~5.7 and~7.1]{McM94}, and we may take $F_W$ for the quadratic-like restriction of $F$. By the straightening theorem \cite[Theorem~5.7]{McM94} there are a parameter $c_1$ and a quasiconformal map $\varphi$ from a neighborhood of $K$ onto a neighborhood of $K(f_{c_1})$ with $\varphi\circ F_W=f_{c_1}\circ\varphi$ near $K$. Then $f_{c_1}$ is renormalizable with period $p$, with small filled Julia sets $K_j(c_1)=\varphi(K_j)$, pairwise disjoint, and $c_1$ lies in the copy $M'$ of period $p$ of \cref{ssec:model}, with center $c_\circ$. Since these sets are pairwise disjoint at this one parameter, the copy $M'$ is primitive (\cref{rem:satellite}). For any $c\in M'$ we write $\mathcal K(c)=K_0(c)\cup\dots\cup K_{p-1}(c)$ for the union of the small filled Julia sets of period $p$ of $f_c$, with $f_c^j(0)\in K_j(c)$. As $M'$ is primitive, they are pairwise disjoint at every such $c$ (\cref{lem:copylevels}).

\needspace{4\baselineskip}
\begin{proposition}\label{prop:polymarking}
Let $c$ be any parameter of $M'$. There are homeomorphisms $h^0\colon\mathbb C\setminus D\to\mathbb C\setminus\mathcal K(c)$, mapping the end of $D_j$ to that of $K_j(c)$, and ${h^1\colon\mathbb C\setminus P^{-1}(D)\to\mathbb C\setminus f_c^{-1}(\mathcal K(c))}$ with $f_c\circ h^1=h^0\circ P$ and $h^1\simeq h^0$ on $\mathbb C\setminus P^{-1}(D)$, as maps into $\mathbb C\setminus\mathcal K(c)$.
\end{proposition}

We first derive \cref{thm:marking}. Let $G$ be the Green function of $f_{c_1}$, and choose ${\varepsilon>0}$ so small that $\varphi$ conjugates $F_W$ to $f_{c_1}$ on $\varphi^{-1}(E_1)\subset i(W')$, where $E_0=\{G\le\varepsilon\}$ and ${E_1=f_{c_1}^{-1}(E_0)=\{G\le\varepsilon/2\}}$ are closed Jordan disks in the range of $\varphi$. Let ${J_0\colon\mathbb C\to U}$ be a homeomorphism equal to $\varphi^{-1}$ on $E_0$, obtained by extending across the half-open annuli $\mathbb C\setminus\operatorname{int}E_0$ and $U\setminus\varphi^{-1}(\operatorname{int}E_0)$, and put $J_1=(i|_{W'})^{-1}\circ\varphi^{-1}$ on $E_1$. Then ${f\circ J_1=F_W\circ\varphi^{-1}=J_0\circ f_{c_1}}$ on $E_1$, so $f$ maps $J_1(E_1)$ onto $J_0(E_0)$ with degree two; as $f$ has degree two, $J_1(E_1)=f^{-1}(J_0(E_0))$ and contains the critical point of $f$, and $f$ restricts to a double covering of the half-open annulus $U\setminus J_0(\operatorname{int}E_0)$ by $U'\setminus J_1(\operatorname{int}E_1)$. So does $J_0\circ f_{c_1}$, from $\mathbb C\setminus\operatorname{int}E_1$, and its lift through $f$ that agrees with $J_1$ at one point of $\partial E_1$ agrees with $J_1$ on $\partial E_1$ and is a homeomorphism. This extends $J_1$ to a homeomorphism $J_1\colon\mathbb C\to U'$ with
\[
f\circ J_1=J_0\circ f_{c_1}\ \text{ on }\mathbb C,\qquad i\circ J_1=J_0\ \text{ on }E_1 .
\]
Since $J_0(\mathcal K(c_1))=\mathcal K$, we get $J_1(f_{c_1}^{-1}(\mathcal K(c_1)))=f^{-1}(\mathcal K)$. Collapsing $\mathbb C\setminus\operatorname{int}E_1$ onto $\partial E_1$ as in \cref{ssec:iterimm}, the maps $i\circ J_1\circ r_s$ followed by $J_0\circ r_{1-s}$ give $i\circ J_1\simeq J_0$ as maps $\mathbb C\setminus\mathcal K(c_1)\to U\setminus\mathcal K$; the values avoid $\mathcal K$ because $J_0^{-1}(\mathcal K)=\mathcal K(c_1)\subset\operatorname{int}E_1$ and $i^{-1}(\mathcal K)\subset K'=J_1(K(f_{c_1}))\subset J_1(\operatorname{int}E_1)$. With $h^0,h^1$ from \cref{prop:polymarking} at $c=c_1$ put
\[
h=J_0\circ h^0\colon\mathbb C\setminus D\to U\setminus\mathcal K,\qquad \tilde h=J_1\circ h^1\colon\mathbb C\setminus P^{-1}(D)\to U'\setminus f^{-1}(\mathcal K).
\]
Then $f\circ\tilde h=J_0\circ f_{c_1}\circ h^1=J_0\circ h^0\circ P=h\circ P$, and $i\circ\tilde h=i\circ J_1\circ h^1\simeq J_0\circ h^1\simeq J_0\circ h^0=h$ as maps into $U\setminus\mathcal K$. This is the first assertion of \cref{thm:marking}.

\emph{Proof of \cref{lem:planarmarking}.} The first conclusion of \cref{thm:marking} for $f\colon f^{-n-1}(U)\to f^{-n}(U)$ follows by the derivation above, with $f$ in place of $f_{c_1}$, the identity in place of $\varphi$, and a closed Jordan disk $E_0$ in $f^{-n}(U)$ containing the closure of $f^{-n-1}(U)$ in its interior, which exists because $f^{-1}(U)\Subset U$ and compact containment persists under proper pullback; then $E_1=f^{-1}(E_0)$ lies inside $E_0$. The second follows by the argument of \cref{ssec:iterimm}.

\subsection{The model}\label{ssec:modelfacts}

The postcritical set of $P$ is $O$. So $O$ is the only non-repelling cycle of $P$, and the bounded Fatou components of $P$ are the components of $P^{-n}(\operatorname{int}D)$, $n\ge0$ \cite[Theorem~3.2 and Corollary~3.7]{McM94}. Since $P$ is hyperbolic, $K(P)$ is locally connected \cite[Theorem~17.5]{Mil90}, so its external rays land and depend continuously on the angle \cite[Corollary~17.4]{Mil90}. Hence each bounded Fatou component $V$ is a Jordan domain, and each component of $K(P)\setminus\overline V$ has closure meeting $\overline V$ in one point \cite[Lemma~4.6]{Mil00}. Its internal rays are the preimages of radii under the iterate of $P$ that maps $V$ univalently onto some $\operatorname{int}D_j$, followed by a B\"ottcher coordinate of $P^p$ on $\operatorname{int}D_j$; $P$ maps internal rays to internal rays.

An arc in $K(P)$ is \emph{regulated} if its intersection with the closure of every bounded Fatou component lies in the union of two internal rays. Any two points $x,z\in K(P)$ are joined by a unique regulated arc $[x,z]$, with $[x,x]=\{x\}$ \cite[Expos\'e~II, Proposition~6]{DH84}; subarcs of regulated arcs are regulated, so $[x,z]\cap[x',z']$ is empty, a point or an arc. An arc in $K(P)$ meets each closure $\overline V$ in a connected set, since a path leaving $\overline V$ and returning stays in one component of $K(P)\setminus\overline V$, whose closure meets $\overline V$ in a single point. A Jordan curve in $K(P)$ bounds a domain in the interior of $K(P)$, hence in one Fatou component $V$, so it lies in $\overline V$.

\begin{lemma}\label{lem:regulated}
Let $x,z\in K(P)$.
\begin{enumerate}
\item\label{it:regsep} Every arc in $K(P)$ from $x$ to $z$ contains $[x,z]\cap J(P)$. Hence a point $w\in J(P)$ of $[x,z]\setminus\{x,z\}$ separates $x$ from $z$ in $K(P)$.
\item\label{it:regmap} If $0\notin[x,z]\setminus\{x,z\}$, then $P$ maps $[x,z]$ homeomorphically onto $[P(x),P(z)]$.
\item\label{it:regtree} For a non-empty finite set $X\subset K(P)$, the union $[X]$ of the arcs $[x,z]$, $x,z\in X$, is a finite tree containing $[a,b]$ for all $a,b\in[X]$, the regulated hull of $X$ \cite[Expos\'e~II, Proposition~7]{DH84}.
\end{enumerate}
\end{lemma}

\begin{proof}
\cref{it:regsep} Let $\alpha$ be an arc from $x$ to $z$ and $w\in[x,z]\cap J(P)$ a point not on $\alpha$. The maximal subarc $\beta=[a,b]$ of $[x,z]$ containing $w$ with no interior point on $\alpha$ has $a,b\in\alpha$, and $\beta$ with the subarc of $\alpha$ from $a$ to $b$ is a Jordan curve in $K(P)$. As above it lies in the closure of one Fatou component $V$, so $\beta$ lies in a union of at most two internal rays of $V$, which meets $\partial V$ only at its endpoints; but $w\in\partial V$ is an interior point of $\beta$. The second statement follows, since the components of $K(P)\setminus\{w\}$ are open and arcwise connected, $K(P)$ being a locally connected continuum.

\cref{it:regmap} If $P(a)=P(b)$ for $a\ne b$ in $[x,z]$, then $b=-a$, and $[a,b]$ is regulated. The map $w\mapsto-w$ permutes the bounded Fatou components and their internal rays, since $P(-w)=P(w)$ and on $\operatorname{int}D_0$ the symmetry fixes $0$ and is a rotation in the Böttcher coordinate. Thus by uniqueness $[a,b]$ is invariant under $w\mapsto-w$, which reverses it; its fixed point $0$ is then an interior point of $[a,b]\subset[x,z]$. So $P$ is injective on $[x,z]$. It maps closures of Fatou components to closures of Fatou components and internal rays to internal rays, and $P([x,z])$ meets each $\overline V$ in a connected subset of finitely many internal rays that is an arc, hence of two of them. Hence $P([x,z])$ is regulated, and it is $[P(x),P(z)]$.

\cref{it:regtree} Two arcs $[x,z]$ and $[x',z']$ meet in a point, an arc or not at all, so $[X]$ is a finite union of arcs; it contains no Jordan curve, as such a curve would lie in some $\overline V$ and in finitely many internal rays of $V$. For $a,b\in[X]$ the arc from $a$ to $b$ in $[X]$ meets each $\overline V$ in a connected subset of finitely many internal rays that is an arc, so it is regulated and equals $[a,b]$.
\end{proof}

\emph{Invariance of the tree.} Write $o_j=P^j(0)$ and $[O]$ for the union of the arcs $[o_i,o_j]$, so that $\mathcal T=D\cup[O]$. By \cref{lem:regulated}\cref{it:regtree}, $[O]$ is a finite tree containing the regulated arc between any two of its points, so for each $k$ it is the union of the arcs $[o_k,o_j]$, $0\le j<p$. As $0=o_0$ is an endpoint of $[0,o_j]$, \cref{lem:regulated}\cref{it:regmap} gives $P([0,o_j])=[o_1,o_{j+1}]$, so $P([O])$ is the union of the arcs $[o_1,o_j]$, which is $[O]$. With $P(D_j)=D_{j+1}$ this gives $P(\mathcal T)=\mathcal T$.

A \emph{star} of $P$ is the union of a point $v\in J(P)$ with all external rays landing at $v$, when there are at least two of them and finitely many. The complementary components of a star are its \emph{sectors}. If $x,z\in K(P)\setminus\{v\}$ lie in different components of $K(P)\setminus\{v\}$, they lie in different sectors \cite[Corollary~6.7]{McM94}. We call a star \emph{short} if its vertex $v$ is mapped by some iterate of $P$ to a periodic point $y$ of period a proper divisor of $p$, at which rays of period less than $p$ land. The short stars separate the points of $O$ (\cref{lem:separation}), and over the whole copy their periodic rays land at repelling periodic points (\cref{lem:shortrays}) and their other rays at iterated preimages of these, all outside $\mathcal K(c)$, so they cut out the faces of \cref{lem:faces}. By \cite[Theorem~6.8]{McM94} all rays at such $y$ are periodic with one period, and $P$ maps the star at $y$ onto the star at $P(y)$, preserving the cyclic order of the rays \cite[Lemmas~2.1 and~2.3(2)]{Mil00}. If $P^k(v)=y$, then $v\ne0$ is not critical for $P^k$, so the star at $v$ consists of the rays mapped to those at $y$, and $P^{-1}(S)$ is the union of one or two short stars for every short star $S$. No vertex of a short star lies in $D$: periodic points on $\partial D_j$ have period divisible by $p$, and $O$ is the only cycle in $\operatorname{int}D$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:stars}
A finite union of pairwise disjoint stars separates two points only if one of the stars does.
\end{lemma}

\begin{proof}
Insert the stars one at a time. A new star $S$ with vertex $v$ lies in one complementary component $F$ of the stars inserted before it, which is simply connected, since these stars together with $\infty$ form a connected closed subset of the Riemann sphere. Inserting $S$ splits $F$ into its intersections with the sectors of $S$, and each of these is connected: a sector is bounded by two rays of $S$ adjacent in the cyclic order, which together with $v$ form a cross-cut of $F$ in the Riemann sphere with both ends at $\infty$, and this cross-cut divides $F$ into two domains, one of which is the intersection of $F$ with the sector. The other complementary components are unchanged. So, by induction, two points that lie in one sector of each star lie in one complementary component of the union.
\end{proof}

We say that two points of $O$ are \emph{separated} if some short star separates them.

\begin{lemma}\label{lem:separation}
Any two distinct points of $O$ are separated.
\end{lemma}

Compare the puzzles of \cite[Proposition~3.2 and Corollary~3.6]{Lyu97} for prime copies and the sketch in \cite[\S31.9]{LyuBook} for deeper levels.

\begin{proof}
If a short star $S$ separates $o_{i+1}$ from $o_{j+1}$, then $P^{-1}(S)$ separates $o_i$ from $o_j$, since a path avoiding $P^{-1}(S)$ maps to a path avoiding $S$; so one of the stars in $P^{-1}(S)$ does (\cref{lem:stars}). Hence the relation ``not separated'' is invariant under $j\mapsto j+1$, and the class of $o_0$ is $\{o_j:r\mid j\}$ for a divisor $r$ of $p$, the classes being the residues modulo $r$. Suppose that $r<p$, let $O_k=\{o_j:j\equiv k\bmod r\}$, and let $[O_k]$ be its regulated hull, a finite tree by \cref{lem:regulated}.

No vertex $v$ of a short star lies in $[O_k]$: it would lie on some $[x,z]$ with $x,z$ in the class of $o_k$, and $v\ne x,z$ as $v\in J(P)$, so $v$ would separate $x$ from $z$ in $K(P)$ by \cref{lem:regulated}\cref{it:regsep}, and the star at $v$ would separate them. So $[O_k]$ lies in one sector of each short star. For $k\not\equiv0$ a star separating $o_k$ from $o_0$ shows that $0\notin[O_k]$. By \cref{lem:regulated}\cref{it:regmap}, after splitting at $0$ the arcs of $[O_0]$ through $0$, we get $P([O_k])\subset[O_{k+1}]$ for all $k$, so $P^r([O_0])\subset[O_0]$, and $P^r$ has a fixed point $y\in[O_0]$, as finite trees have the fixed point property. The point $y$ is not in a Fatou component $V$: otherwise $P^r(V)=V$, so $V=\operatorname{int}D_j$ for some $j$, while $P^r(D_j)=D_{j+r}\ne D_j$. Thus $y\in J(P)$ is repelling, and it lies on some $[x,z]$ with $x,z$ in the class of $o_0$ and $y\ne x,z$. By \cref{lem:regulated}\cref{it:regsep} it separates $x$ from $z$, so at least two rays land at $y$ \cite[Theorem~6.6]{McM94}, finitely many \cite[Corollary~6.9]{McM94}, and $P^r$ permutes them as a rotation, of some order $s$, and so permutes the sectors at $y$.

Let $W_0$ be a sector at $y$ containing a point of the class of $o_0$, and $x'\in W_0$ such a point with no other one on $[y,x']$. The images of $[y,x']$ under $P,\dots,P^{r-1}$ lie in $[O_1],\dots,[O_{r-1}]$, which avoid $0$, and $0\notin[y,x']\setminus\{x'\}$. By \cref{lem:regulated}\cref{it:regmap}, $P^r$ maps $[y,x']$ homeomorphically onto $[y,P^r(x')]$. This arc minus $y$ is connected and misses the star at $y$, so it lies in the image sector $W_1$ of $W_0$, which therefore contains the point $P^r(x')$ of the class of $o_0$. By induction all $s$ sectors $W_t$, the images of $W_0$ under the powers of the rotation, contain such points, so $s\le p/r$.

Suppose that $s=p/r$. Then $W_t$ contains exactly one point $x_t$ of the class of $o_0$, no other one lies on $[y,x_t]$, and $P^r$ maps $[y,x_t]$ homeomorphically onto $[y,x_{t+1}]$. So $P^p$ maps $\gamma=[y,x_0]$ homeomorphically onto itself, fixing $y$ and $x_0$. Let $D_j\ni x_0$. The arc $\gamma$ meets $D_j$ in an internal ray from a point $e\in\partial D_j$ to $x_0$, and $P^p(e)=e$. The fixed points of $P^p$ on $\gamma$ are finitely many, and those other than $x_0$ are repelling, so near each of them $P^p$ moves the points of $\gamma$ away from it on both sides: a point moving towards such a fixed point $w$ with no fixed point in between would converge to $w$ under $P^p$, against $|P^p(z)-w|>|z-w|$ near $w$. Let $w$ be the first fixed point after $y$ on $\gamma$. Between $y$ and $w$ the map $P^p$ moves points away from $y$, hence towards $w$, so $w=x_0$. Thus $e=y$, that is, $y\in\partial D_j$. Since $r<p$, we have $s\ge2$, and the same argument for $W_1$ puts $y$ on the boundary of the disk containing $x_1\ne x_0$, contradicting the disjointness of the $D_j$.

Hence $rs<p$. The period of $y$ divides $r$, a proper divisor of $p$, and the rays at $y$ have period dividing $rs<p$, so the star at $y$ is short. It separates $x$ from $z$, two points of the class of $o_0$, a contradiction. So $r=p$.
\end{proof}

By \cref{lem:separation}, we can choose finitely many short stars separating the points of $O$ in pairs, and let $\mathcal I_0$ be the union of the stars at the periodic points they map to and at the forward orbits of these points; $P(\mathcal I_0)=\mathcal I_0$. Let $m$ be such that every chosen star lies in $\mathcal I^m=\bigcup_{0\le k\le m}P^{-k}(\mathcal I_0)$. Then $P^{-1}(\mathcal I^m)=\mathcal I^{m+1}$, the set $D$ misses $\mathcal I^{m+1}$, and the disks $D_j$ lie in distinct complementary components of $\mathcal I^m$. Let $\Theta^k$ be the finite set of angles of the rays in $\mathcal I^k$.

\subsection{The graph over the copy}\label{ssec:graphcopy}

For $c\in M$ and an angle $\theta$, let $R^\theta_c$ be the external ray of $f_c$ of angle $\theta$.

\begin{lemma}\label{lem:shortrays}
Let $c\in M'$, and let $\theta$ satisfy $2^k\theta\equiv\theta$ for some $0<k<p$. Then $R^\theta_c$ lands at a repelling periodic point of $f_c$ outside $\mathcal K(c)$.
\end{lemma}

\begin{proof}
The ray lands at a repelling or parabolic point $y$ with $f_c^k(y)=y$ \cite[Theorem~6.8]{McM94}. A periodic point $y\in\mathcal K(c)$ with $f_c^k(y)=y$ lies in some $K_j(c)$ and in $f_c^k(K_j(c))=K_{j+k}(c)\ne K_j(c)$, contradicting the disjointness of the $K_j(c)$, which holds at every $c\in M'$ since $M'$ is primitive (\cref{lem:copylevels}). A parabolic $y$ lies in the closure of the critical orbit \cite[Corollary~3.7]{McM94}, which is contained in $\mathcal K(c)$. So $y$ is repelling and $y\notin\mathcal K(c)$.
\end{proof}

A periodic ray landing at a repelling point keeps landing at the continuation of that point for nearby parameters, and the ray with its landing point, parametrized by potential, depends continuously on the parameter; the same holds for a preperiodic landing point whose orbit misses $0$ and ends on a repelling cycle \cite[Lemma~2.2]{Sch00}. Thus rays landing together at a parameter $c_0$ land together at the parameters near $c_0$, while rays landing at distinct points at $c_0$ land at distinct points near $c_0$. The landing points below are of this kind: their orbits end on the repelling cycles of \cref{lem:shortrays}, outside $\mathcal K(c)$, and so miss $0\in\mathcal K(c)$, as $\mathcal K(c)$ is forward invariant.

Let $\mathcal I^k_c$ be the union of the rays $R^\theta_c$, $\theta\in\Theta^k$, with their landing points, and $E_c=\{G_c\le1\}$. For $c\in M'$ the \emph{ray graph} $\mathcal I^k_c\cap E_c$ is the graph of a Yoccoz puzzle, by the following lemma, and faces of $\operatorname{int}E_{c_\circ}\setminus\mathcal I^k_{c_\circ}$ and of $\operatorname{int}E_c\setminus\mathcal I^k_c$ \emph{correspond} if their boundaries do under the matching of points of rays and of $\partial E_{c_\circ}$, $\partial E_c$ by angle and potential.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:faces}
Let $c\in M'$ and $k\le m+1$. The rays $R^\theta_c$, $\theta\in\Theta^k$, land at points outside $\mathcal K(c)$, and the partition of $\Theta^k$ by common landing points is the same as for $P$. The faces of $\operatorname{int}E_c\setminus\mathcal I^k_c$ are Jordan domains, and the matching by angle and potential is a homeomorphism $\mathcal I^k_{c_\circ}\cup\partial E_{c_\circ}\to\mathcal I^k_c\cup\partial E_c$. The face corresponding to the face containing $D_j$ contains $K_j(c)$, and for $j\ne0$ the face corresponding to the face containing $-D_j$ contains $-K_j(c)$.
\end{lemma}

\begin{proof}
It suffices to take $k=m+1$. By \cref{lem:shortrays} and the forward invariance of $\mathcal K(c)$ the rays land at points outside $\mathcal K(c)$, and by the preceding paragraph the partition of $\Theta^{m+1}$ by common landing points is locally constant on $M'$. The copy $M'$ is homeomorphic to $M$ \cite[Theorem~43.1]{LyuBook}, which is connected \cite[Expos\'e~VIII, \S I.3, Corollary~1]{DH84}, \cite[Appendix~A]{Mil00}; so the partition is constant. The stars of the ray graph are pairwise disjoint, each a point joined to the circle $\partial E_c$ by disjoint arcs, so the faces are Jordan domains, determined by the cyclic order of the angles and the partition, and the matching is a homeomorphism. The points $\pm f_c^j(0)$ depend continuously on $c$ and miss $\mathcal I^{m+1}_c$: the vertices are outside $\mathcal K(c)$, the rays outside $K(f_c)$, and the graph is symmetric under $z\mapsto-z$. So the face containing $\pm f_c^j(0)$ corresponds to the face containing $\pm o_j$ for every $c\in M'$, again by connectedness. The set $K_j(c)$ contains $f_c^j(0)$, is connected and misses $\mathcal I^{m+1}_c$, so it lies in the face corresponding to that of $D_j$. For $j\ne0$ the same holds for $-K_j(c)\ni-f_c^j(0)$ and the face of $-D_j$.
\end{proof}

\begin{proof}[Proof of \cref{prop:polymarking}]
Write $\mathcal I=\mathcal I^m$. Let $h^0$ be the identification by angle and potential on $\{G_{c_\circ}\ge1\}$ and on $\mathcal I_{c_\circ}\cap E_{c_\circ}$. On the closure of a face of $\operatorname{int}E_{c_\circ}\setminus\mathcal I_{c_\circ}$ that contains no $D_j$ we extend it to a homeomorphism onto the closure of the corresponding face; on the closure of the face containing $D_j$, minus $D_j$, to a homeomorphism onto the closure of the corresponding face minus $K_j(c)$. In the first case both face closures are closed disks. In the second the corresponding face contains $K_j(c)$ and no other $K_k(c)$, and the two closures with $D_j$ and $K_j(c)$ respectively removed are half-open annuli. This defines $h^0\colon\mathbb C\setminus D\to\mathbb C\setminus\mathcal K(c)$, mapping the end of $D_j$ to that of $K_j(c)$.

The coverings $P\colon\mathbb C\setminus P^{-1}(D)\to\mathbb C\setminus D$ and $f_c\colon\mathbb C\setminus f_c^{-1}(\mathcal K(c))\to\mathbb C\setminus\mathcal K(c)$ have degree two, and a loop lifts to a loop exactly when it winds an even number of times around $D_1$, respectively $K_1(c)$, which contain the critical values. Since $h^0$ maps the end of $D_1$ to that of $K_1(c)$, the map $h^0\circ P$ lifts through $f_c$ to a homeomorphism $h^1$, which we choose to be the identification by angle and potential near $\infty$. Continuing along each ray from $\infty$, $h^1$ is the identification by angle and potential on $\mathcal I^{m+1}_{c_\circ}=P^{-1}(\mathcal I_{c_\circ})$, which contains $\mathcal I_{c_\circ}$, and on $\{G_{c_\circ}\ge1/2\}$. So $h^1$ maps each face of $\operatorname{int}E_{c_\circ}\setminus\mathcal I^{m+1}_{c_\circ}$, minus $P^{-1}(D)$, onto the corresponding face minus $f_c^{-1}(\mathcal K(c))$. It maps the end of $D_j$, a component of $P^{-1}(D_{j+1})$, to the end of $K_j(c)$ or of $-K_j(c)$; for $j\ne0$ the face of $\operatorname{int}E_{c_\circ}\setminus\mathcal I^{m+1}_{c_\circ}$ containing $D_j$ does not contain $-D_j$, since a face containing both would be symmetric, hence would contain $0\in D_0$, while $D_0$ and $D_j$ lie in distinct faces of $\operatorname{int}E_{c_\circ}\setminus\mathcal I_{c_\circ}$. Hence $h^1$ maps the end of $D_j$ to that of $K_j(c)$.

Let $T=(h^0)^{-1}\circ h^1\colon\mathbb C\setminus P^{-1}(D)\to\mathbb C\setminus D$. It is injective, equal to the identity on $\mathcal I_{c_\circ}$ and on $\{G_{c_\circ}\ge1\}$, so it maps each face $Z$ of $\operatorname{int}E_{c_\circ}\setminus\mathcal I_{c_\circ}$, minus $P^{-1}(D)$, into $Z$, and it maps the end of $D_j$ to the end of $D_j$. Let $A=\overline Z\setminus D$, a closed disk or a half-open annulus, and $A'=\overline Z\setminus P^{-1}(D)$. The maps $T|_{A'}$ and the inclusion $A'\to A$ agree on $\partial Z$ and induce the same homomorphism $H_1(A')\to H_1(A)$: a small loop around a component of $P^{-1}(D)$ other than $D_j$ is mapped by both to a loop that bounds in $A$, and a small loop around $D_j$ to a loop around $D_j$ once, positively. If $A$ is a disk, the two maps are homotopic relative to $\partial Z$. If $A\cong S^1\times[0,1)$, write the maps as $(\theta_0,t_0)$ and $(\theta_1,t_1)$; then $\theta_1/\theta_0\colon A'\to S^1$ is $1$ on $\partial Z$ and trivial on $H_1(A')$, so it is $e^{iu}$ with $u\colon A'\to\mathbb R$ vanishing on $\partial Z$, and $(\theta_0e^{isu},(1-s)t_0+st_1)$ is a homotopy relative to $\partial Z$. These homotopies and the identity on $\mathcal I_{c_\circ}\cup\{G_{c_\circ}\ge1\}$ give $T\simeq\mathrm{id}$ as maps $\mathbb C\setminus P^{-1}(D)\to\mathbb C\setminus D$, and so $h^1=h^0\circ T\simeq h^0$ as maps into $\mathbb C\setminus\mathcal K(c)$.
\end{proof}

\subsection{Flags, expansion and distances in the trees}\label{ssec:modelproofs}

We prove \cref{lem:flags,lem:expand}, the shrinking of vertical arcs and~\eqref{eq:cor410}, in the notation of \cref{ssec:trees,ssec:expand}.

\begin{proof}[Proof of \cref{lem:flags}]
$T(\Gamma)$ is connected, since $\Gamma$ is and every edge lies in a block. Suppose that it has a cycle, and let $u$ be a vertex of $\Gamma$ on the cycle and $Q\ne Q'$ the blocks next to $u$ on it. The rest of the cycle leads from $Q$ to $Q'$ and avoids $u$. Consecutive vertices of $\Gamma$ on it lie in a common block, so they are adjacent, and they form an edge path in $\Gamma\setminus u$ from $Q\setminus u$ to $Q'\setminus u$, which is excluded. Hence $T(\Gamma)$ is a tree and the path in the statement is unique; its vertices are distinct, its blocks are distinct, and $v_iv_{i+1}$ is an edge of $Q_i$ because $Q_i$ is complete.

Let $Q(e)$ be the block containing an edge $e$. An edge path $x_0,x_1,\dots,x_n$ in $\Gamma$ unfolds to the edge path $x_0,Q(x_0x_1),x_1,\dots,Q(x_{n-1}x_n),x_n$ of length $2n$ in $T(\Gamma)$. (a) The distance from $v$ to $v'$ in the tree $T(\Gamma)$ is $2q$, and the only edge path of that length between them is the path; so every edge path from $v$ to $v'$ in $\Gamma$ has length at least $q$, with equality only for $(v_0,\dots,v_q)$. (b) Flags lying in distinct blocks are disjoint, as blocks share no edge. Removing the edge $\{v_i,Q_i\}$ disconnects $T(\Gamma)$ and separates $v$ from $v'$, so the unfolding of an edge path from $v$ to $v'$ has two consecutive terms $v_i$ and $Q_i$, in some order. The corresponding edge of the edge path lies in $Q_i$ and has $v_i$ as an endpoint, so it lies in $\Pi_i$.
\end{proof}

\begin{proof}[Proof of \cref{lem:expand}]
The set $P^{-1}(O)$ contains $O$ and has $2p-1>p$ points, and $P\colon\mathbb C\setminus P^{-1}(O)\to\mathbb C\setminus O$ is a covering map; hence $P$ is a local isometry from the hyperbolic metric $\rho_1$ of $\mathbb C\setminus P^{-1}(O)$ to $\rho$. By the Schwarz--Pick lemma for the proper inclusion $\mathbb C\setminus P^{-1}(O)\subset\mathbb C\setminus O$ we have $\rho_1>\rho$ on $\mathbb C\setminus P^{-1}(O)$, so
\[
e(z)=\frac{\rho(P(z))\,|P'(z)|}{\rho(z)}=\frac{\rho_1(z)}{\rho(z)}
\]
is continuous and greater than $1$ on $\mathbb C\setminus P^{-1}(O)$. Since $\rho$ is complete, with a cusp at $\infty$, closed $\rho$-neighborhoods of the compact set $\partial D$ are compact; let $\{|z|\le R\}$ contain the points at $\rho$-distance at most $L$ from $\partial D$. Every point of $\sigma$ is at $\rho$-distance at most $\ell(\sigma)\le L$ from $\sigma(0)$, so $\sigma$ lies in $E=\{|z|\le R\}\setminus\operatorname{int}D$ and $\tilde\sigma$ lies in $P^{-1}(E)$. This set is compact and disjoint from $P^{-1}(\operatorname{int}D)$, which contains $P^{-1}(O)$. With $\lambda^{-1}$ the minimum of $e$ on $P^{-1}(E)$, which is greater than $1$,
\[
\ell(\sigma)=\int_{\tilde\sigma}\rho(P(z))|P'(z)|\,|dz|=\int_{\tilde\sigma}e(z)\rho(z)\,|dz|\ \ge\ \lambda^{-1}\ell(\tilde\sigma).\qedhere
\]
\end{proof}

\emph{Vertical arcs.} To see that $|\beta'|\le\lambda|\beta|$, let $b$ be a representative of $\beta$ with $\ell(\bar b)\le|\beta|+1$, and $b'$ its lift that represents $\beta'$. Since $P(\mathcal T)=\mathcal T$, the last point of $b'$ on $\mathcal T$ is mapped into $\bar b$, so $\bar b'$ is contained in the part of $b'$ that lies over $\bar b$, and $\ell(\bar b')\le\lambda\,\ell(\bar b)$ by \cref{lem:expand}, with $\lambda=\lambda(P,|\beta|+1)$. Now let $\ell(\bar b)$ tend to $|\beta|$.

\emph{The distances~\eqref{eq:cor410}.} Kahn calls his Corollaries~4.9 and~4.10 immediate and gives no derivation \cite[\S4.8]{Kah06}. We give one in three steps, with his Lemma~4.8 as obtained in \cref{ssec:expand} for this $P$.

\emph{Step 1: the matrix.} Kahn's matrix \cite[\S4.8]{Kah06} has an entry for each pair of edges $\gamma,\delta$ of $\mathcal H$, each taken as its aligned representative: the number of components of $\gamma\setminus D^1$ that $P$ maps onto $\delta$. The matrix built in the same way from $P^k$ is its $k$-th power. By Kahn's Lemma~4.8 the rows of the $p$-th power sum to at least $2$, so, the entries being nonnegative, induction on $l$ shows that the rows of the $pl$-th power sum to at least $2^l$, which is Kahn's Corollary~4.9.

\emph{Step 2: an edge of $\mathcal H$ as an edge path in $\mathcal H_{pl}$.} Let $l\ge1$ and let $\gamma$ be an edge of $\mathcal H$ from $v$ to $v'$. As $P(\mathcal T)=\mathcal T$, it lies in $\mathcal T\subset\mathcal T^{pl}$, and by Step~1 the set $\gamma\setminus D^{pl}$ has components $\gamma_0,\dots,\gamma_{n-1}$, in this order along $\gamma$, with $n\ge2^l$. Since $\mathcal T^{pl}$ is simply connected, the closure of each component $X$ of $\mathcal T^{pl}\setminus D^{pl}$ is a finite tree that meets each disk of $D^{pl}$ in at most one point, as for $\mathcal T$ \cite[\S4.2 and Definition~4.3]{Kah06}. Put $u_0=v$ and $u_n=v'$, and for $0<i<n$ let $u_i$ be the disk of $D^{pl}$ that contains the part of $\gamma$ between $\gamma_{i-1}$ and $\gamma_i$, a connected subset of $D^{pl}$. Each $\gamma_i$ lies in one such $X$ and has its ends on $u_i$ and $u_{i+1}$, which are distinct because $\overline X$ meets each of them in one point and $\gamma$ is injective. So $\gamma_i$ represents an edge $e_i$ of $\mathcal H_{pl}$ from $u_i$ to $u_{i+1}$, in the block of $X$, and $(u_0,\dots,u_n)$ is an edge path in $\mathcal H_{pl}$.

\emph{Step 3: the edge path is shortest.} If $\gamma_i$ and $\gamma_{i+1}$ lay in one $X$, both would end at the one point $x$ of $\overline X$ on $u_{i+1}$, and $\gamma$ would pass through $x$ inside the tree $\overline X$; removing $x$ would then disconnect $\overline X$ between the two sides of $\gamma$ at $x$, although both lie in the connected set $X\subset\overline X\setminus\{x\}$. Hence $e_i$ and $e_{i+1}$ lie in distinct blocks, and the unfolding $u_0,Q(e_0),u_1,\dots,Q(e_{n-1}),u_n$ of the edge path in the tree $T(\mathcal H_{pl})$, as in the proof of \cref{lem:flags}, has no backtracking. In a tree such an edge path is a path, so this is the path from $v$ to $v'$, and by \cref{lem:flags}(a) the distance from $v$ to $v'$ in $\mathcal H_{pl}$ is $n\ge2^l$. This proves~\eqref{eq:cor410}.

\subsection{Measurability}\label{ssec:measurable}

\begin{proof}[Proof of \cref{lem:lengtharea}]
The outer $\rho$-area of a set is the infimum of $\int_B\rho^2$ over the Borel sets $B\subset Y$ that contain it. Let $B$ be a Borel set containing the sets $\tilde\ell$, minus the critical points of $\phi$, a discrete set off which $\phi$ is a local homeomorphism. Cover $B$ by countably many open sets $V_k$, each in a chart of $Y$, on which $\phi$ is injective; put $B_k=B\cap V_k\setminus(V_1\cup\dots\cup V_{k-1})$, and let $\psi_k$ be the inverse of $\phi|_{V_k}$, a $\kappa$-quasiconformal map with Jacobian $J_{\psi_k}$ in the chart. In the flat coordinates $(x,y)$ of a canonical rectangle $Q$ let $S=\sum_ks_k$, where $s_k=\mathbf 1_{B_k}(\psi_k)\,\rho(\psi_k)^2J_{\psi_k}$ on $Q\cap\phi(V_k)$ and $s_k=0$ elsewhere on $Q$. By the change of variables for quasiconformal maps, $\int_Qs_k\,dx\,dy$ is the $\rho$-area of $B_k\cap\phi^{-1}(Q)$, so the integrals of $S$ over the disjoint rectangles add up to at most $\int_B\rho^2$.

A quasiconformal map is absolutely continuous on almost every vertical line, and ${|\partial_y\psi_k|^2\le\|D\psi_k\|^2\le\kappa J_{\psi_k}}$ almost everywhere. By Fubini's theorem, for almost every $x$ every $\psi_k$ has these properties on the compact segments of the vertical line at $x$ in $\phi(V_k)$. Fix such an $x$ and a copy of $\ell$ at $x$ in $\mathcal L$. The length of $\tilde\ell$ is the sum of the lengths of its paths. Those that go onto points have length zero, and we remove them from $\tilde\ell$; the remaining paths go onto disjoint portions of $\ell$, countably many, of total flat length at most $1$. Near a point $\gamma(y)\in B_k$ such a path $\gamma$ is $y\mapsto\psi_k(x,y)$, as $V_k$ is open, so it is locally absolutely continuous and $\rho(\gamma)^2|\gamma'|^2\le\kappa s_k(x,y)$ for almost every such $y$. Let $s_\ell(x,y)$ be the term $s_k(x,y)$ with $\psi_k(x,y)\in\tilde\ell\cap B_k$, and $0$ if there is none. By the Cauchy--Schwarz inequality,
\[
L^2\le\Big(\sum_\gamma\int\rho(\gamma)|\gamma'|\,dy\Big)^2\le\sum_\gamma\int\rho(\gamma)^2|\gamma'|^2\,dy\le\kappa\int_0^1s_\ell(x,y)\,dy .
\]
At each height distinct copies of the leaf select distinct terms of $S$, since the sets $\tilde\ell$ are disjoint and a point of $B$ over $(x,y)$ lies in only one $B_k$. So $n(x)L^2\le\kappa\int_0^1S(x,y)\,dy$, where $n(x)$ is the multiplicity of the leaf at $x$. Integrating over $x$ and adding over the rectangles, $L^2$ times the mass of $\mathcal L$ is at most $\kappa\int_B\rho^2$; we take the infimum over $B$.
\end{proof}

\begin{lemma}\label{lem:borel}
The sets of leaves used in \cref{sec:walks,sec:align}, and the parts of their lifts on which we put metrics, are Borel.
\end{lemma}

\begin{proof}
In the flat coordinates $(x,y)$ of a canonical rectangle, with $y$ measured from the start of the leaves, the leaf at $x$ lifts up to a height $H(x)$, and for $0<y<H(x)$ let $\Upsilon(x,y)$ be the point of the lift over $(x,y)$. Local inverses of $\iota$ continue the lifts of nearby leaves, so $H$ is lower semicontinuous, the height $H(x)/2$ of the marked point is a Borel function, and $\Upsilon$ is a homeomorphism of the open set $\{0<y<H(x)\}$ onto an open subset of $U_N$, as $\iota\circ\Upsilon$ is injective. The crossings with $\partial g^{-1}(B)$, and among them the nontransverse ones, form relatively closed subsets of this open set, hence countable unions of compact sets, so the set of leaves discarded for a nontransverse crossing, the projection to the $x$-axis of such a union, is Borel. Near a transverse crossing the crossings form the graph of a continuous function of $x$. Countably many such graphs contain all crossings of the remaining leaves, and therefore the height of the first crossing of a leaf with a given circle above a Borel height, or of the last one below it, is a Borel function on a Borel set. So the ends of $\xi$ and the points where it is cut are given by Borel functions. Between two consecutive crossings the homotopy class of the lift is locally constant in $x$, so the leaves with given crossings and classes form a Borel set, and the parts of their lifts between chosen crossings sweep out Borel sets. The same holds for the lifts to the covering $\Sigma$ of \cref{ssec:galois}, off the finitely many leaves through its branch values, and for the paths of the first and the last $10$ units of mass in a family of disjoint paths ordered by their starting points on an interval, since the mass of the paths that start before a point is monotone in the point.
\end{proof}

\section{Fibers and tuning}\label{app:fibers}

In this appendix we prove \cref{prop:fibertuning}, that a simple tuning $\tau$ maps the fiber of each $c\in M$ onto the fiber of $\tau(c)$, and \cref{lem:nest}, local connectivity where small copies shrink to a point, independently of \crefrange{sec:setting}{sec:size}. Some of the statements are known: Schleicher proves the triviality case of \cref{prop:fibertuning}, carrying separations by parameter ray pairs both ways under tuning \cite[Corollary~3.2 and its proof]{Sch99}, \cref{prop:fb-member} is the description of a small copy by the rational lamination of its center, stated in the literature without proof (\cref{ssec:fb-member}), and \cref{lem:fb-identify} follows from McMullen's uniqueness of renormalization and straightening. We write them out because no reference has them in the form used here; \cref{lem:nest}, for one, needs the first step of Schleicher's proof, that the fiber of $\tau(c)$ lies in $\tau(M)$, before the fiber is known to be trivial. We prove the identity of \cref{prop:fibertuning} from the rational lamination at the center of the copy: among parameters $c$ at which every cycle of $f_c$ repels and the orbit of $0$ is infinite, membership in a small copy is decided by this lamination (\cref{prop:fb-member}), and the lamination is constant on a fiber of such parameters (\cref{lem:fb-regular}). The other facts about fibers that we use are Schleicher's \cite{Sch04}.

\subsection{Conventions}\label{ssec:fb-conv}

By Borsuk's theorem \cite[Satz~10]{Bor32}, a compact set $X\subset\mathbb C$ is full if and only if every continuous map $X\to S^1$ extends continuously to $\mathbb C$, that is, has the form $e^{2\pi iu}$ with $u\colon X\to\mathbb R$ continuous. By Janiszewski's theorem \cite[Theorem~B]{Jan13}, if two continua have full union, their intersection is connected or empty. We write $M_{\rm rep}$ for the set of parameters $c\in M$ such that every cycle of $f_c$ repels and the orbit of $0$ is infinite.

\subsubsection*{Rays}
For $c\in M$ the Böttcher coordinate $\varphi_c$ extends to a conformal isomorphism of $\mathbb C\setminus K(f_c)$ onto $\mathbb C\setminus\overline{\mathbb D}$ conjugating $f_c$ to $w\mapsto w^2$ \cite[Theorem~17.3]{Mil90}. The external ray of angle $\theta$ is $R^\theta_c=\varphi_c^{-1}\bigl((1,\infty)e^{2\pi i\theta}\bigr)$, so that $f_c(R^\theta_c)=R^{2\theta}_c$; it lands at $z$ if its closure meets $K(f_c)$ exactly in $\{z\}$. For $z\in K(f_c)$ we write $A_c(z)$ for the set of angles of the rays landing at $z$, and $\lambda(c)$ for the \emph{rational lamination} of $f_c$, the equivalence relation on $\mathbb Q/\mathbb Z$ identifying two angles whose rays land at a common point \cite[Definition~11.3]{Kiw97}. Periodic rays land at repelling or parabolic periodic points, and strictly preperiodic rational rays at strictly preperiodic points \cite[Theorem~18.1 and Corollary~18.4]{Mil90}; a repelling or parabolic periodic point receives at least one ray, and only finitely many, all periodic \cite[Theorem~18.2 and Lemma~18.3]{Mil90}. We have $A_c(f_c(z))=2A_c(z)$; if $z\neq0$, doubling maps $A_c(z)$ bijectively onto $A_c(f_c(z))$ and preserves cyclic order; and the sets $A_c(z)$ of two distinct points are unlinked, that is, each lies in one component of the complement of the other \cite[Lemmas~3.3--3.5]{Kiw97}. Hence a preperiodic point receiving a rational ray receives only finitely many rays, all of them rational: push the point forward to a periodic point and the ray to a periodic ray. If $z$ receives finitely many rays, at least two, their union with $z$ is the \emph{star} $X_c(z)$ of $z$, as in \cref{ssec:modelfacts}; each component of its complement contains exactly the rays with angles in one component of $\mathbb R/\mathbb Z\setminus A_c(z)$.

\subsubsection*{Parameter rays}
For $c\notin M$ the Böttcher coordinate $\varphi_c$ of $f_c$ near $\infty$ extends to the critical value $c$, and $\Phi_M(c)=\varphi_c(c)$ defines a conformal isomorphism of $\mathbb C\setminus M$ onto $\mathbb C\setminus\overline{\mathbb D}$ \cite[Expos\'e~VIII, \S I.3]{DH84}, \cite[Appendix~A]{Mil00}, so $M$ is connected and full. The parameter ray of angle $\theta$ is $R^\theta_M=\Phi_M^{-1}\bigl((1,\infty)e^{2\pi i\theta}\bigr)$. Rational parameter rays land, the periodic ones at parabolic parameters and the strictly preperiodic ones at Misiurewicz parameters, and the angles of the rational parameter rays landing at a Misiurewicz parameter $c$ form the set $A_c(c)$ \cite[Theorem~1.1]{Sch00}. We use stability of landing in the form recalled in \cref{ssec:graphcopy}: a rational ray of $f_c$ landing at a repelling periodic point, or at a preperiodic point whose orbit misses $0$ and ends on a repelling cycle, keeps landing at the continuation of that point for all parameters near $c$.

\subsubsection*{Hyperbolic components}
A hyperbolic component $H$ is a component of the open set of parameters for which $f_c$ has an attracting cycle; the period of that cycle is constant on $H$, the period of $H$. The multiplier of the attracting cycle extends to a homeomorphism $\rho_H$ of $\overline H$ onto the closed unit disk \cite[Theorem~6.5]{Mil00}. The center of $H$ is $\rho_H^{-1}(0)$, and its root is the parabolic parameter $r_H=\rho_H^{-1}(1)$.

If every cycle of $f_c$ repels, then $K(f_c)$ has empty interior. Indeed, its interior is a union of bounded Fatou components; such a component is eventually periodic, and a periodic one is an attracting or parabolic basin, a Siegel disk or a Herman ring \cite[Theorem~3.2]{McM94}; the first three come with a non-repelling cycle, and the last does not occur, since the bounded Fatou components of a polynomial are simply connected by the maximum principle. If the orbit of $0$ under $f_c$ is finite, every cycle of $f_c$ is repelling or superattracting \cite[Corollary~11.6]{Mil90}. So for a Misiurewicz parameter every cycle repels. For a center every cycle other than the superattracting one repels, and, by the same classification, every bounded Fatou component is mapped by an iterate onto a component of the immediate basin of that cycle.

\subsubsection*{Tuning}
Quadratic-like maps, their filled Julia sets and hybrid equivalence are those of Douady and Hubbard \cite[Chapter~I, \S1]{DH85}. A hybrid conjugacy is an orientation-preserving homeomorphism and takes the critical point to the critical point.

\needspace{4\baselineskip}
\begin{definition}\label{def:fb-tuning}
Let $H$ be a hyperbolic component of period $p>1$, with center $a$ and root $r_H$. A \emph{simple tuning} at $H$ is a homeomorphism $\tau$ of $M$ onto a subset $\tau(M)$ of $M$ with $\tau(0)=a$ and $\tau(1/4)=r_H$, such that for every $c\in M\setminus\{1/4\}$, with $b=\tau(c)$, there are topological disks $D'\Subset D$ with $0\in D'$ for which the following hold. The restriction $f_b^p\colon D'\to D$ is quadratic-like with connected filled Julia set $B$ and is hybrid equivalent to $f_c$, by a conjugacy $\psi$. Let $\beta_0\in B$ be the point with $\psi(\beta_0)$ equal to the landing point of $R^0_c$, and put $B_i=f_b^i(B)$ and $\beta_i=f_b^i(\beta_0)$ for $0\le i<p$. Then for $i\neq j$ the set $B_i\cap B_j$ is either empty or equal to $\{\beta_i\}=\{\beta_j\}$. The number $p$ is the period of $\tau$. The tuning map of a small copy (\cref{ssec:disjoint}), the canonical tuning of $H$, announced in \cite[Chapter~V, \S1]{DH85} and proved in \cite{Hai00}, \cite[\S\S10.2--10.3]{Hai98} and \cite[Theorem~43.1]{LyuBook}, is a simple tuning in this sense \cite[\S\S5.1--5.2 and (5.2)]{Lyu99}.
\end{definition}

The proofs below use only these properties of $\tau$.

\subsection{Fibers}\label{ssec:fb-fibers}

Following \cite[Definitions~3.1--3.2]{Sch04}, a \emph{separation line} is either the union of two rational parameter rays landing at a common point, with that point, or the union of two rational parameter rays landing on the boundary of one interior component $U$ of $M$, with their landing points and a simple arc in $U$ joining them. Two points of $M$ are \emph{separated} if some separation line avoiding both puts them in different components of its complement. The \emph{fiber} $\mathcal F(x)$ of $x\in M$ is the set of points of $M$ not separated from $x$; it is trivial if $\mathcal F(x)=\{x\}$. Fibers are continua, and $y\in\mathcal F(x)$ if and only if $x\in\mathcal F(y)$ \cite[Lemma~3.4]{Sch04}. Points in the closure of a hyperbolic component and Misiurewicz parameters have trivial fibers \cite[Corollary~5.3 and Theorem~6.4]{Sch04}, and no rational parameter ray lands on the boundary of an interior component of $M$ that is not a hyperbolic component \cite[Corollary~7.2]{Sch04}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:fb-nonrep}
Every parameter $c$ for which $f_c$ has a non-repelling cycle lies in the closure of a hyperbolic component.
\end{lemma}

\begin{proof}
Let the cycle have period $n$. On the curve of cycles $\mathrm{Per}_n/\mathbb Z_n$, which contains every cycle of exact period $n$ \cite[p.~24 and Lemma~5.2]{Mil00}, the multiplier is a proper map of degree equal to the number of hyperbolic components of period $n$, and it maps the lift of each of them biholomorphically onto $\mathbb D$ \cite[proof of Theorem~6.5]{Mil00}. So the cycles of period $n$ with multiplier in $\mathbb D$ are the attracting cycles of these components, and, the multiplier being an open map, $c$ lies in the closure of one of them.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:fb-regular}
If $x\in M\setminus M_{\rm rep}$, then $\mathcal F(x)=\{x\}$. For $x\in M_{\rm rep}$ the fiber $\mathcal F(x)$ is the connected component of $x$ in $M_{\rm rep}$. The rational lamination is constant on each of these components.
\end{lemma}

\begin{proof}
If $x\in M\setminus M_{\rm rep}$, then either $f_x$ has a non-repelling cycle, in which case $x$ lies in the closure of a hyperbolic component by \cref{lem:fb-nonrep}, or $x$ is Misiurewicz. In both cases its fiber is trivial. By symmetry the fiber of $x\in M_{\rm rep}$ therefore lies in $M_{\rm rep}$. Being connected, it lies in the component $X$ of $x$ there.

Every separation line misses $X$. Its rational landing points are parabolic or Misiurewicz, and any interior component used to join them is hyperbolic~\cite[Corollary~7.2]{Sch04}. Thus no such line separates two points of $X$, so $X\subset\mathcal F(x)$.

For $y\in X$ the landing point of a rational ray of $f_y$ eventually maps to a repelling cycle~\cite[Theorem~18.1 and Corollary~18.4]{Mil90}. Its orbit misses $0$ since the orbit of $0$ is infinite. By stability of landing, for any two rational angles the set of $y\in X$ at which their rays land together is both open and closed in $X$. Hence $\lambda$ is constant on $X$.
\end{proof}

\subsection{A generator at a center}\label{ssec:fb-generator}

For a simple tuning $\tau$ at a hyperbolic component with center $a$, the necessity half of \cref{prop:fb-member} needs $\lambda(a)\subset\lambda(\tau(c))$ when $\tau(c)\in M_{\rm rep}$. This infinite lamination cannot be carried from $a=\tau(0)$ to $\tau(c)$ at once, so we carry finite sublaminations $\Lambda_k$ one at a time, each along a connected set $\tau(M\setminus S_k)$ with $S_k$ finite (\cref{lem:fb-delete,lem:fb-persist}), and a generator is what makes them together give all of $\lambda(a)$ (\cref{lem:fb-generator}). Let $a$ be a center of period $p>1$, and $U_i$ the Fatou component of $f_a$ containing $f_a^i(0)$, for $0\le i<p$. Every cycle of $f_a$ except that of $0$ repels, and every bounded Fatou component is eventually mapped onto some $U_i$ (\cref{ssec:fb-conv}). The set $K(f_a)$ is locally connected \cite[Theorem~17.5]{Mil90}, every ray $R^\theta_a$ lands at a point $\gamma(\theta)$, and $\gamma\colon\mathbb R/\mathbb Z\to J(f_a)$ is continuous and onto \cite[Corollary~17.4]{Mil90}. By \cite[Lemma~4.6]{Mil00}, the closure of each bounded Fatou component $U$ is a closed disk, and there is a retraction $\pi_U$ of $\mathbb C$ onto $\overline U$, constant on each ray and on each component of $K(f_a)\setminus\overline U$, each such component going to a point of $\partial U$ where at least two rays land. Such points are eventually periodic \cite[Lemma~3.1]{SW20}, hence countable, and at a point receiving a rational ray every ray is rational.

Let $A_i=\gamma^{-1}(\partial U_i)$ and $v_i=A_i\setminus\mathbb Q/\mathbb Z$. We use the following notions of Inou and Kiwi for an invariant rational lamination $\lambda$. Two irrational angles are $\lambda$-unlinked if no class of $\lambda$ separates them, that is, puts them in different components of its complement, and the classes of this relation are the \emph{unlinked classes} \cite[Definition~3.5]{IK12}. The \emph{real extension} $\hat\lambda$ is the smallest equivalence relation on $\mathbb R/\mathbb Z$ containing the closure of $\lambda$ \cite[Definition~3.6]{IK12}. For an infinite unlinked class $L$, the quotient $\overline L/\hat\lambda$ of its closure is a circle, and doubling induces a covering of $\overline L/\hat\lambda$ onto $\overline{2L}/\hat\lambda$, whose degree is the \emph{degree} of $L$ \cite[Proposition~3.7(iv)(b),(c)]{IK12}. The \emph{critical elements} of $\lambda$ are the $\hat\lambda$-classes on which doubling is not injective and the infinite unlinked classes of degree greater than one, and $\lambda$ is \emph{hyperbolic} if there are none of the first kind \cite[Definitions~3.9 and~3.10]{IK12}. A \emph{combinatorial Yoccoz puzzle} is a sequence $\Lambda=(\Lambda_k)_{k\ge0}$ of rational laminations with finite support, related by doubling as in \cite[Definition~4.1]{IK12}; its \emph{pieces} of depth $k$ are the $\Lambda_k$-unlinked classes, and it is \emph{admissible} for $\lambda$ if every $\Lambda_k$ is contained in $\lambda$. It is a \emph{generator} of $\lambda$, with \emph{separation depth} $k$, if every piece of depth $k$ that contains an unlinked class $v$ in the forward orbit of an infinite unlinked class of degree greater than one has, under doubling, the degree of $v$ \cite[Definition~4.8]{IK12}. A generator of a hyperbolic lamination determines it \cite[Corollary~4.11]{IK12}, and \cref{lem:fb-generator} builds one at a center.

\needspace{5\baselineskip}
\begin{lemma}\label{lem:fb-classes}
Each $v_i$ is an infinite $\lambda(a)$-unlinked class, and $v_{i+1}=2v_i$, indices modulo $p$. The class $v_0$ is invariant under $\theta\mapsto\theta+1/2$ and has degree two. It is the only critical element of $\lambda(a)$; in particular $\lambda(a)$ is hyperbolic \cite[Definition~3.10]{IK12}, and $v_i$ has degree one for $0<i<p$.
\end{lemma}

\begin{proof}
Let $(s,t)$ be a component of $\mathbb R/\mathbb Z\setminus A_i$, and $r(\theta)=\pi_{U_i}(R^\theta_a)$. Then $r$ is continuous, equals $\gamma$ on $A_i$, and takes $(s,t)$ into the countable set of points of $\partial U_i$ receiving two rays. As $r((s,t))$ is connected, $r$ is constant on $[s,t]$, so $\gamma(s)=\gamma(t)$. This point receives two rays, so it is eventually periodic, and the angles $s,t$ are rational, since the rays landing at a repelling periodic point are periodic.

Two angles of $v_i$ are not separated by any $\lambda(a)$-class $A_a(w)$. A class with one element separates no angles. If $A_a(w)$ has at least two elements, the rays of the two angles land on $\partial U_i\setminus\{w\}$, which lies in the component of $\mathbb C\setminus X_a(w)$ containing $U_i$, so their angles lie in one component of the complement of $A_a(w)$. Conversely, an irrational angle $\theta\notin A_i$ lies in a component $(s,t)$ as above, and the class of $s$ and $t$ separates it from $v_i\subset\mathbb R/\mathbb Z\setminus[s,t]$. So $v_i$ is an unlinked class, uncountable as $\gamma(A_i)=\partial U_i$. Since $f_a(\partial U_i)=\partial U_{i+1}$, and the rays $R^{\theta/2}_a$ and $R^{(\theta+1)/2}_a$ land at the two preimages of the landing point of $R^\theta_a$, we get $2v_i=v_{i+1}$. The classes $v_0,\dots,v_{p-1}$ are distinct, since $\gamma(v_i)$ is dense in $\partial U_i$, only countably many angles having been removed, and distinct $U_i$ have distinct boundaries.

As $U_0=-U_0$, the class $v_0$ is invariant under $\theta\mapsto\theta+1/2$. Let $\hat\lambda$ be the real extension of $\lambda(a)$. It is contained in the closed equivalence relation identifying angles with the same image under $\gamma$. Hence $\theta$ and $\theta+1/2$ are never $\hat\lambda$-equivalent, as their rays land at $z$ and $-z$ with $z\neq0$. As $\lambda(a)$ and hence $\hat\lambda$ are invariant under $\theta\mapsto\theta+1/2$, this translation induces a fixed-point-free involution of the circle $\overline{v_0}/\hat\lambda$, and the covering $\overline{v_0}/\hat\lambda\to\overline{v_1}/\hat\lambda$ induced by doubling \cite[Proposition~3.7(iv)(b),(c)]{IK12} is constant on its orbits. That covering therefore has degree at least two. By the formula $2=1+\sum(\delta(C)-1)$ over the critical elements $C$ \cite[\S3.2]{IK12}, $v_0$ is the only critical element and its degree is two.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:fb-generator}
Let $Z_0$ be a finite nonempty set of periodic points of $f_a$ with $f_a(Z_0)\subset Z_0$, each receiving at least two rays. For $k\ge0$ let $\Theta_k$ be the set of angles of rays landing on $f_a^{-k}(Z_0)$, and $\Lambda_k$ the restriction of $\lambda(a)$ to $\Theta_k\times \Theta_k$. Suppose that for each $0<i<p$ there are $k_i\ge0$ and $w\in f_a^{-k_i}(Z_0)$ such that $X_a(w)$ separates $U_0$ from $U_i$. Then every closed equivalence relation on $\mathbb Q/\mathbb Z$ containing all $\Lambda_k$ contains $\lambda(a)$.
\end{lemma}

\begin{proof}
The points of $Z_0$ receive rays, so they lie in $J(f_a)$ and are repelling. No point of $f_a^{-k}(Z_0)$ has $0$ in its forward orbit, since the orbit of $0$ stays in the Fatou set; so each such point receives as many rays as its image in $Z_0$, finitely many and all rational. Thus $\Lambda_k$ is a lamination with finite support, its classes being the sets $A_a(w)$ for $w\in f_a^{-k}(Z_0)$, and $\Theta_{k+1}$ is the full preimage of $\Theta_k$ under doubling, as in the proof of \cite[Lemma~4.12]{IK12}. The conditions of \cite[Definition~4.1]{IK12} concern the non-trivial classes on the support $\Theta_k$, and they hold: the angles in $\Theta_0$ are periodic, doubling maps each class $A_a(w)$ bijectively onto $A_a(f_a(w))$ preserving cyclic order, and non-trivial classes map to non-trivial classes. So $\Lambda=(\Lambda_k)$ is a combinatorial Yoccoz puzzle, admissible for $\lambda(a)$.

Let $k\ge1$ be at least every $k_i$. If $X_a(w)$ separates $U_0$ from $U_i$, the rays with angles in $v_0$ and $v_i$ land on $\partial U_0\setminus\{w\}$ and $\partial U_i\setminus\{w\}$, which lie in different components of $\mathbb C\setminus X_a(w)$; so $A_a(w)$ separates $v_0$ from $v_i$. Since $f_a^{-k_i}(Z_0)\subset f_a^{-k}(Z_0)$, the classes $v_0$ and $v_i$ lie in different pieces of depth $k$. Since $k\ge1$, the lamination $\Lambda_k$ is invariant under $\theta\mapsto\theta+1/2$, because $f_a^{-k}(Z_0)=-f_a^{-k}(Z_0)$ and $A_a(-w)=A_a(w)+1/2$. So for every piece $Y$ of depth $k$, the piece $Y+1/2$ equals $Y$ or is disjoint from it, and the degree $\delta(Y)$ of doubling on $Y$ \cite[\S4.1]{IK12} is two or one accordingly. The piece containing $v_0$ is invariant. At most one piece is invariant: two invariant pieces would lie in different components of the complement of some class, each of length greater than $1/2$. Hence the pieces containing $v_i$, $0<i<p$, have degree one. By \cref{lem:fb-classes}, $\Lambda$ is a generator of $\lambda(a)$ with separation depth $k$ \cite[Definition~4.8]{IK12}. Since $\lambda(a)$ is hyperbolic, \cite[Corollary~4.11]{IK12} gives $\lambda(\Lambda)=\lambda(a)$, where $\lambda(\Lambda)$ is the smallest equivalence relation containing the closure of $\bigcup_k\Lambda_k$ in $\mathbb Q/\mathbb Z\times\mathbb Q/\mathbb Z$ \cite[Definition~4.6]{IK12}. A closed equivalence relation containing all $\Lambda_k$ contains this closure, hence $\lambda(a)$.
\end{proof}

\subsection{Small filled Julia sets}\label{ssec:fb-tuning}

Throughout this subsection $\tau$ is a simple tuning of period $p>1$ at $H$, with center $a$, and $c\in M\setminus\{1/4\}$, $b=\tau(c)$. We write $f=f_b$, and use $D'\Subset D$, $B$, $B_i$, $\beta_i$ and the hybrid conjugacy $\psi$ of \cref{def:fb-tuning}. Let $E=B_0\cup\dots\cup B_{p-1}$.

\begin{lemma}\label{lem:fb-factor}
Put $D_j=f^j(D')$ for $0\le j\le p$, so that $D_0=D'$ and $D_p=D$. Each map $f\colon D_j\to D_{j+1}$ is proper; it has degree two for $j=0$ and is a conformal isomorphism for $1\le j<p$, and $f^{p-j}$ maps $D_j$ conformally onto $D$ and $B_j$ onto $B$ for $1\le j<p$. The filled Julia set of every quadratic-like map is full; in particular $B$ and all $B_j$ are full continua.
\end{lemma}

\begin{proof}
Let $0\le j<p$, let $z_k=f^j(x_k)\in D_j$ with $x_k\in D'$, and suppose that $f(z_k)$ stays in a compact subset $Q$ of $D_{j+1}$. Then $f^p(x_k)\in f^{p-j-1}(Q)$, a compact subset of $D$; since $f^p\colon D'\to D$ is proper, a subsequence of $x_k$ converges in $D'$, and the corresponding $z_k$ converge in $D_j$. So $f\colon D_j\to D_{j+1}$ is proper. The degrees multiply to two, and the degree at $j=0$ is at least two because $0\in D'$; this gives the degrees. Then $f^{p-j}\colon D_j\to D$ is a conformal isomorphism for $1\le j<p$, mapping $B_j$ onto $f^p(B)=B$.

The filled Julia set of a quadratic-like map is full \cite[\S5.3]{McM94}. For $1\le j<p$, the set $B_j$ is the filled Julia set of the quadratic-like map conjugate to $f^p\colon D'\to D$ by the conformal isomorphism $f^{p-j}\colon D_j\to D$, hence full as well.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:fb-offE}
The set $E$ is full, and every cycle of $f$ disjoint from $E$ is repelling. A cycle meeting $E$ meets $B$.
\end{lemma}

\begin{proof}
For each $k$, the set $B_{k+1}$ meets the union of $B_0,\dots,B_k$ in at most the point $\beta_{k+1}$. A continuous map $E\to S^1$ has the form $e^{2\pi iu}$ on each $B_k$, by Borsuk's theorem, since $B_k$ is full (\cref{lem:fb-factor}). Adding an integer to $u$ on $B_{k+1}$, we make the functions on $B_0\cup\dots\cup B_k$ and on $B_{k+1}$ agree on their intersection. By induction on $k$ the map has this form on $E$, so $E$ is full, again by Borsuk's theorem. Since $f(B_i)=B_{i+1}$ for $i<p-1$ and $f(B_{p-1})=B$, a cycle meeting $E$ meets $B$, and $f(E)=E$. The open set $X=\mathbb C\setminus E$ is connected, as $E$ is full, and hyperbolic, as $E$ has more than one point. The critical value $f(0)$ lies in $B_1\subset E$, so $f$ restricts to a covering map $X'=f^{-1}(X)\to X$, and $X'\subset X$.

We show $X'\neq X$. Choose $w\in B\setminus\{\beta_0\}$ and $z\in B_{p-1}$ with $f(z)=w$; then ${-z\in f^{-1}(E)}$. Suppose $-z\in B_j$. If $j=p-1$, injectivity of $f$ on $D_{p-1}$ gives $z=-z=0$, so ${0\in B_{p-1}\cap B_0\subset\{\beta_0\}}$; but $\beta_0\neq0$, since $\psi(0)=0$ while $\psi(\beta_0)$, the landing point of $R^0_c$, is a nonzero fixed point of $f_c$. If $j<p-1$, then $w=f(-z)\in B_{j+1}\cap B_0\subset\{\beta_0\}$, contrary to the choice of $w$. So $-z\in X\setminus X'$.

Each component of $X'$ is therefore a proper subdomain of $X$, and its hyperbolic metric is strictly larger than that of $X$ at every point. Since $f$ maps each component of $X'$ onto $X$ as a covering, it is a local isometry from the hyperbolic metric of that component to the hyperbolic metric of $X$. Hence $|f'(z)|\,\sigma_X(f(z))>\sigma_X(z)$ for $z\in X'$, where $\sigma_X$ is the density of the hyperbolic metric of $X$. A cycle $z_0,\dots,z_{n-1}$ in $X$ lies in $X'$, and multiplying these inequalities gives $|(f^n)'(z_0)|>1$.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:fb-regtransfer}
For $c\in M\setminus\{1/4\}$, the parameter $c$ lies in $M_{\rm rep}$ if and only if $\tau(c)$ does. The parameter $\tau(1/4)=r_H$ is not in $M_{\rm rep}$.
\end{proposition}

\begin{proof}
Since $0\in B$ and $f^p(B)=B$, the orbit of $0$ under $f$ is finite if and only if its orbit under $f^p|_{D'}$ is finite, and $\psi$ conjugates the latter to the orbit of $0$ under $f_c$. A point $w\in B$ of period $n$ under $f^p$ is a fixed point of $f^{pn}$, conjugated by $\psi$ near $w$ to the fixed point $\psi(w)$ of $f_c^n$. Being repelling is invariant under local topological conjugacy of holomorphic germs \cite[Exercise~21.1]{LyuBook}: a germ repels at a fixed point exactly when it is injective near it and the iterates of its local inverse converge to the point uniformly on a neighborhood, by Cauchy's estimates. So the cycle of $w$ under $f$ repels if and only if that of $\psi(w)$ under $f_c$ does. Every cycle of $f_c$ lies in $K(f_c)=\psi(B)$. So if $b\in M_{\rm rep}$, then $c\in M_{\rm rep}$. If $c\in M_{\rm rep}$, the cycles of $f$ meeting $E$ meet $B$ and repel, and the others repel by \cref{lem:fb-offE}. The parameter $r_H$ is parabolic.
\end{proof}

\subsection{Removing finitely many parameters}\label{ssec:fb-dyadic}

We call a Misiurewicz parameter $c$ \emph{dyadic} if the orbit of $0$ under $f_c$ contains the landing point $\beta_c$ of $R^0_c$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:fb-betatype}
Let $c$ be a dyadic Misiurewicz parameter. Then $A_c(c)=\{\theta\}$ for a dyadic angle $\theta$, and $M\setminus\{c\}$ is connected.
\end{lemma}

\begin{proof}
The fixed point $\beta_c$ repels, so doubling permutes the finite set $A_c(\beta_c)$ preserving cyclic order. It fixes $0\in A_c(\beta_c)$, so it fixes every element, and $A_c(\beta_c)=\{0\}$. The orbit of $c$ reaches $\beta_c$ without passing through $0$, so $A_c(c)$ has one element $\theta$, with $2^m\theta=0$ for some $m$. Thus $R^\theta_M$ is the only rational parameter ray landing at $c$, and $M\setminus\{c\}$ is connected \cite[Corollary~6.5]{Sch04}.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:fb-delete}
Let $S\subset M$ be a finite set whose elements are $1/4$ or dyadic Misiurewicz parameters. Then $M\setminus S$ is connected.
\end{lemma}

\begin{proof}
The set $M\setminus\{1/4\}$ is connected \cite[Corollary~9.3]{Mil00}, applied to the zero portrait, whose limb is $M$ and whose root is $1/4$. With \cref{lem:fb-betatype}, $M\setminus S$ is connected when $S$ has at most one element. Suppose the lemma fails, and choose $S'\subset S$ of least size with $M\setminus S'$ disconnected; so $|S'|\ge2$. Write $M\setminus S'=P\sqcup Q$ with $P,Q$ nonempty, open and closed in $M\setminus S'$; they are open in $M$. Let $d\in S'$. The space $Y=P\cup Q\cup\{d\}=M\setminus(S'\setminus\{d\})$ is connected by minimality, and it is the union of $P\cup\{d\}$ and $Q\cup\{d\}$, which are closed in $Y$ and meet in $\{d\}$. Then $d$ lies in the closure of $P$, as otherwise $P$ would be open and closed in $Y$; and $P\cup\{d\}$ is connected, as a decomposition of it into two disjoint nonempty closed sets would give one missing $d$, open and closed in $Y$. Hence $\overline P=P\cup S'$ is connected, and likewise $\overline Q=Q\cup S'$. These continua have union $M$, which is full, and intersection $S'$, which is neither connected nor empty, contradicting Janiszewski's theorem.
\end{proof}

\subsection{Membership in a small copy}\label{ssec:fb-member}

In this subsection $\tau$ is a simple tuning of period $p>1$ at $H$, $a=\tau(0)$ is the center of $H$, and $U_i$ and $v_i$ are as in \cref{ssec:fb-generator}. For parameters in $M_{\rm rep}$, \cref{prop:fb-member} is the description of a small copy by the rational lamination of its center. Inou and Kiwi state this description in degree two, following Douady and Hubbard, without proof \cite[\S3.2 and Remark~8.4]{IK12}; for a primitive center they prove that the polynomials whose rational lamination contains $\lambda(a)$ are the $\lambda(a)$-renormalizable ones and that straightening maps them homeomorphically onto $M$ \cite[Theorems~8.1 and~9.3]{IK12}, which leaves the identification of this set with $\tau(M)$, and satellite copies, open. Schleicher states the description by separating parameter ray pairs without a proof \cite[Theorem~3.1]{Sch99}, and Milnor outlines the construction of the copies without proofs \cite[\S8]{Mil00}. We know of no complete proof in print and give one here; its sufficiency part uses the injectivity of straightening \cite[Theorem~B]{IK12}.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:fb-member}
A parameter $b\in M_{\rm rep}$ lies in $\tau(M)$ if and only if $\lambda(a)\subset\lambda(b)$.
\end{proposition}

\subsubsection*{The puzzle}
Let $Z_0$ be the set of points of $J(f_a)$ receiving at least two rays, among them a ray $R^\theta_a$ with $2^p\theta=\theta$. If $z\in Z_0$, then $f_a^p(z)=z$, so $z$ is repelling and $A_a(z)$ is finite. Doubling $p$ times permutes $A_a(z)$ preserving cyclic order, with a fixed element, so every ray landing at $z$ is fixed by $f_a^p$. Hence $f_a(Z_0)\subset Z_0$, and $Z_0$ is finite.

The polynomial $f_a^p$ is monic of degree $2^p$, with connected Julia set, and its fixed rays are the rays $R^\theta_a$ with $2^p\theta=\theta$. The basic regions of $f_a^p$ are the components of the complement of the union of its fixed rays and their landing points, and each contains exactly one fixed point or virtual fixed point of $f_a^p$ in its interior \cite[Theorem~3.3 and its proof]{GM93}. The points $f_a^i(0)$, $0\le i<p$, are fixed points of $f_a^p$ in the Fatou set, so they lie in distinct basic regions. By the previous paragraph this union is the union of the stars $X_a(z)$, $z\in Z_0$, and of the fixed rays that land alone, with their landing points. The proof of \cref{lem:stars} shows that a finite union of such pairwise disjoint sets separates two points only if one of the stars does, since a ray with its landing point splits no complementary component. Hence for $0<i<p$ a single star $X_a(z)$, with $z\in Z_0$, separates $0$ from $f_a^i(0)$, hence $U_0$ from $U_i$, and \cref{lem:fb-generator} applies to $Z_0$. It gives the sets $\Theta_k$ and $\Lambda_k$ used below. The stars of \cref{ssec:modelfacts} must have rays of period less than $p$, which land at repelling points over the whole copy (\cref{lem:shortrays}), while the fixed rays of $f_a^p$ include rays of period $p$; there \cref{lem:separation} takes the place of this argument.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:fb-persist}
For each $k\ge0$ there is a finite set $S_k\subset M$, consisting of $1/4$ and dyadic Misiurewicz parameters, such that $\Lambda_k\subset\lambda(\tau(c'))$ for all $c'\in M\setminus S_k$.
\end{lemma}

\begin{proof}
Let $c'\in M\setminus\{1/4\}$ and $y=\tau(c')$, and use the notation of \cref{ssec:fb-tuning} for $y$; in particular $g=f_y^p\colon D'\to D$ with filled Julia set $B$, and $\psi$ conjugates $g$ to $f_{c'}$.

(1) No ray $R^\theta_y$ with $\theta\in \Theta_0$ lands at a parabolic point. The ray is invariant under $f_y^p$, which multiplies potentials by $2^p$; so its landing point $z$ is a fixed point of $f_y^p$. The snail lemma \cite[Corollary~13.3]{Mil90}, applied to the path sending $t>0$ to the point of the ray at potential $2^{-pt}$, shows that $z$ is repelling or has multiplier $1$ for $f_y^p$. In the latter case every point of the cycle of $z$ is a fixed point of $f_y^p$ with multiplier $1$, and the cycle meets $B$ (\cref{lem:fb-offE}); so $g$ has a fixed point $w$ with multiplier $1$, that is, of multiplicity at least two. A quadratic-like map has two fixed points, counted with multiplicity \cite[\S3.1, p.~332]{Lyu99}, so $w$ is the only fixed point of $g$. The fixed points of $g$ lie in $B$ and those of $f_{c'}$ in $K(f_{c'})=\psi(B)$, so the conjugacy $\psi$ maps the former bijectively onto the latter, and $f_{c'}$ has a single fixed point. This forces $c'=1/4$, contrary to assumption.

(2) If some ray $R^\theta_y$ with $\theta\in\Theta_k$ lands at $0$, then $c'$ is dyadic. Choose $j\ge k$ divisible by $p$. The angle $2^j\theta$ lies in $\Theta_0$, so the ray $R^{2^j\theta}_y$ is invariant under $f_y^p$ and lands at $z'=f_y^j(0)=g^{j/p}(0)\in B$. Thus $g(z')=z'$, and $\psi(z')=f_{c'}^{j/p}(0)$ is a fixed point of $f_{c'}$. We have $c'\neq0$, since no ray of $f_a$ lands at $0$; so $c'$ is a Misiurewicz parameter. For $t>0$ let $\zeta(t)$ be the point of $R^{2^j\theta}_y$ at potential $t$, so that $f_y^p(\zeta(t))=\zeta(2^pt)$ and $\zeta(t)\to z'$ as $t\to0$. For small $t$ the point $\zeta(t)\notin B$ lies in the domain of $\psi$, and $\psi(\zeta(t))$ lies outside $K(f_{c'})$, tends to $\psi(z')$, and satisfies $f_{c'}(\psi(\zeta(t)))=\psi(\zeta(2^pt))$. Let $I$ be the set of angles $\eta$ such that $\varphi_{c'}(\psi(\zeta(t_k)))\to e^{2\pi i\eta}$ for some sequence $t_k\to0$. It is nonempty and connected, as $|\varphi_{c'}(\psi(\zeta(t)))|\to1$, and $2I\subset I$, as $\varphi_{c'}\circ f_{c'}=\varphi_{c'}^2$. The orbit of $0$ under $f_{c'}$ ends on a repelling cycle, so $0\in J(f_{c'})$ (\cref{ssec:fb-conv}), $f_{c'}$ is subhyperbolic \cite[Theorem~14.4]{Mil90}, and $K(f_{c'})$ is locally connected \cite[Theorem~17.5]{Mil90}. Hence the inverse of $\varphi_{c'}$ extends continuously to the unit circle \cite[Corollary~17.4]{Mil90}, and every ray with angle in $I$ lands at $\psi(z')$. As $\psi(z')$ is a repelling fixed point, $I$ is finite, hence a single angle fixed by doubling, namely $0$. So $\psi(z')=\beta_{c'}$.

(3) For the parameters $y$ in (2), the point $f_y^k(0)$ is the landing point of the ray $R^{2^k\theta}_y$, which is invariant under $f_y^p$; so $f_y^{k+p}(0)=f_y^k(0)$, a non-trivial polynomial equation in $y$. Let $S_k$ consist of $1/4$ and the finitely many corresponding $c'$. By \cref{lem:fb-delete}, $M\setminus S_k$ is connected, and so is $\tau(M\setminus S_k)$; it contains $a=\tau(0)$.

(4) Let $c'\in M\setminus S_k$ and $\theta\in\Theta_k$. The ray $R^\theta_y$ lands at a point $z$ with $f_y^k(z)$ the landing point of $R^{2^k\theta}_y$, a repelling periodic point by (1). The orbit of $z$ avoids $0$: up to time $k$ by the choice of $S_k$, applied to the angles $2^i\theta\in \Theta_{k-i}\subset\Theta_k$, and afterwards because a repelling cycle does not contain $0$. By stability of landing, for each pair $s\sim s'$ in $\Lambda_k$ the set of $y\in\tau(M\setminus S_k)$ at which $R^s_y$ and $R^{s'}_y$ land together is open and closed in $\tau(M\setminus S_k)$. It contains $a$, so it is all of $\tau(M\setminus S_k)$.
\end{proof}

\begin{proof}[Proof of necessity in \cref{prop:fb-member}]
Let $b=\tau(c)\in M_{\rm rep}$. Then $c\neq1/4$ and $c\in M_{\rm rep}$ by \cref{prop:fb-regtransfer}, so $c\notin S_k$ for every $k$. By \cref{lem:fb-persist}, $\Lambda_k\subset\lambda(b)$ for all $k$. As $\lambda(b)$ is closed \cite[Proposition~11.4~(R1)]{Kiw97}, \cref{lem:fb-generator} gives $\lambda(a)\subset\lambda(b)$.
\end{proof}

\subsubsection*{Renormalization}
We use the straightening theory of \cite{IK12} for the invariant rational lamination $\lambda(a)$, with its definitions \cite[\S\S1.1--1.10, Definition~3.4 and \S3.3]{IK12}. Let $C(\lambda(a))$ be the set of $f_c$ with $c\in M$ and $\lambda(a)\subset\lambda(c)$. For $f\in C(\lambda(a))$ let
\[
K_f(v_0)=K(f)\cap\bigcap_{\theta,\theta'}\overline{\operatorname{Sec}_f(\theta,\theta')},
\]
where the intersection is over the pairs of distinct $\lambda(a)$-equivalent angles, and $\operatorname{Sec}_f(\theta,\theta')$ is the component of the complement of the closure of $R^\theta_f\cup R^{\theta'}_f$ that contains the rays with angles in $v_0$. By \cref{lem:fb-classes}, the reduced mapping schema $T(\lambda(a))$ \cite[Definition~3.11]{IK12}, with the positive return time of \cite[\S1.2]{IK12}, has the single vertex $v_0$, of degree two and return time $p$. So a polynomial map over $T(\lambda(a))$ is a map $z\mapsto z^2+c$, the connectedness locus $C(T(\lambda(a)))$ consists of the $f_c$ with $c\in M$, and a polynomial-like map over $T(\lambda(a))$ is a quadratic-like map. A polynomial $f\in C(\lambda(a))$ is $\lambda(a)$-renormalizable if there are topological disks $U'\Subset U$ such that $f^p\colon U'\to U$ is quadratic-like with connected filled Julia set $K_f(v_0)$; such a map is a $\lambda(a)$-renormalization of $f$. We write $R(\lambda(a))$ for the set of these polynomials.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:fb-renorm}
Let $b\in M_{\rm rep}$ with $\lambda(a)\subset\lambda(b)$. Then $f_b\in R(\lambda(a))$, and $K_{f_b}(v_0)$ is a continuum containing $0$.
\end{lemma}

\begin{proof}
The sole critical element of $\lambda(a)$ is the unlinked class $v_0$, of degree two (\cref{lem:fb-classes}), so only one quadratic-like return, at time $p$, has to be found. We apply \cite[Lemma~5.13]{IK12}, with the generator $\Lambda=(\Lambda_k)$ of $\lambda(a)$ obtained in the proof of \cref{lem:fb-generator}. The lemma assumes condition~(ii) of \cite[Proposition~5.10]{IK12}, that no critical $\lambda(a)$-class meets the closure of an infinite unlinked class in the forward orbit of a critical element. This holds because no $\lambda(a)$-class is critical. Indeed, every $\lambda(a)$-class is the set $A_a(w)$ of a point $w\neq0$, on which doubling is injective. The two conditions of the lemma ask that certain rays $R^\theta_b$ land at repelling periodic points when $\theta$ lies in the support of $\Lambda_0$, and not at the critical point when $\theta$ lies in the support of a certain $\Lambda_K$. They hold at $b$ for every rational angle: the angles in the support of $\Lambda_0$ are periodic, every periodic ray lands at a repelling point, and no rational ray lands at $0$, since the orbit of $0$ is infinite. So $f_b\in R(\lambda(a))$, and $K_{f_b}(v_0)$ is connected, being the filled Julia set of a renormalization.

Negation maps $R^\theta_b$ onto $R^{\theta+1/2}_b$, since $\varphi_b(-z)=-\varphi_b(z)$, and it preserves $K(f_b)$. The lamination $\lambda(a)$ is invariant under $\theta\mapsto\theta+1/2$, by the same symmetry of $f_a$, and so is $v_0$ (\cref{lem:fb-classes}); so negation permutes the sectors in the definition, and $K_{f_b}(v_0)=-K_{f_b}(v_0)$. This set is full (\cref{lem:fb-factor}). If it missed $0$, then by Borsuk's theorem there would be a continuous $u$ on it with $z/|z|=e^{2\pi iu(z)}$. The function $u(-z)-u(z)$ would take values in $1/2+\mathbb Z$, hence be a constant $t$; replacing $z$ by $-z$ gives $t=-t$, which is absurd.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:fb-identify}
Let $b\in M_{\rm rep}$, and let $f_b^p\colon V_1'\to V_1$ and $f_b^p\colon V_2'\to V_2$ be quadratic-like maps with connected filled Julia sets $C_1$ and $C_2$, both containing $0$. Then $C_1=C_2$, and the two maps are hybrid equivalent to the same quadratic polynomial.
\end{lemma}

\begin{proof}
Since $b\in M$ and $0\in C_1\cap C_2$, the two maps are renormalizations of $f_b^p$ in the sense of \cite[\S7.1]{McM94}, so $C_1=C_2$ \cite[Theorem~7.1]{McM94}.

Let $W_n$ be the preimage of $V_1$ under the $n$-th iterate of the map on $V_1'$. These topological disks decrease to $C_1$, so for large $n$ the closure of $W_n$ lies in $V_1'\cap V_2'$, and $f_b^p\colon W_{n+1}\to W_n$ is a quadratic-like restriction of both maps, with filled Julia set $C_1$. Each map is hybrid equivalent to this restriction by the identity, so the two maps define the same quadratic-like germ \cite[\S3.1]{Lyu99}, and its hybrid class contains a unique quadratic polynomial \cite[Theorem~3.9]{Lyu99}, \cite[Theorem~1]{DH85}.
\end{proof}

\begin{proof}[Proof of sufficiency in \cref{prop:fb-member}]
Let $b\in M_{\rm rep}$ with $\lambda(a)\subset\lambda(b)$. By \cref{lem:fb-renorm}, $f_b\in R(\lambda(a))$; let $c\in M$ be the parameter of the quadratic polynomial hybrid equivalent to a $\lambda(a)$-renormalization of $f_b$ \cite[Theorem~1]{DH85}. By \cref{lem:fb-renorm,lem:fb-identify}, $f_c$ does not depend on the choice of the renormalization. Every cycle of $f_c$ corresponds to a cycle of $f_b^p$ in $K_{f_b}(v_0)$, and the orbit of $0$ under $f_c$ to that of $0$ under $f_b^p$; as in the proof of \cref{prop:fb-regtransfer}, $c\in M_{\rm rep}$. Then $b'=\tau(c)\in M_{\rm rep}$ (\cref{prop:fb-regtransfer}), $\lambda(a)\subset\lambda(b')$ by necessity, and $f_{b'}\in R(\lambda(a))$. By \cref{lem:fb-renorm,lem:fb-identify}, every $\lambda(a)$-renormalization of $f_{b'}$ and the restriction $f_{b'}^p\colon D'\to D$ of \cref{def:fb-tuning} are hybrid equivalent to the same quadratic polynomial, namely $f_c$.

Fix an internal angle system for $f_a$, which determines an external marking of every $\lambda(a)$-renormalization \cite[\S1.9 and Definition~3.15]{IK12}, and let $\chi\colon R(\lambda(a))\to C(T(\lambda(a)))$ be the associated straightening map \cite[\S1.10]{IK12}. Thus $\chi(f)$ is the element of $C(T(\lambda(a)))$ that is hybrid equivalent, by a hybrid equivalence respecting external markings, to a $\lambda(a)$-renormalization of $f$. For $d=2$ an element of $C(T(\lambda(a)))$ hybrid equivalent to a given quadratic-like map is unique, whatever the markings, so $\chi(f_b)=f_c=\chi(f_{b'})$. The polynomial $f_a$ is postcritically finite, so \cite[Theorem~B]{IK12} applies. Hence $f_b=f_{b'}$, and $b=\tau(c)\in\tau(M)$.
\end{proof}

\needspace{6\baselineskip}
\subsection{Fibers of small copies}\label{ssec:fb-proofs}

\begin{proposition}\label{prop:fibertuning}
Let $\tau$ be a simple tuning of period $p>1$. For every $c\in M$,
\[
\mathcal F(\tau(c))=\tau(\mathcal F(c)).
\]
In particular, $\mathcal F(\tau(c))$ is trivial if and only if $\mathcal F(c)$ is.
\end{proposition}

\begin{proof}
By \cref{prop:fb-regtransfer}, including its assertion at $1/4$, $\tau$ restricts to a homeomorphism of $M_{\rm rep}$ onto $Y=\tau(M)\cap M_{\rm rep}$. For $c\notin M_{\rm rep}$ both fibers are therefore trivial by \cref{lem:fb-regular}.

For $y\in M_{\rm rep}$, \cref{prop:fb-member} gives $y\in Y$ if and only if $\lambda(\tau(0))\subset\lambda(y)$. Since $\lambda$ is constant on components by \cref{lem:fb-regular}, $Y$ is a union of whole components of $M_{\rm rep}$. For $c\in M_{\rm rep}$, the image $\tau(C)$ of the component $C$ of $c$ in $M_{\rm rep}$ is connected and contains $\tau(c)$, so it lies in the component $C'$ of $\tau(c)$; and $C'$ lies in $Y$, so $\tau^{-1}(C')$ is connected and contains $c$, hence lies in $C$. Thus $\tau(C)=C'$. These are the two fibers by \cref{lem:fb-regular}. The last assertion follows by injectivity.
\end{proof}

\needspace{4\baselineskip}
\begin{lemma}\label{lem:nest}
Let $c\in M$, and let $(\tau_j)_{j\in J}$ be a family of simple tunings with $c\in\tau_j(M)$ for every $j$ and
\[
\bigcap_{j\in J}\tau_j(M)=\{c\}.
\]
Then $\mathcal F(c)=\{c\}$, and $c$ has arbitrarily small neighborhoods in $M$ that are connected and relatively open. In particular, $M$ is locally connected at $c$.
\end{lemma}

\begin{proof}
Write $c=\tau_j(x_j)$ with $x_j\in M$. By \cref{prop:fibertuning},
\[
\mathcal F(c)=\mathcal F(\tau_j(x_j))=\tau_j(\mathcal F(x_j))\subset\tau_j(M)
\]
for every $j$, so $\mathcal F(c)\subset\bigcap_j\tau_j(M)=\{c\}$. By~\cite[Proposition~3.5]{Sch04}, triviality of the fiber gives open local connectivity at $c$, that is, arbitrarily small connected relatively open neighborhoods in $M$.
\end{proof}

\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
The AI models Claude Fable~5.2 (Anthropic) and GPT-6.3 Astra (OpenAI) were used throughout the research, checking and writing of this work. The author takes full responsibility for its content.

\subsection*{Versions}
First versions of this series of papers were posted on December 18 and 19, 2026.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\bibliographystyle{amsalpha}
\bibliography{refs}
\enlargethispage{4\baselineskip}

\end{document}